\documentclass[11pt,a4paper]{article}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,aliascnt}
\usepackage{microtype,booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\makeatletter
\ifdefined\Hy@theorem@refstepcounter
  \newcommand{\delayed@thm@counter}[1]{%
    \let\refstepcounter@noarg\saved@thm@plain
    \let\cref@old@refstepcounter\saved@thm@typed
    \Hy@theorem@refstepcounter{#1}}
  \AddToHook{cmd/@thm/before}{%
    \let\saved@thm@plain\refstepcounter@noarg
    \let\saved@thm@typed\cref@old@refstepcounter
    \let\refstepcounter@noarg\delayed@thm@counter
    \let\cref@old@refstepcounter\delayed@thm@counter}
  \newcommand{\delayed@thm@label}[1]{%
    \let\label\saved@thm@label
    \AddToHookNext{para/begin}{\label{#1}}}
  \AddToHook{cmd/deferred@thm@head/after}{%
    \let\saved@thm@label\label
    \let\label\delayed@thm@label}
\fi
\makeatother
\hypersetup{pdftitle={Competing attractors and the asymptotic optimality of Whittle's index policy},
 pdfauthor={Haibo Lu},
 pdfsubject={Average-reward restless bandits with a hard activation budget},
 pdfkeywords={Whittle index, stationary selection, large populations, priority policies, computability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\otherthm}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \crefname{#1}{#2}{#2s}}
\otherthm{lemma}{Lemma}
\otherthm{proposition}{Proposition}
\otherthm{corollary}{Corollary}
\crefname{corollary}{Corollary}{Corollaries}
\theoremstyle{definition}
\otherthm{definition}{Definition}
\otherthm{construction}{Construction}
\newlist{claims}{enumerate}{1}
\setlist[claims]{label=\textup{(\arabic*)},leftmargin=*}
\newcommand{\partproof}[1]{\par\noindent\textup{(#1)}\enspace}
\newcommand{\prstep}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\cl}[1]{\left[#1\right]}
\newcommand{\clb}[2]{\left[#1\right]_{#2}}
\newcommand{\Vopt}{V^*_{N,K}}
\newcommand{\Vw}{V^{\mathrm W}_{N,K}}
\newcommand{\Vr}{V^{\mathrm R}_{N,K}}
\newcommand{\gap}{G_{N,K}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Tret}{T^0_{N,K}}
\newcommand{\gain}{\mathcal R_{N,K}}
\newcommand{\crit}{\Lambda_{N,K}}
\newcommand{\Trig}{\mathcal B}
\newcommand{\Vb}{V^{\mathrm B}_{N,K}}
\newcommand{\freqb}{d^{\mathrm B}_{N,K}}
\newcommand{\cH}{c_{\mathcal H}}
\newcommand{\Horb}{\mathcal H}
\newcommand{\Twait}{\mathcal T_N}
\newcommand{\stat}{\mu_{N,K}}
\newcommand{\Hblk}{\mathcal H_{\rm mem}}
\newcommand{\Cblk}{\mathcal C}
\newcommand{\Dblk}{\mathcal D}

\newcommand{\Ap}{\mathcal A}

\newcommand{\ppp}{\mathsf P}
\newcommand{\inp}{\mathsf I}
\newcommand{\tape}{\mathsf X}
\newcommand{\extg}{\mathsf E}
\newcommand{\fir}{\mathsf F}
\newcommand{\cnf}{\mathsf C}
\newcommand{\alm}{\mathsf V}
\newcommand{\zgate}{\mathsf Z}
\newcommand{\lat}{\mathsf B}
\newcommand{\rdy}{\mathsf D}
\newcommand{\weight}{\mathsf W}
\newcommand{\clok}{\mathsf J}
\newcommand{\out}{\mathsf Y}
\newcommand{\firstint}{\mathsf U}
\newcommand{\tog}{\mathsf G}
\newcommand{\lastint}{\mathsf T}
\newcommand{\PiThree}{\Pi^0_3}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\sgn}{sgn}

\definecolor{armblue}{RGB}{0,99,160}
\definecolor{armrust}{RGB}{185,78,10}
\definecolor{armteal}{RGB}{0,122,105}
\title{Competing attractors and the asymptotic optimality\\
of Whittle's index policy}
\author{Haibo Lu\\ \normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study Whittle's index policy for identical finite-state
restless bandits under a hard activation quota and long-run
average reward. Assume rational data, positive transitions,
strict indexability and distinct indices. When the mean dynamics
have finitely many chain recurrent points, we compute the
exponential rates of stationary probabilities. These rates
decide asymptotic optimality unless the fixed point and a
competing orbit tie for the minimum. We prove that no algorithm
settles all ties, even for one fixed arm with only the rational
budget fraction varying. On this arm the per-arm optimality
gap can have the same lower and upper limits as any computable
sequence of rationals in $[0,1]$. We determine the asymptotic
gain at every intervention frequency. Interchanging adjacent
priorities on an exponentially small fraction of dates recovers
asymptotically the entire gap and attains the leading cost of
the hard budget.
\end{abstract}

\section{Introduction}\label{sec:intro}

Whittle's index policy \cite{Whittle} ranks the states of
a single restless bandit and activates the first $K$ of
$N$ identical arms in that order. The ranking is independent
of the available fraction $K/N$. Can an operator tell from
the arm and the budget whether the per-arm loss relative to
the best feasible policy tends to zero as the population
grows? Even if the mean dynamics near the optimal state
distribution forget the starting point in a fixed number
of steps, a second attracting orbit can keep the population
away for exponentially long periods.

We compare stationary probabilities of individual count
vectors approaching the different orbits, first on the
exponential scale. When two orbits tie for the smallest
rate of decay, we prove that no algorithm can always
decide asymptotic optimality. For the same fixed arm we
determine how often an operator needs to change
priorities to recover the loss.

\subsection{The benchmark and the stationary comparison}

At each integer date the controller observes all states
and activates exactly $K$ arms, $0<K<N$. An arm in state
$i$ under action $a\in\{0,1\}$ earns $r_i^a$ and moves
according to $P_i^a$, with $1$ denoting activation. The
state space is finite. Transitions are simultaneous and
conditionally independent given the past and actions. We take rational
rewards and transition probabilities for the computational
questions.
For any initial distribution write
\begin{equation}\label{eq:value}
 \Vopt=\sup_\sigma\limsup_{T\to\infty}\frac1{NT}
     \E_\sigma\sum_{t=0}^{T-1}\sum_{\ell=1}^N
                r_{i_\ell(t)}^{a_\ell(t)},\qquad
 \gap=\Vopt-\Vw ,
\end{equation}
where $i_\ell(t),a_\ell(t)$ are the state and action
of arm $\ell$ and $\sigma$ ranges over all nonanticipating
policies, including randomized ones. Denote the upper
average for $\sigma$ by $V^\sigma_{N,K}$ and the limiting
average under Whittle's policy by $\Vw$. Use a fixed
order of states to break index ties.
For rational $0<q<1$, \emph{asymptotic
optimality} means $G_{N,Nq}\to0$ along all $N$ with $Nq$
integral. The time average at each size comes first.

The Whittle index is the least charge for activation at
which passivity maximizes the single-arm average-reward
Bellman equation in the given state
\cite[Definition~2.1]{GGYpre}. An activation charge
is equivalent to an equal subsidy for passivity, up to
a constant reward per date. Indexability means that
these passive sets grow by inclusion with the charge. We
call indexability \emph{strict} if in every state activation
is uniquely optimal below the index, passivity is uniquely
optimal above it, and both are optimal at it. This implies
the nesting condition of \cite[Definition~1]{GGK}.

For indexable arms with all deterministic stationary one-arm
rules irreducible and aperiodic we give a necessary and sufficient test in
\eqref{eq:slacktest} using the index policy alone. This
test retains a limit over $N$. For a finite calculation
take a rational budget and a strictly indexable arm with
positive rational transitions, rational rewards and distinct
indices.
At proportions $x$ of arms by state let $F_q(x)$ be the
expected next proportions when the ranking assigns mass
$q$ to activation. A point is chain recurrent if it can
return to itself after a positive number of steps with
arbitrarily small errors per step.

If the chain recurrent set is finite, we can certify
finiteness, list the periodic orbits and compute a
stationary rate for each
(\cref{prop:cert,thm:statlog}). For each orbit the
probability of any count vector tending in proportions
to a site of the orbit is $\exp(-Nu+o(N))$, with a
common $u$ for all its sites. The minimum rate is zero.
If the unique fixed point is the sole minimizer, the
index policy is asymptotically optimal. If its rate
is positive, the gap stays bounded away from zero
(\cref{cor:criterion}). Either strict comparison has
a finite certificate whenever it holds.

If the fixed point splits one state's mass strictly
between the actions, it is the sole minimizer if and
only if the gap is \emph{exponentially} small (\cref{cor:exponential}). Whether the gap
vanishes at all in the case of equality is a different
question.

\subsection{The range of losses for one arm}

To describe what happens at equality, we let just the
budget vary in an interval. A rational sequence is \emph{computable} if an algorithm
returns its $j$th term exactly on input $j$. We include
singletons among closed intervals.

\begin{theorem}\label{thm:range}
There exist a finite strictly indexable arm and a closed interval
$I_*\subset(0,1)$ of positive length with rational endpoints
such that the following hold. The arm has positive rational
transitions, bounded rational rewards and distinct indices.
Throughout $I_*$ there are finitely many chain recurrent points.
The orbits of rate zero are precisely the fixed point,
where one state is strictly split, and an attracting
cycle of positive loss.
\begin{claims}
\item For every rational $q\in I_*$, the accumulation set $\operatorname{Acc}(q)$ of
$G_{N,Nq}$ is a closed interval in $[0,1]$. It is also the
accumulation set of $\gap$ for \emph{every} choice of integer
$K=K(N)$ on all sufficiently large sizes with $K/N\to q$.
\item As $q$ ranges over the rationals in $I_*$, the exact family of
sets $\operatorname{Acc}(q)$ is
\begin{equation}\label{eq:spectrum}
 \big\{[\,\liminf_j a_j,\limsup_j a_j\,]\ :\
      (a_j)\text{ a computable rational sequence in }[0,1]\big\}.
\end{equation}
From a program for $(a_j)$ one can compute a closed rational
subinterval $I$ of positive length in $I_*$ such that the
accumulation set is $[\liminf_j a_j,\limsup_j a_j]$ for
\emph{every} choice of $K(N)/N\in I$ at all large sizes.
\item A fixed interchange of two adjacent states in the index
ranking gives a policy of reward $\Vr$ such that
\begin{equation}\label{eq:adjacent}
 \ee^{-CN}\le V-\Vopt\le V-\Vr\le\ee^{-cN}
 \qquad (K/N\in I_*)
\end{equation}
for constants $C,c>0$ and all large $N$. Here $V$ is the value of
the single-arm relaxation in which the activation fraction is
constrained only in time average. This value is constant on $I_*$.
\item For some $C'>0$, uniformly over all $K/N\in I_*$
and all sufficiently large $N$,
\begin{equation}\label{eq:recover}
       (\log N)^{-C'}\le\gap\le 1-(\log N)^{-C'},\qquad
       0\le 1-\frac{\Vr-\Vw}{\gap}\le \ee^{-cN/2}.
\end{equation}
\end{claims}
\end{theorem}

Thus a budget interval of positive width can give any one
of the limiting behaviors in \eqref{eq:spectrum}. The
construction uses a large finite state space and the
widths have no common positive lower bound. Even when
the index policy is asymptotically optimal its gap decays
more slowly than every negative power of $N$. The fraction of the gap
recovered by a fixed change of rank tends to one uniformly
on $I_*$.

\subsection{What can one decide?}

Applying the definition of convergence to a computable
sequence gives a test with three quantifiers. We show
that every decision problem of this form reduces to ours.
A problem belongs to $\PiThree$ if its yes instances
can be described by
$\forall i\,\exists j\,\forall k\,D(e,i,j,k)$, where the variables
are nonnegative integers, $e$ encodes the input and $D$ is a
decidable predicate. It is \emph{complete} if it belongs to this
class and each such problem reduces to it by a computable map
preserving yes and no answers.

\begin{theorem}\label{thm:decision}
For the same arm and interval, with rational $q\in I_*$ as the only
input, each of the following problems is $\PiThree$-complete.
\begin{claims}
\item Is Whittle's policy asymptotically optimal?
\item Does its per-arm reward converge as the population grows?
\end{claims}
The conclusions apply to exact multiples. They also apply to
each fixed computable integer rule satisfying $K(N,q)/N\to q$.
Even given the promise
$G_{N,Nq}\to0$ or $G_{N,Nq}\to1$, neither alternative admits an
algorithm that halts with a positive answer exactly on that
alternative among promised inputs.
\end{theorem}

In this construction every trajectory of $F_q$ approaches
a periodic trajectory. Write $L$ for the period of the
costly attracting cycle, the same at every budget in $I_*$.
The chain recurrent points are exactly the solutions of
$F_q^L(x)=x$.
Their positions vary affinely with $q$. After translation to
the corresponding sites the local maps are identical across
$I_*$ by \cref{prop:local}. Near the strictly split fixed
point even the one-step count law at given $N$ is independent
of the budget. At the other sites the assertion concerns the
mean maps. One can supply the full recurrent set and a procedure
for certified approximation of all stationary rates as additional
input in \cref{thm:decision} by \cref{cor:tie}.

\subsection{How often must one intervene?}

We count a date as an intervention if the vector of activation
counts by state differs from Whittle's at the current counts.
An intervention can reassign many arms and must still activate
exactly $K$ arms. Let $d^\sigma_{N,K}$ be the upper Ces\`aro
average of the probabilities of intervention under $\sigma$.
The gain available at frequency $d$ is
\begin{equation}\label{eq:gain}
       \gain(d)=\sup_{\sigma:\,d^\sigma_{N,K}\le d}
                           (V^\sigma_{N,K}-\Vw).
\end{equation}
For $q_N=K/N$, write $V(q_N)$ for the relaxed value. Then
\[
 V(q_N)-\Vw-\gain(d)
       =\big(V(q_N)-\Vopt\big)+\big(\gap-\gain(d)\big).
\]
The first term is the unavoidable cost of the quota. The second
is the infimum of the losses relative to the hard-budget optimum
over the policies in \eqref{eq:gain}.

For the arm in \cref{thm:range} the gain estimate holds on a
closed interval $J$ containing $I_*$ in its interior.
Uniformly for $K/N\in J$ and $0\le d\le1$, we prove
\[
     \gain(d)=(1+o(1))\min\{\gap,d\,\crit\},
     \qquad \crit=\Tret(1+1/L-V+\Vw),
\]
where $\Tret$ is the largest expected time to reach a
small ball about the fixed point from any starting
counts under the original policy. The cycle has mean
reward $V-1-1/L$. For $d>0$ a rule allowing at most
$\lfloor td\rfloor$ changes in every prefix of $t$ dates
attains the gain to relative error $o(1)$ (\cref{thm:rare}).
Near full recovery this gives no comparable relative estimate
for $\gap-\gain(d)$.

On $I_*$ two policies have the same leading loss relative to
$V$ as the hard-budget optimum (\cref{thm:cap}). One is the
permanent interchange in \cref{thm:range}. The other swaps
a different pair on every visit to a neighborhood of one phase
of the costly cycle. It intervenes on an exponentially small
fraction of dates. The uniform guarantee for arbitrary prefix
allowances concerns the gain alone.

To first order the frequency
needed to recover a fraction $1-o(1)$ of the gap is
$\gap/\crit=\exp(-N B(q)+o(N))$ at $K/N=q\in I_*$.
The rate $B(q)$ is computable and decreases strictly
with the budget (\cref{thm:barrier}).

\subsection{Attraction, stationary weights and computation}

In continuous time Weber and Weiss \cite[Theorem~2 and
Section~4]{WW} prove asymptotic optimality under indexability
when the fluid equations have neither limit cycles nor chaotic
solutions. In their four-state example they identify a cycle by
numerical integration. Verloop \cite[Conditions~4.10, 4.12,
Proposition~4.14 and Section~6]{Verloop} proves asymptotic
optimality for priorities derived from a relaxed optimum
under global attraction and conditions on the invariant laws.
For discounted rewards, Ghosh et al.\
\cite[Theorem~1 and Example~2]{Ghosh} give indexable examples
in which the ratio of optimal to Whittle reward grows without
bound as the discount factor tends to one, even for identical arms.

In the synchronous average-reward model, Gast, Gaujal and
Yan \cite[Theorem~3.2, Remark~3.2]{GGYpre} prove
exponential convergence under unichain, indexability,
uniform global attraction and nonsingularity assumptions,
and discuss cycles. Their necessary and sufficient
conditions in \cite[Theorem~2]{GGYmor} concern a fixed
finite horizon. Their infinite-horizon result for linear
programming priorities \cite[Theorem~13]{GGYmor} assumes
global attraction. Goldsztajn and Avrachenkov
\cite[Theorem~1]{GA} allow continuous limiting controls
when the reward of every fluid trajectory converges to the
relaxed optimum. At a singular fixed point, where
the quota cuts between states, attraction from every
start can coexist with a gap of order $1/\log N$
\cite[Theorem~3.1]{Lu}. In \cref{thm:range} the fixed
point splits a state strictly and coexists with a costly
attracting cycle throughout $I_*$.

Other controls can approach the relaxation without global
attraction of the index dynamics. In particular the
two-set policy of Hong et al.\ \cite[Theorem~1]{HXexp}
has an exponential bound under their unichain, neutral-state,
stability, feasibility and rounding conditions. Their
all-policy lower bound \cite[Definition~2 and Theorem~2]{HXexp}
requires an unstable direction absent from our construction.
For a rolling linear program, Gast and Narasimha
\cite[Assumptions~1--4 and Theorem~2]{GN} give a bound with
a horizon tolerance and an exponential term under ergodicity,
nondegeneracy, local stability and uniqueness assumptions.
Our recovery question fixes the original priority as the rule
on all but a prescribed fraction of dates.

Papadimitriou and Tsitsiklis \cite[Theorem~4]{PT} prove
PSPACE-hardness of minimizing average cost in a finite restless
bandit system with one activation per date and deterministic
transitions. Gamarnik \cite[Theorem~2]{Gamarnik} proves that
testing whether the stationary mass at the origin is at most
a rational threshold is undecidable for irreducible constrained
random walks on an unbounded orthant, even with a linear
Lyapunov function supplied. For the arm in \cref{thm:decision}
both rewards in \eqref{eq:value} are computable at each size.
For a general saturated linear
map, convergence to zero from every start is undecidable
\cite[Theorem~2.1]{BBKT}. As observed in
\cite[discussion after Theorem~3]{GGY}, this leaves open the
corresponding attraction test for the restricted family of
Whittle maps. On $I_*$ a second attractor always exists.

The issue is how the stochastic population divides its time
between the attractors. Invariance under the mean map
\cite[Theorem~1]{BLB} leaves these weights open. Marsan and
Sablik \cite[Theorems~5.1, 6.4 and Corollary~6.5]{MS}
study zero-noise limits of stationary measures for cellular
automata on the integer line. In Section~6 they keep the
automaton fixed and vary a real bias in the noise. Here the
only input in \cref{thm:decision} is a rational quota, and
we need the loss relative to the feasible optimum.

We obtain the weights from two waiting times and the
probability of entering the
costly cycle after a rare excursion. During the excursion,
the budget controls how often each of two accumulating
fluctuations enters a comparison. We derive their joint
Gaussian limit.
The transitions and quota implement a finite set of
clipped affine operations. These operations determine
the frequencies during a transient near a third periodic orbit.

\paragraph{Organization.}
\Cref{sec:comparison,sec:actions} give the test and a
three-state application. \Cref{sec:transfer} reduces
\cref{thm:range,thm:decision} to a single formula for
the gap. \Cref{sec:balance} derives the required stationary
weights from stopped observations. In
\cref{sec:arm,sec:mechanism} we construct the arm and
prove the formula. \Cref{sec:recovery,sec:exponent}
compare the gain from changing priority with the cost
of the quota. \Cref{sec:estimates} gives the probability
estimates for the general test.
\Cref{app:updates,app:orbits} verify the deterministic
construction. \Cref{app:waits,app:test,sec:calibration}
give the waiting times and selection probabilities.
\Cref{app:cost} establishes the estimates for the two
changes of priority.

\paragraph{Conventions and notation.}
Probability vectors, including $P_i^a$, are columns.
We use the maximum norm unless stated otherwise.
Balls in the simplex use
$\|x-y\|_{\TV}=\tfrac12\sum_i|x_i-y_i|$.
Write $[x]_b=\min(b,\max(0,x))$ for $b\ge0$ and $[x]=[x]_1$.
For the general test we distinguish a limiting budget $q$
from $q_N=K/N$. In the fixed-arm construction $q=K/N$
in finite-size calculations and may vary with $N$.
A rational interval has rational endpoints. Logarithms
without a subscript are natural.

\section{The hard budget and the single-arm relaxation}\label{sec:comparison}

We first establish the benchmark for the original allocation.
The comparison with a single arm will let us study only the
stationary law of the priority when testing whether its
gap vanishes. We keep the one-arm hypotheses of
\cite[Section~2.1]{Lu} in this comparison. In particular
we allow zero transition probabilities.

\subsection{Counts and optimality at a charge}

Write $\mathcal X$ for the finite state space. Through
\cref{sec:generaltest} suppose the arm is indexable and
each deterministic stationary one-arm rule induces an
irreducible, aperiodic chain. We use a prescribed order
among equal indices. At each size take the same initial
distribution for all policies. The limit comparison holds
for real data and any limiting budget $0<q<1$. Computability
statements use rational input. We distinguish the limiting
budget $q$ from $q_N=K/N\to q$ and write
$\Delta_N$ for the grid of state proportions at size $N$.

Let $\Delta$ denote the state simplex, with states numbered
in priority order. For $x\in\Delta$ write
\begin{equation}\label{eq:priority}
 z_i^1(x,q)=\clb{q-\sum_{j<i}x_j}{x_i},\qquad
 z_i^0(x,q)=x_i-z_i^1(x,q),\qquad
 F_q(x)=\sum_{i,a}z_i^a(x,q)P_i^a .
\end{equation}
The vector $z(x,q)$ records the state and action proportions.
Both $z$ and $F$ are continuous piecewise affine functions
of $(x,q)$ with a finite rational subdivision. For rational
transition data both maps have rational affine pieces.

The finite count vector divided by $N$ is denoted by $M_t$.
At every grid point the masses $Nz_i^a(x,q_N)$ are integers, and
$\E(M_{t+1}\mid M_t)=F_{q_N}(M_t)$ under the priority. The functions
in \eqref{eq:priority} are uniformly Lipschitz in $(x,q)$.

For any fixed priority write
$\zeta_{t+1}=M_{t+1}-F_{q_N}(M_t)$, using the mean map of that priority.
Conditional on the observed past at time $t$, Hoeffding's
inequality on each coordinate gives, for $u>0$,
\begin{equation}\label{eq:innovation}
     \Prob\{\|\zeta_{t+1}\|>u/\sqrt N\mid\mathcal F_t\}
                      \le 2|\mathcal X|\exp(-2u^2),
\end{equation}
where $\mathcal F_t$ records the history through observation of $M_t$.
The same estimate holds for any prescribed feasible allocation
at the current counts, centered at its own mean.
For a fixed sequence of priority orders over a bounded
number of steps, uniform Lipschitz continuity and a union
bound give probability at most $C_1\exp(-c_1N)$ of missing
a fixed neighborhood of the corresponding mean endpoint.

For a real activation charge $\nu$ write $g_\nu$ for the optimal
charged single-arm reward and $h_\nu$ for the bias.
The Bellman equation and the nonnegative slacks are
\begin{equation}\label{eq:bellman}
 g_\nu+h_{\nu,i}=\max_{a=0,1}
       \{r_i^a-\nu a+(P_i^a)\trans h_\nu\},\qquad
 c_i^a(\nu)=g_\nu+h_{\nu,i}-r_i^a+\nu a-(P_i^a)\trans h_\nu .
\end{equation}
Here the bias is defined up to an additive constant.
We recall how these assertions follow from the one-arm
occupation constraints. The time-average relaxation is
the linear program (LP)
\begin{equation}\label{eq:lp}
 V(q)=\max\left\{\sum_{i,a} r_i^a z_i^a\ :\
  z\ge0,\quad \sum_a z^a=\sum_{i,a}z_i^aP_i^a,\quad
  \sum_{i,a}z_i^a=1,\quad \sum_i z_i^1=q\right\}.
\end{equation}
Any limit of expected time-averaged state-action proportions
under the hard budget satisfies these constraints with $q_N$
in place of $q$, by telescoping the state counts.
Conversely, condition a feasible occupation on its state
to define a stationary one-arm rule, choosing either
action if the state has zero mass. Its transition graph
contains that of a deterministic rule, so its invariant
law is unique and positive. By balance, this law is the
state marginal of the occupation. The LP is feasible at
every fraction by mixing the occupations of the all-active
and all-passive rules.

Omit the last constraint in \eqref{eq:lp} and maximize the
reward net of $\nu$ per activation. The dual minimizes $g$
under $g+h_i\ge r_i^a-\nu a+(P_i^a)\trans h$ for all
$i,a$. By LP duality and full support at the optimum, a
minimizer has equality for some action in every state.
This gives \eqref{eq:bellman}. Indeed summing its inequalities
bounds every policy's upper average by $g$, attained by
choosing maximizers. A stationary rule is optimal exactly
when it uses only zero-slack actions. The Poisson equation
of any one such rule gives uniqueness of the normalized
bias since the rule is irreducible.

The value $V(q)$ is concave and piecewise affine. If $\nu$
is a supporting slope at $q$, then $V(q)=g_\nu+\nu q$.
Indeed maximizing $V(u)-\nu u$ over all activation fractions
$u$ is the single-arm problem at charge $\nu$ by the preceding
occupation argument. Thus a feasible occupation at $q$ is
optimal precisely when it uses only zero-slack actions at
$\nu$. For the priority put
\begin{equation}\label{eq:cost}
 c_{q,\nu}(x)=\sum_{i,a}z_i^a(x,q)c_i^a(\nu),\qquad
 V(q_N)-\Vw=\int c_{q_N,\nu_N}(x)\,\stat(\dd x),
\end{equation}
where $\nu_N$ supports $V$ at $q_N$. Here $\stat$ is the
Ces\`aro limit of the laws of $M_t$ under Whittle's policy.
It is stationary and can depend on the initial law.
For a finite chain it is the mixture of stationary laws on
its closed classes with weights given by the probabilities
of eventually entering them. We write $c_q=c_{q,0}$ when
the supporting charge is zero. Equation \eqref{eq:cost}
follows by summing \eqref{eq:bellman} in stationarity.

For rational input and initial law we can compute the
slacks, indices and stationary comparison at each size.
To find the indices, enumerate deterministic stationary
one-arm rules, called selectors. The gain and normalized
bias of each selector are rational affine functions of the
charge by its Poisson equation. The inequalities for that selector to attain the
maximum in \eqref{eq:bellman} are therefore rational linear
inequalities. This gives all optimal actions including ties,
since any maximizing action can be extended to a maximizing
selector. Thus each state's set of charges at which
passivity is optimal is a finite union of closed intervals
or rays. At extreme charges the constant action rules are
strict since their normalized biases are independent of
the charge. We can check that each passive set of charges
is an upper ray and compute its least point, the Whittle
index. Additional ties above it are allowed here.

At fixed $N,K$, every entry of the count kernel is a finite convolution of multinomial
probabilities. Closed classes, absorption probabilities and
their stationary laws require only graph search and
rational linear equations.

\subsection{An optimality criterion allowing zero entries}
\label{sec:generaltest}

We want a test using the original allocation and single-arm
slacks, even when the population chain has several classes.
For this we need that the best hard-budget policy approaches
the relaxation. Gast, Gaujal and Yan
\cite[Section~2.1 and Theorem~1]{GGY} give a square-root
bound for a fixed budget fraction with rational transitions
under their population recurrence assumption. Hong et al.\
\cite[Algorithm~1]{FTVA} couple the controlled arms with
independent virtual arms. Their later policies
\cite[Assumption~1 and Theorems~1--2]{HX} achieve the
square-root order under an aperiodic unichain assumption on
an optimal LP policy. Here we plan the allocations over
blocks of fixed length using the evolving state proportions.
This gives a common constant for all quotas under our
single-arm hypothesis.

\begin{theorem}\label{lem:match}
Uniformly in $0<K<N$ and in the initial law,
\begin{equation}\label{eq:rootloss}
          0\le V(q_N)-\Vopt\le C/\sqrt N
\end{equation}
for an arm-dependent constant $C$. Fix a supporting charge
$\nu$ at $q$ and put
\[
          D_N(x)=\sum_{i,a:\ c_i^a(\nu)>0}z_i^a(x,q_N).
\]
Then along any $q_N\to q$,
\begin{equation}\label{eq:slacktest}
 \gap\to0\quad\Longleftrightarrow\quad
   \stat\{x:D_N(x)>\epsilon\}\to0
                   \quad\text{for every }\epsilon>0 .
\end{equation}
\end{theorem}

\begin{proof}
The first inequality of \eqref{eq:rootloss} follows from
the occupation constraints. To attain the bound we follow
an optimal one-arm rule on the mass common to the current
and target distributions at the start of a block. We use the
remaining mass to meet the quota. We first describe this
construction at the level of proportions and then implement
it at finite size.

\prstep{1}{A block with strict contraction}
Choose an optimum $z^*$ of \eqref{eq:lp} at $q_N$ with
state law $p$, and write $R$ for the transition matrix
under the corresponding conditional rule. There exist
$h\ge1$ and $\epsilon_0>0$, independent of $q_N$, with
every entry of $R^h$ at least $\epsilon_0$. Indeed every
deterministic rule has a strictly positive $h$th power
for a common $h$ by irreducibility and aperiodicity.
Using a most probable action in each state gives a
deterministic transition matrix $R_0$ with $R\ge R_0/2$
entrywise. Thus $R^h\ge 2^{-h}R_0^h$, and there are only
finitely many such $R_0$.

At a block start $x$, write $a_i=\min(x_i,p_i)$ and
$r=\|x-p\|_{\TV}$. Give the subpopulation $a$ the
conditional rule of $z^*$ for $h$ dates. Its mass at
date $j$ in the block is $R^j a\le p$. The missing mass
$R^j(p-a)$ would have used some amount in $[0,r]$ of
activation. Assign this amount arbitrarily among the
remaining mass $r$, then propagate it by the assigned
transition columns. Thus the total is $q_N$ on every
date. At the end the two distributions being compared
are $R^h a$ plus, respectively, some mass of size $r$
and $R^h(p-a)$. The latter has every entry at least
$\epsilon_0r$, so the two remainders overlap by at least
$\epsilon_0r$. The endpoint is within $(1-\epsilon_0)r$
of $p$ in total variation. The per-arm reward at each
date differs from $V(q_N)$ by at most the reward range
times $r$.

\prstep{2}{Following the block with integer counts}
Use these planned allocations from the actual block
start. If the observed and planned state vectors differ
by $u$ in total variation, match the common mass with
its planned actions and distribute the remaining active
quota on the unmatched mass. Round the active counts
in each state down and fill the remaining places in
states with fractional remainders. The state-action
distribution then differs from the plan by at most
$u+|\mathcal X|/N$ in total variation, and exactly $K$
arms are active. The distance between conditional means
is at most this same bound. The expected distance from
the actual conditional mean is $O(N^{-1/2})$ by coordinate
variances. Thus throughout a block the conditional
expected error from the planned state and allocation is
$O(N^{-1/2})$, since $h$ is fixed.

For the distance $r'$ at the next block start we have
$\E(r'\mid x)\le(1-\epsilon_0)r+C_1/\sqrt N$. Iterating
and averaging over blocks gives upper average expected
distance at block starts at most $C_1/(\epsilon_0\sqrt N)$.
The reward comparison in Step 1 and the allocation error
now give the second inequality of \eqref{eq:rootloss},
even for a lower average of the constructed rule.

\prstep{3}{The limiting price}
Summing the slacks at $\nu$ gives
\[
 \int c_{q_N,\nu}\,\dd\stat-\gap
       = g_\nu+\nu q_N-V(q_N)+V(q_N)-\Vopt
       =O(|q_N-q|+N^{-1/2})
\]
by piecewise linearity and \eqref{eq:rootloss}. The
integrand is bounded above and below by positive
constants times $D_N$, using the finite list of positive
slacks. If this list is empty both functions vanish.
Since $0\le D_N\le1$, convergence of its mean to zero
is equivalent to the right side of \eqref{eq:slacktest}.
\end{proof}

For rational data and rational $q$, fix a computable
convention for the rational starting laws. Use exact multiples or
any fixed computable integer quota rule with $q_N\to q$.
The entire class of this subsection then admits a
$\PiThree$ test. For a rational supporting charge it is
\[
   \forall l\ge1\quad\exists n\quad\forall N\ge n
          \qquad \int c_{q_N,\nu}\,\dd\stat\le1/l ,
\]
restricting $N$ to admissible sizes. For the same starting
laws, the Cauchy criterion gives a $\PiThree$ test for
convergence of $\Vw$. To test asymptotic optimality uniformly
in the initial law, maximize the integral at each size over
the finitely many pure starts. All three problems are
$\PiThree$-complete by \cref{thm:decision}, since in its
positive examples the two rewards are independent of the start. The equivalence in
\eqref{eq:slacktest} itself needs no computability
assumption on the laws or quotas.

\subsection{Which orbits can earn the relaxed value?}

From here on assume that the transitions are positive and
rational, the rewards rational and the indices distinct
under strict indexability. Put
$p_{\min}=\min_{i,j,a}P_i^a(j)>0$. Positivity gives a
particularly simple justification of the finite benchmark.

\begin{lemma}\label{lem:finite}
At fixed $N,K$, $\Vopt$ is independent of the initial
law and is attained by a stationary deterministic rule
on counts. It is rational and computable for rational
data. The same conclusions hold for a single arm under
any fixed rational charge.
\end{lemma}

\begin{proof}
Given the history, a labeled policy makes a randomized
choice of feasible action counts. Conditional on this
choice and the current counts, the per-arm reward and law
of the next counts do not depend on the labels selected.
Every entry of every count transition row is at least
$p_{\min}^N$, by prescribing one destination per label.
Thus the same occupation and LP duality argument as for
\eqref{eq:bellman}, now on the count space with feasible
action counts as actions, gives an average-reward Bellman
equation. Summing its inequalities bounds the upper average
of every policy by its gain. A maximizing selector attains
it. Enumeration of selectors and rational linear equations
give the value.
\end{proof}

We next relate the rewards of periodic trajectories of
$F_q$ to \eqref{eq:lp}. Here $q$ can be real.

\begin{lemma}\label{lem:freeorbit}
For every $q\in(0,1)$, $F_q$ has a unique fixed point
$\pi=\pi(q)$. The optimizer of \eqref{eq:lp} is $z(\pi,q)$
and is unique. Both are continuous piecewise rational
affine functions of $q$. If there are only finitely many
periodic points, every other periodic orbit has
mean reward strictly less than $V(q)$.
\end{lemma}

\begin{proof}
Fix a supporting charge $\nu$. By strict indexability
and distinct indices, at most one state can use both
actions at zero slack. All states with higher indices must
be active and all with lower indices passive. Hence at any
$x$ a zero-slack allocation with budget $q$, if it exists,
equals $z(x,q)$. On the convex set where it exists the
allocation is affine. Only the amount in the tied state
can remain to be determined by the budget.

Every LP optimizer consequently has a fixed point as state
marginal. Conversely at a fixed point use as charge the index
of the last state receiving activation. The resulting
occupation has zero slack and is optimal.

At a charge with no tie the unique maximizing selector has
a unique invariant law. At a tie in state $k$, every
maximizing occupation for that charge is a convex combination
of those of the two selectors differing at $k$. Indeed both
state masses at $k$ are positive, so a mixture can match the
conditional active probability there. The resulting conditional
rule has a unique invariant law. The two selectors have
distinct activation fractions. Otherwise, since their
charged rewards agree, they would agree at all charges.
This is impossible at a slightly higher charge, where the
passive choice at $k$ remains optimal and the active one
has strictly positive slack. Thus fixing $q$ determines the
mixture. The finitely many selectors have rational occupations,
so this also proves the piecewise affine assertion. Continuity
follows by compactness and continuity of $V$.

The mean occupation on a periodic orbit is feasible. If
optimal, all its sites would have zero slack at the original
supporting charge. Mixing each site with $\pi$ in a common
proportion gives a periodic motion by affineness. A nonconstant
orbit would therefore give infinitely many periodic points.
\end{proof}

A \emph{strict split} at $\pi$ means that one state $k$
receives positive mass of both actions in $z(\pi,q)$. Its
index then supports $V$ throughout a neighborhood of $q$,
since the two activation fractions in the proof of
\cref{lem:freeorbit} bracket $q$ strictly. At a cut between
states any charge strictly between the neighboring indices
supports $V$ at $q$.

\section{What the recurrent set determines}\label{sec:actions}

The one-arm comparison in \cref{lem:freeorbit} gives a reward
test for each periodic orbit. To use it we need to know which
orbits carry stationary mass. We first show how to certify
finiteness of the chain recurrent set. We then compute the
rates governing stationary probabilities and isolate
the case in which the rates leave the optimality question open.

\subsection{A finite certificate for the recurrent points}

A point is \emph{chain recurrent} for $F_q$ if for every
$\epsilon>0$ it belongs to a nonempty circular list $(x_j)$
in the simplex with $\|x_{j+1}-F_q(x_j)\|_{\TV}\le\epsilon$
at every link, including the closing one. A limit of points
on such lists with errors tending to zero is chain recurrent,
by changing the two ends at the selected point and using
continuity. All accumulation points of any forward trajectory
are chain recurrent, by joining two late visits near the
point. The same argument applies to accumulation in the
past on a two-sided trajectory.

We need no period bound as input. The following search uses
the local form of the priority at the boundaries of its
affine pieces.

\begin{proposition}\label{prop:cert}
If the chain recurrent set of $F_q$ is finite, it consists of
periodic orbits and every forward trajectory approaches one
of them with a fixed phase. For rational data, including $q$,
there is an algorithm that halts exactly in this case and
lists all these points as rational vectors.
\end{proposition}

The proof is in \cref{sec:estimates}. It combines a finite
mesh test outside small balls about candidate sites with
a linear test in the balls. At the latter step a trajectory
with arbitrarily small displacements from a periodic orbit
can be magnified because the local map about each site is
positively homogeneous after recentering.

\subsection{The cost of moving to another state distribution}

The probabilities of paths between the listed sites depend
on how the population can depart from its conditional mean.

We use minimum accumulated action as in the study of transitions
between limit sets by Freidlin and Wentzell
\cite[Chapter~6, Sections~2--4]{FW}. Kifer
\cite[p.~1676]{Kifer} develops the discrete-time theory for
perturbations of deterministic maps and Markov chains.
For continuous-time interacting jump processes, Borkar and Sundaresan
\cite[Assumption~(B) and Theorem~2.2]{BS} obtain an invariant
measure large deviation principle under conditions including
a finite collection of equivalence classes covering all
$\omega$-limit sets. Here a single step moves the whole
population. We need bounds for the probability of each
individual count vector, uniformly as the grid and the quota
change. Our proof gives computable errors on the logarithmic
scale.

For probability vectors $v,w$ write
$D_{\rm KL}(v\Vert w)=\sum_{j:v_j>0}v_j\log(v_j/w_j)$,
infinite unless $\operatorname{supp}v\subseteq
\operatorname{supp}w$. In the following definition $z=z(x,q)$
is the original allocation of \eqref{eq:priority}.

\begin{definition}\label{def:action}
For $x,y\in\Delta$ put
\begin{align}
 I_q(x,y)&=\min_{\sum_{i,a}z_i^a v_i^a=y}
          \sum_{i,a}z_i^a D_{\rm KL}(v_i^a\Vert P_i^a),
                                      \label{eq:action}\\
 D_q(x,y)&=\inf_{\substack{n\ge1,\ x_0=x,\ x_n=y}}
              \sum_{j=1}^n I_q(x_{j-1},x_j),          \label{eq:quasi}
\end{align}
where $x_j,v_i^a\in\Delta$. The sum in \eqref{eq:quasi}
is the action of the path. The path must have positive
length even when $x=y$. For sets of endpoints take
infima over their points.
\end{definition}

Write $M$ for a rational number greater than
$\log(1/p_{\min})$. Every one-step cost is at most $M$,
by using $v_i^a=y$. We give both the one-step and passage
estimates here, with proofs in \cref{sec:estimates}.

\begin{lemma}\label{lem:onestep}
The function $I_q(x,y)$ satisfies
\begin{equation}\label{eq:discrepancy}
       I_q(x,y)\ge2\|y-F_q(x)\|_{\TV}^2,\qquad
       I_q(x,F_q(x))=0 .
\end{equation}
Also $I_q$ has a computable modulus
$\Omega(d)=C\sqrt d$, with $d$ the sum of the change in
quota in absolute value and the two total variation
distances. For grid data the transition kernel $P_{\rm W}$ of the
original order satisfies
\begin{equation}\label{eq:steplog}
       \left|-\frac1N\log P_{\rm W}(x,y)-I_{q_N}(x,y)\right|
                       \le C\log(N+1)/N
\end{equation}
with computable $C$.
\end{lemma}

\subsection{Replacing arbitrarily long paths by bounded segments}

We need estimates for hitting a given grid point over
an exponentially growing number of dates. We retain only a bounded
number of segments of each path. Write $E_0,\ldots,E_s$ for the periodic orbits,
$E_0=\{\pi\}$, and assume these form the finite chain
recurrent set. For each $E_i$ choose
$x_i\in\Delta_N$ within $|\mathcal X|/N$ of a prescribed
site, and write $\tau_y^+$ for first positive entry to $y$
under Whittle's order.

All bounds below are for a fixed rational $q$ or uniformly
for $q$ in a given closed rational interval on which a
complete list of distinct recurrent sites is supplied as
rational affine functions of $q$ with fixed permutation.
In the latter case we assume the list is valid throughout,
including at irrational $q$. A continuous function is
called computable here if one can approximate it at
rational points and obtain a uniform modulus of continuity
to any prescribed rational accuracy.

\begin{lemma}\label{lem:boundedpaths}
Given any rational $\eta>0$, one can compute integers
$n_0,N_0$ and rationals $\gamma,\delta_0>0$ such that,
for $H_N=\lfloor\ee^{\gamma N}\rfloor$,
\begin{equation}\label{eq:shortpath}
 \ee^{-N(D_q(x,y)+\eta)}
 \le\Prob_x(\tau_y^+\le n_0)
 \le\Prob_x(\tau_y^+\le H_N)
 \le\ee^{-N(D_q(x,y)-\eta)}
\end{equation}
for all $N\ge N_0$, $|q_N-q|<\delta_0$ and $x,y\in\Delta_N$.
Moreover $D_q$ is continuous and computable jointly in
$(q,x,y)$ on the specified domains, and
\begin{equation}\label{eq:anchored}
 D_q(x,x_i)=D_q(x,E_i)+o(1),\qquad
               \min_i D_q(x,E_i)=0 .
\end{equation}
The errors are uniform with effective size bounds.
\end{lemma}

The key to \eqref{eq:shortpath} is that most of a very
long path can be omitted when estimating its action.
Between the first and last visits to a small ball about
a recurrent point, one can connect the endpoints cheaply
by following one period. The retained segments outside
the balls are short except on events of arbitrarily high
exponential cost. One sums over possible times of the
retained segments, leaving their intervening histories
unrestricted.

\subsection{The stationary weights on a logarithmic scale}

We observe the count chain at a geometrically distributed
number of visits to the representatives. This preserves
their relative stationary weights and permits intervening
visits to other representatives. We can therefore use unrestricted paths in
\eqref{eq:quasi}.

\begin{definition}\label{def:trees}
Give the arc $i\to j$ between distinct orbits the weight
$D_{ij}=D_q(E_i,E_j)$. Put $D_{ii}=0$. Let $T_i$ be the
minimum sum of arc weights in a spanning tree directed to $i$,
meaning that every other vertex has one outgoing arc and
reaches $i$ by following arcs. For one vertex the sum is
zero. Define
\begin{equation}\label{eq:U}
 u_i=T_i-\min_j T_j,\qquad
 U_q(y)=\min_i\{u_i+D_q(E_i,y)\}.
 \end{equation}
\end{definition}

Within a periodic orbit the sites communicate at zero cost,
so we may use any site in an endpoint orbit when computing
these path costs. The following theorem gives the probabilistic
interpretation of \eqref{eq:U}.

\begin{theorem}\label{thm:statlog}
Suppose the arm is strictly indexable with distinct indices,
positive rational transitions and rational rewards. Suppose
the chain recurrent set is finite at a rational $q\in(0,1)$.
For any integer quotas with $K/N\to q$,
\begin{equation}\label{eq:statlog}
     -\frac1N\log\stat(y)=U_q(y)+o(1)
                       \qquad(y\in\Delta_N),
\end{equation}
where $U_q$ is continuous and computable,
\begin{equation}\label{eq:zeros}
      U_q|_{E_i}=u_i,\qquad \{U_q=0\}=\bigcup_{i:u_i=0} E_i .
\end{equation}
This holds also at real $q$ on the budget intervals
specified before \cref{lem:boundedpaths}. The error
is uniform on the grid and on each such interval.
For any rational tolerance one can compute $N_0$ and
$\delta_0>0$ ensuring that tolerance for all $N\ge N_0$
and $|K/N-q|<\delta_0$.
\end{theorem}

\begin{proof}
We compute the probabilities of visits to the selected
points, their stationary weights and the other grid
probabilities. We then identify the zero set in \eqref{eq:zeros}.

\prstep{1}{Visits to a finite list of grid points}
Put $S_N=\{x_0,\ldots,x_s\}$, whose elements are distinct
for large $N$. Write $\tau_S^+$ for first positive entry
to a set $S$. By \eqref{eq:anchored} and iteration of
the lower bound in \eqref{eq:shortpath} we have
\begin{equation}\label{eq:tracehit}
 \sup_x\E_x\tau_{S_N}^+\le\exp(o(N)),\qquad
 \sup_x\Prob_x(\tau_{S_N}^+>H_N-1)
                          \le\exp(-(M+1)N)
\end{equation}
for $H_N=\lfloor\ee^{\gamma N}\rfloor$ with any fixed
$\gamma>0$, for large $N$. Here $M$ is the path bound
following \cref{def:action}. For the tail, take tolerance
less than $\gamma/4$, so each fixed block has conditional
hit probability at least $\exp(-\gamma N/2)$ after
increasing the size and decreasing the permitted budget
error.

Let $Q_{ij}=\Prob_{x_i}(M_{\tau_{S_N}^+}=x_j)$ and put
$p=\sum_{k\ge1}2^{-k}Q^k$. For $i\ne j$ we claim
\begin{equation}\label{eq:traceij}
                  -N^{-1}\log p_{ij}=D_{ij}+o(1).
\end{equation}
Indeed, using $H_N$ from \eqref{eq:shortpath},
\begin{align*}
  2^{-n_0}\Prob_{x_i}(\tau_{x_j}^+\le n_0)
            &\le p_{ij}\\
            &\le\Prob_{x_i}(\tau_{x_j}^+\le H_N)
                   +N^2\ee^{-(M+1)N}+2^{-N^2}.
\end{align*}
An arrival within $n_0$ dates is among the first $n_0$
visits. For the upper bound truncate at $N^2$ visits
and apply \eqref{eq:tracehit} with exponent $\gamma/2$
to each time between visits. Now use \eqref{eq:shortpath}
and $D_q(x_i,x_j)=D_{ij}+o(1)$ from
\eqref{eq:anchored} and continuity at the initial site.

\prstep{2}{Probabilities of the selected points}
The stationary restriction to $S_N$, normalized there, is
invariant for the matrix of next visits, including returns
to the same point. Indeed in a two-sided stationary realization
sum the probabilities of paths starting at the last visit
to $S_N$ strictly before the terminal date. The probabilities of all such paths add
to the mass at each terminal point in $S_N$, since the
finite irreducible chain visits it in the past almost surely.
The same decomposition at all terminal states gives the
occupation identity
\begin{equation}\label{eq:kac}
       \int f\,\dd\stat=\sum_{x\in S}\stat(x)
                  \E_x\sum_{t<\tau_S^+} f(M_t)
\end{equation}
for any nonempty set $S$ on the grid and bounded $f$. Here
one takes the last visit up to and including the terminal
date. In particular $\stat(S_N)\ge\exp(-o(N))$ by
\eqref{eq:tracehit}.

By the Markov chain tree formula
\cite[Corollary~9.11]{AF}, the invariant weight at each
vertex of a finite irreducible chain is proportional to
the sum over trees directed to that vertex, each weighted
by the product of its transition probabilities. The
normalized restriction is invariant under $Q$ and
therefore under $p$. The latter is positive by irreducibility
of $Q$. Applying the formula to $p$ with \eqref{eq:traceij}
and normalizing gives
\begin{equation}\label{eq:traceu}
                -N^{-1}\log\stat(x_i)=u_i+o(1).
\end{equation}

\prstep{3}{All grid probabilities}
For a lower bound on $\stat(y)$ use
$n_0\stat(y)\ge\stat(x_i)\Prob_{x_i}(\tau_y^+\le n_0)$
for each $i$ and apply \eqref{eq:shortpath}. For the upper
bound, in a stationary interval from 0 to $H_N$, take a
visit to $S_N$ before the terminal date. The probability
of no such visit is bounded by \eqref{eq:tracehit}. A union
bound over possible dates of a visit gives
\[
   \stat(y)\le\ee^{-(M+1)N}
         +H_N\sum_i\stat(x_i)\Prob_{x_i}(\tau_y^+\le H_N).
\]
Use \eqref{eq:shortpath} with arbitrarily small tolerance
and $\gamma$ arbitrarily small, together with
\eqref{eq:traceu}. This proves \eqref{eq:statlog} since
$U_q\le M$. All these errors have effective size and budget
bounds. The logarithm of a sum over the finite trees differs
from the largest logarithm by at most the logarithm of the
number of trees, and the factor $H_N$ costs at most $\gamma$
on dividing the logarithm by $N$. All other errors come from
\cref{lem:boundedpaths}, endpoint changes and
\eqref{eq:tracehit}. Computability of $U_q$ follows from finite minima and
\cref{lem:boundedpaths}.

\prstep{4}{The zero set}
For $i\ne j$, adding $i\to j$ to a minimizing tree at $i$
and removing the outgoing arc at $j$ proves $u_j\le u_i+D_{ij}$.
Hence $U_q=u_j$ on $E_j$. Two distinct orbits cannot have
zero cost in both directions. Otherwise by joining paths
of vanishing cost we obtain circular lists of vanishing
step discrepancy through both orbits. Every site of the
lists is eventually near the finite recurrent set, by the
limit observation before \cref{prop:cert}. All steps would
then respect the permutation, a contradiction.

If $u_i=0$ there can be no $D_{ij}=0$ with $j\ne i$.
Indeed the cycle formed by adding $i\to j$ to a minimizing
tree at $i$ must contain a positive arc, since otherwise
$D_{ji}=0$. Removing it would give a tree of smaller weight.
Finally, $U_q(y)=0$ requires $u_i=D_q(E_i,y)=0$ for some
$i$. A forward limiting orbit of $y$ has zero cost from
$y$, so it must be $E_i$. Closing paths through this orbit
shows $y$ is chain recurrent and belongs to $E_i$.
\end{proof}

We can now separate budgets where the fixed point is selected
on the exponential scale from those where a comparison on a
finer scale is necessary.

\begin{corollary}\label{cor:criterion}
Let $l_i$ be $V(q)$ minus the mean reward on $E_i$ for the
original priority. In the setting of \cref{thm:statlog},
\begin{equation}\label{eq:criterion}
       \min_{i:u_i=0} l_i\ \le\ \liminf_N\gap
           \ \le\ \limsup_N\gap\ \le\ \max_{i:u_i=0} l_i .
\end{equation}
In particular $T_0<\min_{i>0}T_i$ implies asymptotic optimality,
and $T_0>\min_{i>0}T_i$ implies a positive lower limit for the gap. Each
strict comparison at a rational budget admits a terminating
certificate whenever it holds and the chain recurrent set is finite. The minimum
of the empty set is $+\infty$.
\end{corollary}

\begin{proof}
Any weak limit of the stationary laws is supported on
$\{U_q=0\}$. Indeed \eqref{eq:statlog}, compactness, continuity
and $|\Delta_N|\le(N+1)^{|\mathcal X|}$ give exponential
exclusion outside every fixed neighborhood of the zero set.
The weak limit is invariant under $F_q$, since on continuous
test functions the one-step expectation converges uniformly
on the grid to evaluation at $F_q$ by \eqref{eq:innovation}
and continuity. Thus it is a convex combination of uniform
laws on the indicated orbits. Use continuity of the priority
reward, $\Vopt\to V(q)$ by \cref{lem:match}, and
\cref{lem:freeorbit}, which gives $l_0=0$ and $l_i>0$
for $i>0$. For the certificates use \cref{prop:cert} and
approximate the finitely many $T_i$ to successively finer
tolerances until a strict comparison is certified.
\end{proof}

At a strict split the tree comparison already characterizes
\emph{exponential} accuracy against the hard-budget optimum.
The issue at a tie is ordinary convergence to zero.

\begin{corollary}\label{cor:exponential}
Under the hypotheses of \cref{thm:statlog}, suppose the
fixed point splits one state strictly. For every sequence
$K/N\to q$,
\[
 \gap\le \ee^{-cN}\text{ for some }c>0\text{ and all large }N
        \quad\Longleftrightarrow\quad
             T_0<\min_{i>0}T_i .
\]
If $T_0=\min_{i>0}T_i$, the loss $V(q_N)-\Vopt$ is
exponentially small, whereas $\gap>0$ eventually and
$-N^{-1}\log\gap\to0$.
\end{corollary}

\begin{proof}
At a strict split the cost at the supporting charge
vanishes near $\pi$, also for all nearby quotas. If
$T_0<\min_{i>0}T_i$, exponential exclusion outside
this neighborhood and \eqref{eq:cost} suffice. If
$T_0>\min_{i>0}T_i$ use \cref{cor:criterion}.

Suppose now $u_0=u_i=0$ for some $i>0$. We first show
that the linear part $A$ of $F_q$ on the tangent space
at $\pi$ has spectral radius below one. By the proof
of \eqref{eq:zeros}, $D_q(\pi,y)=0$ implies $y=\pi$.
If $A$ has an eigenvalue of modulus at least one, take
a small nonzero real vector $v$ in the corresponding
one- or two-dimensional invariant space spanned by the
real and imaginary parts of an eigenvector. The inverse
powers on this space are bounded. The $n$-step path
\[
        x_j=\pi+(j/n)A^{j-n}v,\qquad 0\le j\le n,
\]
stays in the split cell and has step discrepancies
$O(1/n)$. Its action is $O(1/n)$ since one can add the
same discrepancy $w$ to every transition column $P$ in
a step, using
$D_{\rm KL}(P+w\Vert P)\le\sum_k w_k^2/P_k$ for small
$w$ by $\log(1+t)\le t$. This contradicts
$D_q(\pi,\pi+v)>0$.

Use a norm in which $A$ strictly contracts, for example
$\sum_{j\ge0}\|A^j v\|$ on the tangent space. A fixed
small ball in this norm about $\pi(q_N)$ stays in the
same split cell for large $N$. In it use Whittle's rule.
Outside, use the construction of \cref{lem:match} with
$h=1$ and target $\pi(q_N)$, possible by positivity.
The planned distance in total variation contracts by a
fixed factor at each outside step, with rounding error
$O(1/N)$. Thus after a fixed number of steps from any
start the state is in the ball except with probability
$\ee^{-cN}$ for some $c>0$. Indeed while outside, small
fixed errors suffice to enter in bounded time by the
contraction and norm equivalence. Inside, the mean stays
a fixed distance from the boundary. Apply
\eqref{eq:innovation} to the chosen actions on this
fixed horizon. In stationarity, summing \eqref{eq:bellman}
at a supporting charge for $q_N$ over this rule's actual
actions gives its loss to $V(q_N)$ as the mean slack.
The slack vanishes in the ball and is bounded outside, giving
the exponential bound on $V(q_N)-\Vopt$.

Some site of $E_i$ has positive cost by \cref{lem:freeorbit}.
At grid points tending to this site the stationary
probability is $\exp(-o(N))$ by \eqref{eq:statlog}.
The cost stays bounded below there, so
\eqref{eq:cost} and subtraction of the exponentially
small hard-budget loss give the assertion.
\end{proof}

\subsection{Two budget ranges for a three-state arm}\label{sec:three}

The index policy can pass from exponential accuracy to
a strictly positive limiting gap when the budget increases,
even though the split state and the linearization at the
fixed point remain unchanged. The timing of the transitions
matters. In their continuous-time model with three states,
Weber and Weiss \cite[Lemma~1 and Corollary~2]{WWadd}
proved global attraction for the fluid equations and
asymptotic optimality under indexability. Here all arms
move simultaneously. We compare the costs of paths between
two attractors of the resulting discrete-time map.

Let $t=1/8$ and $m(x)=(x,t(1-x),(1-t)(1-x))\trans$.
Each transition column is $m(v)$ with the following parameters
and rewards in state order.
\begin{equation}\label{eq:three}
 v^0=(1/20,1/10,67/70),\quad v^1=(1/20,9/10,67/70),
 \qquad r^0=0,\quad r^1=(1,-4/9,-1/3).
\end{equation}
The strict indices are $1,0,-1/3$. Indeed states 1 and 3
have identical transitions for the two actions. With state
2 passive and the better actions in 1 and 3 at charge $\nu$,
the advantage of activating 2 is
\[
 -4/9-\nu+\tfrac49\big((1-\nu)_+-(1-t)(-1/3-\nu)_+\big).
\]
For this fixed selector let $g,h$ be its gain and bias
and $r_\nu$ its vector of charged rewards. Subtract the
values of $g\mathbf 1+h=r_\nu+Q\trans h$ averaged against
two distributions on the line $m(x)$. Under the passive
matrix $Q$ the first
coordinate on this line evolves by $x\mapsto17/20-4x/5$,
so the bias slope is the one-step charged reward slope
divided by $1+4/5$. The active column at 2 increases the
first coordinate by $4/5$. The resulting advantage decreases
strictly and vanishes at zero. Multiplication by the invariant
mass at 2 under the switched rule gives the difference of the
two stationary rewards net of charges. Hence the sign above
decides the optimal action in state 2.

Put $p=17/36$ and take $13/32<q<p$. At $\pi=m(p)$
the allocation splits state 1 and earns $V(q)=q$, the
upper bound since no activation earns more than one.
The tangent eigenvalues there are $-4/5,0$.
Every mean trajectory lies on the line after one step,
and on it the first coordinate evolves by
\begin{equation}\label{eq:smallmap}
       f(x)=17/20-4x/5+(4/5)\min\{(q-x)_+,t(1-x)\}.
\end{equation}
For the rest of this subsection identify a site on the
line by its first coordinate. The three orbits are
\[
 E_0=\{p\},\qquad E_1=\{l,h\}=\{9/28,37/56\},\qquad
 E_2=\{u,f(u)\},\quad u=16q/7-17/28.
\]
In fact $f$ is strictly decreasing. On $[0,p]$ the three
slopes of $f^2$ are $18/25,32/25,16/25$ with cuts
$s=(q-t)/(1-t)$ and $q$. Its fixed points there are $l,u,p$, ordered with the cuts
as $l<s<u<q<p$. The other two are the images of $l,u$
above $p$. An approximate
circular list for the full map stays uniformly near the
line as its errors tend to zero. Repeating the list twice
and taking alternate terms gives approximate lists for
the increasing map $f^2$. A point strictly above or below
its image cannot return with arbitrarily small errors
by monotonicity. This verifies the entire recurrent list.
By the signs of $f^2(x)-x$, points on opposite sides close
to $u$ approach $E_1$ and $E_0$ respectively
(\cref{fig:small}). The arrows show the direction of change
under $f^2$. Its attracting fixed points are filled and the
repelling one is open.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line cap=round,
  diagram/.style={draw=armblue,line width=1.1pt},
  motion/.style={draw=armrust,line width=.85pt,->},
  guide/.style={draw=black!55,densely dashed}]
\coordinate (l) at ({50*(9/28-.28)},0);
\coordinate (s) at ({50*(5/14-.28)},-1.35);
\coordinate (u) at ({50*(11/28-.28)},0);
\coordinate (q) at ({50*(7/16-.28)},1.6875);
\coordinate (p) at ({50*(17/36-.28)},0);
\draw[->] (-.09,0) -- (11.6,0) node[right] {$x$};
\draw[->] (0,-1.88) -- (0,2.12) node[above right] {$f^2(x)-x$};
\foreach \a in {-0.01,0,0.01}{
   \draw (-.07,{135*\a}) -- (0,{135*\a});
   \node[left] at (-.11,{135*\a}) {$\a$};}
\draw[guide] (s) -- (s|-0,0);
\draw[guide] (q) -- (q|-0,0);
\draw[diagram] (0,{135*(.09-.28*.28)}) -- (s) -- (q) -- (11,-1.35);
\foreach \a in {l,p}{\fill[armblue] (\a) circle (2.3pt);}
\draw[armblue,fill=white,line width=.9pt] (u) circle (2.45pt);
\draw[motion] (.55,0) -- (1.53,0);
\draw[motion] (3.46,0) -- (2.65,0);
\draw[motion] (4.98,0) -- (4.15,0);
\draw[motion] (6.24,0) -- (7.29,0);
\draw[motion] (8.28,0) -- (9.12,0);
\draw[motion] (10.96,0) -- (10.15,0);
\node[above=3pt] at (l) {$l$};
\node[below=2pt] at (s) {$s$};
\node[above=4pt] at (u) {$u$};
\node[above=2pt] at (q) {$q$};
\node[above=3pt] at (p) {$p$};
\end{tikzpicture}
\caption{Change over two steps of \eqref{eq:smallmap} at $q=7/16$ on
$[0.28,0.50]$.}
\label{fig:small}
\end{figure}

Let $B_P=D_{01}$ and $B_R=D_{10}$ as in \cref{def:trees}.
The infima in \eqref{eq:quasi} run over paths in the whole
three-state simplex, including paths off the line. We have
$D_{20}=D_{21}=0$ by an arbitrarily small displacement
at $u$ and deterministic continuation. Thus
$D_{02}\ge B_P$ and $D_{12}\ge B_R$. The tree costs
are $T_0=B_R$, $T_1=B_P$, $T_2\ge B_P+B_R$.

For one step from $z$ to $z'$ in the simplex write $x=z_1$,
$e=z'-F_q(z)$ and $d=z_2-t(1-x)$, with $x',d'$ defined at
$z'$. By the transition columns and
\eqref{eq:smallmap},
\begin{equation}\label{eq:threeerror}
  |d'|\le\|e\|_1,\qquad |x'-f(x)|\le2|d|+\|e\|_1,\qquad
                    I_q(z,z')\ge\tfrac12\|e\|_1^2 .
\end{equation}
From $m(x)$, a step to $m(f(x)+v)$ with $|v|\le1/100$
costs at most $25v^2$. Add $v$ to every allocated column's
first probability $w$, keeping the other probabilities in
the ratio $t:(1-t)$. The binary relative entropy of the
changed column with respect to the original one is at most $v^2/(w(1-w))$ by
$\log x\le x-1$, and $w(1-w)>1/25$ throughout \eqref{eq:three}.

\paragraph{Lower budgets.}
For $0<q-13/32\le10^{-5}$, moving from $h$ to $u$ costs
at most $25(u-l)^2=25(16/7)^2(q-13/32)^2<10^{-6}$.
Thus $B_R<10^{-6}$. Any path from $p$ to $E_1$ can
be continued to $l<q$ at zero additional cost, since
$f(h)=l$. Up to and including the first step reaching $x\le q$, the
mean update on the line has first coordinate $17/20-4x/5$,
and \eqref{eq:threeerror} controls the error off the line. If every $\|e\|_1\le1/500$, then
$|x'-p|\le(4/5)|x-p|+3/500$ before contact. Hence
$|x-p|\le3/100<p-q$ throughout, a contradiction.
So $B_P\ge 1/(2\cdot500^2)>B_R$. The index gap is
exponentially small by \cref{cor:exponential}.

\paragraph{Higher budgets.}
For $0<p-q\le10^{-5}$ the step from $p$ to $u$ gives
$B_P\le25(16/7)^2\,10^{-10}$. Intervals of radius
$r=1/25$ about $l,h$ lie strictly in the outer branches
of $f$. Starting on $E_1$, step errors $\|e\|_1\le r/30$
keep the first coordinate in these intervals alternately
by \eqref{eq:threeerror}, since $0.9r+3r/30=r$. Hence
$B_R\ge r^2/1800>B_P$. The only minimizing root is now
$E_1$, and \eqref{eq:criterion} gives
\[
       \lim_N\gap=\tfrac12\big((13/9)t(1-l)
                     +(4/3)(q-l-t(1-l))\big)>0 .
\]
The two terms are the costs of serving states 2 and 3
at the low site. A simple change of rank suffices to recover
this gain. Interchanging states 2 and 3 changes
the assignment only when there are fewer than $K$
arms in state 1. This rule earns $q_N$ except for
shortfalls there. Under it a transition differs from
the all-passive matrix only when the proportion in state 2 exceeds $1-q_N$.
The probability of this event after any transition
is exponentially small since every probability of
entering state 2 is at most $t=1/8$. Under the all-passive rule, from
every start the first mean component exceeds $q$ by
a fixed margin after a sufficiently large fixed number
of steps, by convergence to $m(p)$. Thus by
\eqref{eq:innovation} and a union bound, a shortfall
under the changed order has exponentially small
stationary probability. Both the loss of this order
and its frequency of differing from the original
allocation are exponentially small.

Both attracting orbits coexist throughout the open budget
interval, with opposite strict comparisons in the two
one-sided neighborhoods of its endpoints just considered.
By continuity of $B_P,B_R$ on each compact subinterval
with rational endpoints, there is a real budget where
they are equal. We next analyze what equality can mean
for the original policy in general.

\section{From a stationary loss formula to the decision problem}
\label{sec:transfer}

At a tie both the optimal fixed point and a costly cycle
can have stationary probabilities of order $\exp(-o(N))$
in small neighborhoods. We shall prescribe their relative
weights on different population scales by choosing the budget.
We first describe how a budget specifies a sequence of
targets. Moving slowly between targets will allow for
random variation in the date at which the population
selects an orbit.

\subsection{Rational targets and budget intervals}

Enumerate finite binary descriptions of tape programs with
an output tape in order of length and then lexicographically,
starting with the empty description at $e=1$. Each program
receives its own index $e$ as input. The descriptions are
transition tables as in \cref{sec:machine}, with at most one
output bit per step. Invalid descriptions do nothing. A
program ignoring its input can be assigned arbitrarily large
indices by adding unreachable instructions.

Use a self-delimiting binary representation of rational targets
in $[0,1]$. For example, encode the numerator followed by the
positive denominator, with each binary string preceded by
its length in unary and a zero delimiter. Check that the
numerator does not exceed the denominator. We retain completed targets in order. We stop
parsing at the first malformed word. A simulation for a given finite
number of steps always specifies a finite list.

\begin{construction}\label{con:queue}
Start with $h_0(e)=0$. At step $s\ge1$ append any newly completed
targets from the first $s$ steps of program $e$ to a queue. If
the queue is empty set $h_s(e)=h_{s-1}(e)$. Otherwise, with $v$
the first target, put
\begin{equation}\label{eq:queue}
 h_s(e)=h_{s-1}(e)+
        \sgn(v-h_{s-1}(e))\min\{1/s,\abs{v-h_{s-1}(e)}\}.
\end{equation}
Remove this target on equality $h_s(e)=v$. Also set $h_s(0)=0$
at all steps.
\end{construction}

Every completed target reaches the head of the queue and is
attained in finite time. This follows by induction, since a
remaining positive distance decreases by $1/s$ until the last
step and $\sum_s1/s=\infty$. For an infinite target sequence
the lower and upper limits of $h_s(e)$ equal those of the targets.
Indeed the motion between two targets is monotone, including
possible waits. Moreover
\begin{equation}\label{eq:speed}
  |h_{s+1}(e)-h_s(e)|\le 1/(s+1)
\end{equation}
even for a program that stops emitting targets. Thus the set of
subsequential limits is the entire interval between the two
extremes.

We assign the program numbers to open intervals with irrational
endpoints. The program number is then locally constant at every
rational input in the allowed range. Put
\[
 b_e=2^{-1/2}-2^{-e-4}\quad(e\ge0),\qquad
 B_{\xi}=\{b_e:e\ge0\}\cup\{2^{-1/2}\}.
\]
For $\xi\in[3/5,4/5]\setminus B_{\xi}$ define
\begin{equation}\label{eq:coding}
 e(\xi)=e\quad\text{if } b_{e-1}<\xi<b_e\ (e\ge1),\qquad
 e(\xi)=0\quad\text{otherwise}.
\end{equation}
For rational $\xi$ this function is computable by comparison with
the limit and successive endpoints. For each $e\ge1$ we can find
a closed rational interval of positive length strictly between
$b_{e-1}$ and $b_e$ by rational approximation. The rescaling
$\xi=\xi(q)$ below is affine with rational coefficients.

\subsection{The formula to be proved}

Let $Z=(Z_0,Z_1)$ be a centered Gaussian with positive definite
rational covariance matrix $\Sigma$. For a positive integer $L$
define
\begin{equation}\label{eq:profile}
 \Phi(u)=\Prob\{u|Z_1|>(1-u)|Z_0|\},\qquad
 f(u)=\frac{(L+1)\Phi(u)}{1+L\Phi(u)},\qquad 0\le u\le1 .
\end{equation}
Both functions are strictly increasing homeomorphisms of $[0,1]$
onto itself. In fact, writing
$d_0=\Sigma_{10}/\Sigma_{00}$ and
$d_1=\sqrt{\det\Sigma}/\Sigma_{00}>0$, the ratio $Z_1/Z_0$
has the law of $d_0+d_1 C$, where $C$ is standard Cauchy.
This follows by representing the residual as an independent
normal and using polar coordinates for the two standard normals.
The density of the ratio is positive everywhere. In particular
the functions in \eqref{eq:profile} can be evaluated effectively
to any prescribed accuracy at rational arguments by the
arctangent formula for the Cauchy distribution. Their inverses
can also be approximated effectively. At an interior target one
can enumerate pairs of rational arguments at the desired distance
or closer, refining all function values until a strict bracket
is found. Endpoints are known.

The stage used at size $N$ is
\begin{equation}\label{eq:stage}
                s_N=\left\lfloor\sqrt{\log_2\log_2 N}\right\rfloor
                     \qquad(N\ge4).
\end{equation}
We construct one arm and a closed budget interval $J$.
One adjacent pair serves for the permanent interchange
in \eqref{eq:adjacent} throughout $J$ (\cref{prop:swap}).
We also specify the budget scale $\xi$, the period $L$ of
the costly orbit and the covariance $\Sigma$. The function $\Phi$
describes selection of that orbit after a large excursion
from the fixed point.

\begin{theorem}\label{thm:transfer}
One can construct a finite strictly indexable arm with positive
rational transition probabilities, bounded rational rewards
and distinct indices, a closed interval $J\subset(0,1)$, a
rational increasing affine bijection
$\xi:J\to[3/5,4/5]$, an integer $L$ and a matrix $\Sigma$ as in
\eqref{eq:profile}, all effectively, with the following properties.
\begin{claims}
\item For all real $q\in J$ the relaxation has a unique optimal
occupation measure with the same state marginal $\pi$ and value
$V$. The only fixed point of $F_q$ is $\pi$, and it splits
one state strictly. A common iterate is
constant near $\pi$, and the one-step count kernel there is the
same for all admissible $K$ at a given $N$. A second attracting
orbit $\Horb_q$ has period $L$. The chain recurrent set is finite
and equals $\{x:F_q^L(x)=x\}$. Every trajectory approaches a
periodic trajectory. The list of periods, sites, allocations and
rewards can be computed exactly for rational $q$.
\item The same adjacent transposition satisfies \eqref{eq:adjacent}
on all of $J$.
\item Uniformly for $K/N$ in any compact subset of
$J\setminus\xi^{-1}(B_{\xi})$,
\begin{equation}\label{eq:transfer}
         \gap=f\big(h_{s_N}(e(\xi(K/N)))\big)+o(1).
\end{equation}
\item For some $C'>0$ and all sufficiently large $N$, the
two bounds on $\gap$ in \eqref{eq:recover} hold on all of
$J$, including without a separation from $\xi^{-1}(B_{\xi})$.
\end{claims}
\end{theorem}

We can choose the budgets for \cref{thm:range,thm:decision}
so that the local behavior of every periodic point is fixed.
\begin{proposition}\label{prop:local}
For the arm in \cref{thm:transfer} there is an effectively obtainable
closed rational interval $I_*$ in the interior of $J$ with
$q_\circ=\xi^{-1}(2^{-1/2})$ in its interior such that the
following holds. For real $q\in I_*$ the chain recurrent
points are distinct rational affine functions $x_j(q)$ of
$q$, with a fixed permutation $\iota$ of their indices.
For every sufficiently small zero-sum $v$,
\begin{align}
 F_q(x_j(q)+v)&=x_{\iota(j)}(q)+U_j(v),\nonumber\\
 z(x_j(q)+v,q)&=z(x_j(q),q)+W_j(v), \label{eq:local}
\end{align}
where $U_j,W_j$ are independent of $q$, vanish at zero and
are piecewise linear. The radius can be taken common to all
$j,q$.
\end{proposition}

\begin{proof}
The solution set of $F_q^L(x)=x$ in $\Delta\times J$ is
a finite union of rational polytopes. Each polytope has at
most one point in any fiber over $q$ since that fiber is
convex and finite. A nonempty polytope is thus a point or
the graph of a rational affine function on a rational
interval. Subdivide the parameter interval at all endpoints
and at all isolated coincidences of graphs. These cuts are
rational. In each remaining open interval, identify graphs
that agree. The action of $F_q$ on their sites is a fixed
permutation by continuity and $F_q^L(x)=x$.

On each graph further split at the isolated zeros of
$q-\sum_{i\le k}x_{j,i}(q)$ for every prefix $k$. The cuts
are again rational. Since $q_\circ$ is irrational we can
take a rational closed neighborhood $I_*$ of $q_\circ$
inside one remaining open interval. All nonzero prefix
differences are then uniformly separated from zero and
all state coordinates are uniformly positive by positivity
of the columns. In \eqref{eq:priority}, a prefix difference
identically zero changes by just $-\sum_{i\le k}v_i$.
Thus the change in each allocation is independent of $q$
for all small $v$, proving \eqref{eq:local}. The subdivisions
and the choice of $I_*$ use finite rational calculations
and comparison with a quadratic irrational.
\end{proof}

In particular, the reductions below use budgets at which
there is no change in the local maps, even at points on
more than one affine branch.

\begin{proof}[Proof of \cref{thm:range} from \cref{thm:transfer}]
Use $I_*$ of \cref{prop:local}. The assertion about the
two minimizing orbits follows from \cref{cor:tie} below,
proved from the same construction independently of the
reduction. The split and finiteness assertions are verified
in the proof of \cref{thm:transfer}\textup{(1)}.

\partproof{1} Fix a
rational $q\in I_*$. Since $\xi(q)$ is rational and $B_{\xi}$
is closed with only irrational points, the same program number $e$
applies in \eqref{eq:transfer} throughout a compact
neighborhood of $q$ in $J$.
For $K(N)/N\to q$ all sufficiently large sizes have
their budget fraction in that neighborhood. All sufficiently large values of $s$ occur in
\eqref{eq:stage} even on multiples of a fixed denominator,
since the size interval for stage $s$ is
$[2^{2^{s^2}},2^{2^{(s+1)^2}})$. Now use \eqref{eq:speed}
and continuity of $f$.

\partproof{2} The endpoints in part (1) are the lower and upper
limits of a computable rational sequence obtained by approximating
$f(h_s(e))$ within $1/s$. Conversely, given a program for $(a_j)$,
form a program emitting rational approximations to $f^{-1}(a_j)$
in $[0,1]$ within $1/j$ in succession. This uses only the fixed
$L,\Sigma$. The new program ignores its input. Insert
unreachable instructions until its index $e$ is large enough
that $\xi^{-1}([b_{e-1},b_e])$ is inside $I_*$. This succeeds
since the endpoints approach $q_\circ$. Choose a closed
rational interval $I$ of positive length in the interior of
this region. By
\cref{con:queue}, monotonicity and continuity of $f$, and
\eqref{eq:transfer}, the accumulation set for any such
sequence of quotas is $[\liminf_j a_j,\limsup_j a_j]$. The error is uniform
over the integer quotas at each size.

\partproof{3} The inequality is \cref{thm:transfer}\textup{(2)}.

\partproof{4} Use \cref{thm:transfer}\textup{(4)} for the
bounds on $\gap$. Divide
$0\le\Vopt-\Vr\le\ee^{-cN}$ by the lower bound on $\gap$.
\end{proof}

For example, there is a rational budget at which the limiting
gap exists and is a noncomputable real number. To see this, let
$H$ be the set of programs that halt on their own index and
approximate $\sum_{i\in H}2\,4^{-i}$ from below by running the
first $j$ programs for $j$ steps. The real determines each bit
of $H$ by successive comparisons with a strict margin, since the
tail after $i$ is at most $(2/3)4^{-i}$. Decidability of $H$
would give the usual contradiction on running a program that
halts exactly when the proposed decider says that its input
does not halt on itself.

\subsection{The three quantifiers}

For membership in $\PiThree$ we compute $\Vw$ at each size
as in \cref{sec:comparison}. The positive count kernel has
a unique stationary law and the constant $V$ is rational
and computable by \eqref{eq:lp}. By \cref{thm:transfer}\textup{(2)} the sequence
$V-\Vw$ has the same subsequential limits as $\gap$, since
even for $q$ at an endpoint of $I_*$ every $K(N)/N\to q$
is eventually in $J$. In particular, vanishing can be tested
by the predicate
\begin{equation}\label{eq:pi}
     \forall l\ge1\quad \exists n\quad \forall N\ge n
                    \qquad V-\Vw\le 1/l .
\end{equation}
Here and below the size quantifier is restricted to admissible
sizes for the specified rule. For convergence use the Cauchy
test on every pair of sizes past $n$, encoding the pair by a
single integer. This proves the upper bounds in
\cref{thm:decision}.

\begin{proof}[Proof of the lower bounds in \cref{thm:decision}]
We use a common reduction for the two tests. Consider the predicate
\begin{equation}\label{eq:predicate}
                 \forall i\ \exists n\ \forall k\ D(e,i,n,k)
\end{equation}
from the definition of $\PiThree$. At stage $v$, for $i\le v$,
compute the least $n\le v$ passing all tests $k\le v$, taking
$v+1$ if none pass. For each $i$ whose estimate changes, including
a first estimate, emit $1/(i+1)$. Then emit zero. All work in
one stage is finite. For a fixed $i$ the estimate stabilizes
precisely when a witness exists. The least witness eventually
passes while all smaller candidates have been excluded. In the
absence of a witness every bounded set of candidates is
eventually excluded.

\partproof{1} The emitted sequence tends to zero exactly when
\eqref{eq:predicate} holds. Using \cref{thm:range}\textup{(2)}
choose the midpoint of the resulting rational interval. The
gap tends to zero in the first case. Otherwise its upper limit
is positive.

\partproof{2} On the negative branch the lower limit is also
zero by the final emission at every stage. Since
$\Vw=V-\gap+o(1)$, convergence of the reward distinguishes
the same two cases. Both reductions work for every sequence of integer quotas
whose fractions tend to the chosen midpoint. No bound on
the size at which the fractions stay in the interval is needed.

For the promise, instead emit zero until a specified computation
halts and one forever after halting. Reversing zero and one gives
a second reduction. A recognizer for either alternative, applied
to the appropriate reduction, would recognize nonhalting.
Running it alongside the original computation would then decide
halting. Both alternatives in these reductions hold uniformly
over the corresponding closed intervals.
\end{proof}

\subsection{Stationary reward from two waiting times}\label{sec:balance}

We derive the fraction in \eqref{eq:profile} from observations at
stopping times. Here the supporting charge is zero, so the
cost in \eqref{eq:cost} is $c_q=c_{q,0}$. We will arrange
$c_q(\pi)=0$ and an average cost $(L+1)/L$ on $\Horb_q$.
The issue left by \cref{cor:criterion} is how the population
divides its time between these orbits.

Consider two disjoint closed regions $\Ap_0,\Ap_1$ containing,
respectively, a fixed point $\pi$ and the sites of a periodic orbit
$\Horb_q$. The regions may depend on $q$.
Suppose each contains a grid point at every sufficiently
large size. For starts in
$\Ap_i$ use a positive stopping time $\tau$ ending in their
union. A stop can include a test whose outcome depends on the
path. It need not be the first return. For a bounded continuous
function $\psi$ write $\bar\psi_0=\psi(\pi)$ and let
$\bar\psi_1$ be its average over the period. All asymptotic
statements in the next lemma are along a sequence of finite
systems.

\begin{lemma}\label{lem:balance}
Suppose the stops have finite means. Let $\Twait>0$,
$a_0,a_1>0$ be the time scale and two fixed constants, and
$\epsilon_N\to0$ a positive error bound. Suppose that for
some $p_N(x)\in[0,1]$ defined on $\Ap_0$, uniformly over
starting grid points $x\in\Ap_i$,
\begin{gather}
 \E_x\tau/\Twait=a_i+O(\epsilon_N),\qquad
 \frac1{\Twait}\E_x\sum_{t<\tau}\psi(M_t)=a_i\bar\psi_i+O(\epsilon_N),
                                                      \label{eq:segment}\\
 \Prob_x\{M_\tau\in\Ap_{1-i}\}
      =
 \begin{cases}
  L a_0 p_N(x)+O(\epsilon_N),&i=0,\\
  a_1+O(\epsilon_N),&i=1 .
 \end{cases}                                         \label{eq:changes}
\end{gather}
Then for some convex average $p_0$ of the $p_N(x)$,
\begin{equation}\label{eq:mixture}
 \int\psi\,\dd\stat
        =\frac{\bar\psi_0+Lp_0\bar\psi_1}{1+Lp_0}+O(\epsilon_N).
\end{equation}
The same assertion applies to uniformly bounded, size-dependent
tests for which \eqref{eq:segment} holds.
\end{lemma}

\begin{proof}
Restart the stopping rule at its endpoint. Take any invariant
probability $\gamma$ of the resulting chain on the finite union
of starting sets on the grid. Write $\gamma_i=\gamma(\Ap_i)$.
The flows between the regions are equal in both directions.
Since the probability of leaving $\Ap_1$ is bounded below,
$\gamma_0>0$ for all large sizes. Thus
\[
         p_0=\E_\gamma(p_N(M_0)\mid M_0\in\Ap_0),\qquad
         \gamma_1 a_1=\gamma_0 L a_0p_0+O(\epsilon_N).
\]
The expected occupation up to, but excluding, the endpoint,
divided by $\E_\gamma\tau$, is invariant for the original count
chain. Indeed for any test its integrated one-step change is
$\E_\gamma(\psi(M_\tau)-\psi(M_0))/\E_\gamma\tau=0$ by the
stopping property. The original invariant law is unique. Dividing
the two expressions in \eqref{eq:segment} after averaging over
$\gamma$ proves \eqref{eq:mixture}, since
$\gamma_0a_0+\gamma_1a_1\ge\min_i a_i$.
\end{proof}

We explain the stopping rule that will give these estimates.
There will be $L$ possible dates modulo $L$ at which a large
excursion can first occur near $\pi$. Near the costly period
only one of these residues can initiate a return. The two waiting
times in units of $\Twait$ will converge to exponential laws
of rates $L$ and $1$, respectively. Stop waiting at $\lceil
\Twait\rceil$ if no crossing occurs. The limiting means of the
truncated waits and the crossing probabilities are then
\begin{equation}\label{eq:waitmeans}
 a_0=\frac{1-\ee^{-L}}{L},\qquad a_1=1-\ee^{-1},\qquad
              La_0,\quad a_1 ,
\end{equation}
respectively. On a crossing from $\Ap_0$, take budget
fractions in a compact set as in \cref{thm:transfer}\textup{(3)}.
The probability of entering $\Ap_1$ will approach $\Phi(u)$
whenever $h_{s_N}(e(\xi(K/N)))\to u$.
A crossing from $\Ap_1$ will lead back to $\Ap_0$ with
probability tending to one. The outer loops in \cref{fig:stops}
represent expiration of the waiting time. The test and subsequent
wait for the union of the two regions will have negligible mean
duration on this scale.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 region/.style={draw=armblue,line width=.8pt,rounded corners=2pt,
   inner sep=5pt,minimum width=18mm,fill=armblue!5},
 crossing/.style={draw=armrust,rounded corners=7pt,inner sep=5pt,
   fill=armrust!4,line width=.65pt},
 pass/.style={->,armblue,line width=.8pt},
 stay/.style={->,dashed,armteal,line width=.75pt},
 prob/.style={text=black,inner sep=1.6pt,fill=white}]
\node[region] (lo) at (0,0) {$\Ap_0$};
\node[region] (hi) at (9.3,0) {$\Ap_1$};
\node[crossing] (top) at (4.65,1.55) {Crossing from $\Ap_0$};
\node[crossing] (bot) at (4.65,-1.55) {Crossing from $\Ap_1$};
\draw[pass] (lo.north) to[out=80,in=180] node[prob,above=1.7pt,pos=.57] {$L a_0$} (top.west);
\draw[pass] (top.east) to[out=0,in=100] node[prob,above=1.7pt,pos=.43] {$\Phi(u)$} (hi.north);
\draw[stay] (top.south) to[out=225,in=5] node[prob,below=1.7pt,pos=.46] {$1-\Phi(u)$} (lo.east);
\draw[pass] (hi.south) to[out=-100,in=0] node[prob,below=1.7pt,pos=.55] {$a_1$} (bot.east);
\draw[pass] (bot.west) to[out=180,in=-80] node[prob,below=1.7pt,pos=.43] {$1$} (lo.south);
\draw[stay] (lo.163) .. controls +(-1.25,.7) and +(-1.25,-.7) ..
   node[prob,left=1.5pt] {$\ee^{-L}$} (lo.197);
\draw[stay] (hi.17) .. controls +(1.25,.7) and +(1.25,-.7) ..
   node[prob,right=1.5pt] {$\ee^{-1}$} (hi.-17);
\end{tikzpicture}
\caption{Limiting probabilities for one observation when the stage
value tends to $u$, with dashed arrows for returns to the starting
region (schematic).}
\label{fig:stops}
\end{figure}

With $\psi=c_q$, \eqref{eq:mixture} then gives
exactly \eqref{eq:profile} in the limit. We next construct the
arm that realizes the waiting times and the test.

\section{Implementing delayed effects by a ranked arm}\label{sec:arm}

A movement of the budget cutoff changes the number of arms
activated in a state. We use a short-lived state whose action
affects the probability of high priority at several later dates.
Many such states, each visited with a prescribed probability, give
piecewise linear functions of one scalar cutoff. We first describe
the transition law and then show how to select rewards for which
the prescribed order is precisely Whittle's order.

A fixed ranking allows at most one partly active state
at each date. To perform several different updates we
use the same cutoff rule at different dates. A finite
memory lets us assign each update a place in a period
and deliver its effect at a later place.
The memory, including its position within a word of bits,
will be part of the state of an individual arm. The policy
will continue to use one fixed ranking at all dates.

\subsection{Reading the cutoff}

Let $m=1000$, let $L$ be an even positive integer to be specified,
and put $p=2mL$. Choose small positive rational parameters
$\delta,\varepsilon$ and set
\begin{equation}\label{eq:params}
 \delta<10^{-4},\qquad
 \alpha=(1+2\delta)/m,\qquad
 \rho=1-64\varepsilon,\qquad \rho^{p+1}>0.99 .
\end{equation}
For the moment let
\begin{equation}\label{eq:budget}
      q=\tfrac12+\varepsilon\beta,\qquad
      0\le\beta\le\delta/20,\qquad A=\delta-\beta .
\end{equation}
Later $J$ will be a closed subinterval with $\beta>0$.
The priority order consists of four consecutive blocks
\begin{equation}\label{eq:blocks}
          \Hblk,\qquad \Dblk,\qquad \Cblk,\qquad
          \mathcal L_{\rm mem}.
\end{equation}
The first and last contain high and low memory states. The
middle two contain states called \emph{controllers} because
their actions determine later memory states. Every
transition, under either action, sends mass $\varepsilon w_i$
to controller $i$, where $w_i>0$ is its width. The widths in
$\Dblk$ sum to 12, measured from the bottom of the block, and
those in $\Cblk$ are $1/5,4/5$ in priority order. Write $H,D,C$
for the indicator rows of the first three blocks.

At a population vector $x$ define
\begin{equation}\label{eq:reading}
 y=\frac{(H+D)x-q}{\varepsilon},\qquad
 u=\clb{-y}{Cx/\varepsilon},\qquad v=[u].
\end{equation}
The ranking activates the first $\varepsilon u$ of $\Cblk$
and leaves the last $\varepsilon [y]_{Dx/\varepsilon}$ of
$\Dblk$ passive, even if the marginal state is in a memory block.
These equalities are exact on the count grid. On a mean trajectory
the controller masses have their prescribed values from the first
step on. In particular $u=v=[-y]$ then.

For each lag $k=1,\ldots,p$ take two continuous rational piecewise
linear functions $\phi_k$ on $[0,1]$ and $\psi_k$ on $[0,12]$,
zero at zero, extended constantly beyond the endpoints. Use a
common subdivision for each block so that the slopes are constant
on the width intervals. For $\Cblk$ the only interior knot allowed
is $1/5$. The slopes have absolute values at most $1/4$. We
require
\begin{align}
 \phi_{iL}(v)&=-\alpha v\ (1\le i\le m),&
 \phi_{iL}(v)&=0\ (m<i\le2m),\quad 0\le v\le1 ,
                                                       \label{eq:neg}\\
 \phi'_k&\ge0\ (L\nmid k),&
                     1+\sum_{k=1}^p\phi'_k&>0
             \quad\text{on both intervals},             \label{eq:sumc}\\
 \psi_k(y)&=0\quad(y\le 7),&
                     \sum_{k=1}^p\psi_k(y)&=0
                     \quad\text{for every }y.            \label{eq:sumd}
\end{align}
Leave the interval from zero to the first responsive interval
of $\Dblk$ undivided. Here a controller is \emph{responsive} if
some slope on its interval is nonzero. Write $D_0$ for the bottom
state of $\Dblk$ and $C_1,C_2$ for the states in $\Cblk$.

\subsection{A finite memory with positive transitions}

The reference actions are active in $\Dblk$ and passive in
$\Cblk$. A memory state has the same transitions under both
actions. Write $Q$ for the reference transition matrix acting on
columns. The following construction specifies all its columns
and those for the other actions.

\begin{construction}\label{con:words}
Independently at each step on each arm, reset with probability
$1-\rho$. On a step without reset, a controller starts a word
of $p$ bits. At lag $k$ its state has high priority if bit $k$
is one and low priority otherwise. Use separate states for each
word, its family and its current position. A nonfinal position
advances deterministically on a step without reset. From the
last position and from either of two reservoir states, a step
without reset draws a fresh fair reservoir state, one high and
the other low.

The probabilities of a one in an unbroken word are as follows.
The slopes refer to the particular controller's interval.
\begin{equation}\label{eq:bits}
\begin{array}{c|cc}
 &\text{reference}&\text{other action}\\ \hline
 \Cblk,\ k=iL,\ 1\le i\le m
     &1/2+\alpha/(2\rho^k)&1/2-\alpha/(2\rho^k)\\
 \Cblk,\ \text{all other } k
     &1/2&1/2+\phi'_k/\rho^k\\
 \Dblk &1/2&1/2+\psi'_k/\rho^k
\end{array}
\end{equation}
All are strictly between zero and one by \eqref{eq:params}.
For each $\Cblk$ birth take a common uniform variable and compare
it with all these thresholds for both potential words. For
$\Dblk$ use a common reference law invariant under complementation.
Couple the other word to it so that a changed bit can move only
in the direction of the change of its probability, and is unchanged
when its probability is unchanged. A fair reference word and
conditional flips suffice. We will choose the joint law more
precisely in \cref{sec:calibration}.

Use disjoint action-1 and action-0 word families for responsive
controllers. A nonresponsive controller has identical laws on the
same states under both actions. Include all words needed by the
laws and their complements in each family. Add a low memory
state with the same continuation as an active $\Dblk$ controller
on a step without reset.

The unconditional reset masses are $13\varepsilon$ on the
controllers as specified, $12\varepsilon$ on this extra low
state, and $2\varepsilon$ on each of a designated low position
$\ell$ in an action-1 family and its high complement. Split the
other $35\varepsilon$ uniformly among all word positions and the
two reservoir states, counting every included word and its
complement equally. Put $\ell$ first in the low block. Within
each memory block put action-1 positions first, common positions,
the extra state if present and reservoir states next, and
action-0 positions last. Resolve the remaining choices by any
fixed order.
\end{construction}

The reset masses sum to $64\varepsilon$ and are positive at
every destination. Thus all the transitions are positive. Each
law uses finitely many states and can be represented by rational
probabilities. The uniforms in \cref{con:words} can be replaced
by the finite partition at their thresholds. They specify
randomness of transitions only.

\begin{lemma}\label{lem:conv}
The reference matrix satisfies $Q^{p+1}x=\pi$ for every
$x\in\Delta$, where $\pi$ is its invariant distribution. On
any mean trajectory of the order \eqref{eq:blocks}, after $p+2$
steps,
\begin{equation}\label{eq:delay}
 y_t=A+\sum_{k=1}^p\{\phi_k(v_{t-k})+\psi_k(y_{t-k})\}.
\end{equation}
In fact, writing $\Delta_i$ for the other transition column minus the
reference column at a controller, let $a_i(t)$ be the total mass
in that controller receiving the other action. For
$x_{t+1}=Qx_t+\sum_i \Delta_i a_i(t)+\zeta_{t+1}$ with zero-sum
errors, one has
\begin{equation}\label{eq:lift}
 x_t=\pi+\sum_{k=1}^p Q^{k-1}\sum_i \Delta_i a_i(t-k)
                 +\sum_{k=0}^p Q^k\zeta_{t-k}
                    \qquad(t\ge p+1).
\end{equation}
\end{lemma}

\begin{proof}
A reset erases the earlier state. Even without a reset every
initial state reaches a fresh fair reservoir draw within $p+1$
steps under the reference rule. This proves the assertion about
$Q$. Also $Q^p \Delta_i=0$ since $\Delta_i$ is a zero-mass difference of
first-position laws. Iteration gives \eqref{eq:lift}.

Compute $(H+D)\pi-1/2$ by the most recent reset. A current
$\Cblk$ reset contributes $-\varepsilon/2$. Current $\Dblk$
and extra low-state resets cancel, and both have fair continuations.
Other exogenous memory and reservoir draws are balanced. A
$\Cblk$ birth $k$ dates earlier with no intervening reset has
mass $\varepsilon\rho^k$. The excess in its reference bit is
nonzero only at the first $m$ multiples of $L$. Hence
\begin{equation}\label{eq:centering}
             (H+D)\pi-\tfrac12
              =-\varepsilon/2+\varepsilon m\alpha/2
              =\varepsilon\delta .
\end{equation}
By \eqref{eq:bits}, $(H+D)Q^{k-1}\Delta_i$ is the slope of
$\phi_k$ or $\psi_k$ on the interval of $i$, since survival
through lag $k$ has probability $\rho^k$. At the prescribed
controller masses, summing these slopes against the successive
filled widths in \eqref{eq:reading} gives the two functions in
\eqref{eq:delay}. This proves the formula.
\end{proof}

\subsection{Choosing rewards for strict indices}

It is important that the large number of delayed effects in
\eqref{eq:delay} does not require a priority rule specified from
outside the bandit. We implement any distinct rational target
indices $\nu_i$ decreasing in the prescribed order with
$\nu_{D_0}=0$.

\begin{proposition}\label{prop:price}
Under \eqref{eq:neg}--\eqref{eq:sumd} the arm admits bounded
rational rewards with these strict indices. For \eqref{eq:budget}
the relaxation has a unique optimizer with state marginal $\pi$,
and a unique neutral state $D_0$, in which both actions have
positive mass. The map $F_q$ has $\pi$ as its only fixed point.
In a common neighborhood of $\pi$ it equals $Qx$ and the
finite one-step count law does not depend on $q$ at fixed $N$.
\end{proposition}

\begin{proof}
Let $P^0$ be the all-passive matrix, and for each controller define
\[
     \theta_i=\sum_{k=0}^{p-1}(P^0)^k(P_i^1-P_i^0).
\]
The same finite forgetting holds for $P^0$. The vector $\theta_i$
is supported on memory positions, nonnegative in action-1 families
and nonpositive in action-0 families. It is zero for an
unresponsive controller. From \eqref{eq:bits},
\begin{equation}\label{eq:priceslope}
     1+H\theta_i=
       \begin{cases}
          1+\sum_k\phi'_k>0,&i\in\Cblk,\\
          1-\sum_k\psi'_k=1,&i\in\Dblk .
       \end{cases}
\end{equation}
For every prefix $J'$ of the memory order,
$1+\sum_{j\in J'}\theta_{i,j}>0$. Indeed the partial sums
increase and then decrease in each of the two blocks. Their
values at the block endpoints are $0,H\theta_i,0$.

Take all passive rewards zero. In memory take active reward
$\nu_j$. For controllers take
\begin{equation}\label{eq:reward}
      r_i^1=\nu_i-\sum_{j\in\Hblk}\theta_{i,j}(\nu_j-\nu_i).
\end{equation}
In any stationary single-arm occupation the active controller
masses $z_i^1$ can vary independently in
$[0,\varepsilon w_i]$, by randomizing there. The state marginal
is the invariant vector of $P^0$ plus $\sum_i z_i^1\theta_i$,
by the balance equations. After optimizing in memory at charge
$\nu$, the coefficient of $z_i^1$ is
\begin{equation}\label{eq:coefficient}
         r_i^1-\nu+\sum_{j\ {\rm in\ memory}}
                              \theta_{i,j}(\nu_j-\nu)_+ .
\end{equation}
It is strictly decreasing by the prefix inequalities and vanishes
at $\nu_i$ by \eqref{eq:reward}. At equality either action in
state $i$ occurs in a maximizing stationary rule. Every Bellman
maximizing action extends to such a rule, and every action used
by such a rule maximizes \eqref{eq:bellman}. This proves strict
indexability.

At zero charge the signed advantage of activity at a controller
is $(1+H\theta_i)\nu_i$. Indeed use the optimal memory actions
and vary only $z_i^1$ among controller activations. Summing
\eqref{eq:bellman} at charge zero against the resulting
stationary occupation gives the reward coefficient
$c_i^0(0)-c_i^1(0)$, since controller masses are fixed and
the memory actions have zero slack. Equation \eqref{eq:coefficient}
gives the value. In particular the passive slack in
$\Dblk$ is $\nu_i$ and the active slack in $\Cblk$ is
$-(1+H\theta_i)\nu_i$.

By \eqref{eq:centering}, at $\pi$ the passive amount of $D_0$
is $\varepsilon A$, strictly inside its width, uniformly over
\eqref{eq:budget}. This is the only departure from the reference
controller actions and its two transition columns coincide.
The resulting allocation attains $g_0$ in \eqref{eq:lp}. Any
optimizer uses only zero-slack actions, hence has the same
transition law $Q$ and state marginal $\pi$. The quota fixes
the split of $D_0$. This proves uniqueness. The strict split
persists in a common neighborhood. There the quota affects only the number
activated in $D_0$. Its two transition columns coincide, so
even the law of the next counts is unchanged. Since a stochastic matrix does not expand
total variation, a small total variation ball is invariant and
its image after $p+1$ steps is $\{\pi\}$.

Finally, at a fixed point, \eqref{eq:delay} and
\eqref{eq:sumd} give
$y-\sum_k\phi_k([-y])=A$. The left side is strictly increasing by
\eqref{eq:sumc}. The solution is $y=A$, hence the reference law
applies, proving uniqueness of the fixed point.
\end{proof}

\subsection{Routing the effects of a cutoff over one period}
\label{sec:calendar}

We now specify $\phi_k$ and $\psi_k$. A large activation in
$\Cblk$ will favor further activations one period apart. At other
dates it will move the cutoff into $\Dblk$, where the amount left
passive in a narrow interval records a number in $[0,1]$. The
main constraint on using these numbers is that a controller acts
the same way at every date. A separation of time residues will
ensure that the intended effects can be read without interference.

\subsubsection{Dates for reading and transmitting numbers}

Take a finite list of scalar updates of the form
\begin{equation}\label{eq:gate}
         z'_j=\cl{\sum_i a_{ji}z_i-c_j},\qquad c_j\ge1 .
\end{equation}
A prime represents an update one period later. We call the
coordinates \emph{gates} and the expression inside the brackets
the \emph{preclip}. The precise list is in
\cref{sec:updates}. We allow a designated external input group
$\extg$, a group $\inp$ for the budget, and a single output
$\fir$. Some inputs to a conflict detector come from half a
period away. For a logical gate with copies, every use of it is
the average of its copies. A copy receiving a term from its own
group uses the average excluding itself. We take sufficiently
many copies that after summing coefficients of like terms, no
individual coefficient exceeds $1/4$ in absolute value.
In particular there are no individual self-edges. The copies
have equal values on an exact trajectory started with equal
values. In stochastic applications we will keep track of their
individual errors.

Write $1,\ldots,n_*$ for the physical gates, including all copies.
For $L=2b$ assign them distinct slots $r_j\in(0,b)$ such that all
unordered sums of two elements of
$\mathcal S=\{0,r_1,\ldots,r_{n_*}\}$, including repetitions, are
distinct modulo $b$. For example use
$r_j=j+(2n_*+1)j^2$ and take $b>2r_{n_*}$. Equality of two
sums then gives the same sum and sum of squares of the two
indices. Increase $b$ further as needed below.

We call a residue with an activation under study a \emph{marker}
and use it as time origin. Its opposite is the residue $b$
later. A slot of the first marker is at date $nL+r_j$, and
that of the opposite is at $nL+b+r_j$. The lags are
\begin{equation}\label{eq:lags}
 \begin{array}{c|c}
 \text{ordinary edge } i\to j& L+r_j-r_i\\
 \text{edge to the opposite detector } i\to j& L+b+r_j-r_i\\
 \text{edge from }\fir\text{ to its marker}& L-r_{\fir}.
 \end{array}
\end{equation}
An ordinary edge reaches the next period of the same marker.
A cross edge reaches the opposite marker's slot one period
later from the first marker and two periods later in the reverse
direction, as shown in \cref{fig:dates}. The last row uses
the index of the unique output.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 route/.style={->,armblue,line width=.9pt},
 cross/.style={->,armrust,dashed,line width=.9pt},
 ret/.style={->,armteal,line width=.9pt},
 pt/.style={circle,inner sep=1.5pt,fill=black},
 name/.style={anchor=east}, when/.style={below=2.6pt,text=black,fill=white,inner sep=1.2pt}]
\foreach \x/\date in {0/0,2/b,4/L,6/{L+b},8/{2L},10/{2L+b}}{
  \draw[black!36,dotted] (\x,0.08) -- (\x,-4.05);
  \node[above] at (\x,0.08) {$\date$};
}
\draw[->] (0,0.08) -- (10.45,0.08);
\node[name] at (-.32,.09) {Date};
\node[name] at (-.32,-.53) {Ordinary edge};
\node[name] at (-.32,-1.49) {To the opposite};
\node[name] at (-.32,-2.45) {From the opposite};
\node[name] at (-.32,-3.41) {Output to marker};
\draw[route] (.59,-.53) node[pt] {} node[when] {$r_i$} --
   (5.42,-.53) node[when] {$L+r_j$};
\draw[cross] (.59,-1.49) node[pt] {} node[when] {$r_i$} --
   (7.42,-1.49) node[when] {$L+b+r_j$};
\draw[cross] (2.59,-2.45) node[pt] {} node[when] {$b+r_i$} --
   (9.42,-2.45) node[when] {$2L+r_j$};
\draw[ret] (1.19,-3.41) node[pt] {} node[when] {$r_{\fir}$} --
   (4,-3.41) node[when] {$L$};
\end{tikzpicture}
\caption{Transmission dates in \eqref{eq:lags} for $r_i<r_j$,
with equal delays on the two dashed cross edges
(schematic, slot offsets not to scale).}
\label{fig:dates}
\end{figure}

The nonzero ordered differences of elements of $\mathcal S$ are
all distinct modulo $b$. Thus if an edge starts at any residue
in $\mathcal S$ modulo $b$ and ends in that set, it must have
started at its intended slot and ended at its intended target.
The lift modulo $L$ then fixes which of the two markers receives
the effect. In particular all ordinary and cross lags in
\eqref{eq:lags} are distinct modulo $L$ after combining
terms for each ordered pair and each lag type. Reserve more additional
lags than there are edges in \eqref{eq:lags}, with distinct
residues in $\{1,\ldots,b-1\}$ outside $\mathcal S-\mathcal S$
modulo $b$. This is possible by increasing $b$ before setting
$L,p$. Such lags from the designated slots reach neither a
marker nor a designated slot.

\subsubsection{The two sets of slopes}

Choose distinct rational numbers $d_j$ between $8.25$ and
$8.75$, with the smallest assigned to a copy in $\inp$. Let $\lambda>0$ be a small rational number and set
$\eta=\lambda/10^6$. The contributions of the two $\Cblk$
states are described by
\[
             g_1(v)=[5v],\qquad g_2(v)=[(5v-1)/4].
\]
At multiples of $L$ keep \eqref{eq:neg}. At the $2m$ lags
of each nonzero residue use
\begin{equation}\label{eq:phitable}
 \phi_k(v)=
 \begin{cases}
  0, & k\equiv b,\\
  (d_j g_1(v)+12\lambda\ind_{\{j\in\extg\}}g_2(v))/(2m),
                  & k\equiv r_j,\\
  \eta v/(2m),    & k\equiv b+r_j,\\
  2v/m,           & \text{otherwise}
 \end{cases}
 \qquad(\bmod L),\quad 0\le v\le1 .
\end{equation}
We call the last residues \emph{blank} and $b+r_j$ the
\emph{weakly inhibited} slots relative to the first marker.
One blank residue contributes 4 to each derivative sum in
\eqref{eq:sumc}. The only negative contribution is $-m\alpha$,
and all individual slopes have magnitude at most $1/4$.

For $\Dblk$ give each physical gate one interval of width
$\lambda$. Its distance from the bottom of the block starts at
\begin{equation}\label{eq:ramps}
        l_j=
        \begin{cases}
           \delta+d_j-\lambda/2,&j\in\inp,\\
           \delta+d_j+\lambda(c_j-1/2),&j\notin\inp .
        \end{cases}
 \qquad z_j(y)=\cl{(y-l_j)/\lambda}.
\end{equation}
Use one state per interval and one per intervening flat
interval, including the bottom and top remainders.
The group $\inp$ has no incoming edges. To the inputs in
\eqref{eq:gate} for each other gate add $-1$ times the average of
$\inp$. Denote the resulting individual coefficients by $a'_{ji}$,
using the prescribed cross lags where appropriate. This extra term
will cancel the common budget shift. We distribute it across enough
$\inp$ copies, including when $\inp$ already occurs in the list.

At the respective lags in \eqref{eq:lags} set
\begin{equation}\label{eq:psitable}
        \psi_k(y)=\lambda a'_{ji}z_i(y)
   \quad\text{or, for the last row,}\quad
        \psi_k(y)=(\lambda/4)z_{\fir}(y).
\end{equation}
At each reserved additional lag use an equal share of the
negative sum of the functions in \eqref{eq:psitable}. Set all
remaining $\psi_k$ to zero. Consequently \eqref{eq:sumd}
holds, the individual slopes have magnitude at most $1/4$, and
\begin{equation}\label{eq:smallmessages}
                  \sum_k\norm{\psi_k}_\infty\le C_*\lambda
\end{equation}
for a constant determined by the finite list. Choose $\lambda$
small enough that neighborhoods of $\delta+d_j$ containing the
respective intervals and all shifts of magnitude up to
$(2C_*+30+\max c_j)\lambda$ are disjoint and inside $(8,10)$.
We will require $\delta\ll\lambda$.

\subsubsection{The equations on two opposite residues}

Here is the calculation the separation of slots permits. Suppose
all $\Cblk$ activations in the needed history are on the two
markers, and all passive choices in responsive $\Dblk$ states
are made at slots of this pair. Write $v_n$ for $v_{nL}$ and set
\begin{equation}\label{eq:bases}
      H_n=\frac1{2m}\sum_{i=0}^{2m-1}g_1(v_{n-i}),\qquad
      E_n=\frac1{2m}\sum_{i=0}^{2m-1}g_2(v_{n-i}).
\end{equation}
For the opposite marker use its own time origin. The term $H_n$
is a scalar average, distinct from the row $H$ in
\eqref{eq:reading}. Let $z_{j,n}=z_j(y_{nL+r_j})$. Allow an
additive error $e_t$ in \eqref{eq:delay}. At the marker,
\begin{equation}\label{eq:marker}
      y_{nL}=A-\alpha\sum_{i=1}^m v_{n-i}
                    +(\lambda/4)z_{\fir,n-1}+e_{nL}.
\end{equation}
At each slot $j$ let $b_{j,n}^{\rm opp}$ be the contribution
in \eqref{eq:phitable} from the opposite marker. It lies between
zero and $\eta$. Define
\begin{equation}\label{eq:slotshift}
   \Delta_{j,n}=
    \frac{-d_j(1-H_n)+b_{j,n}^{\rm opp}+e_{nL+r_j}}{\lambda}.
\end{equation}
For $j\in\inp$ the reading is
\begin{equation}\label{eq:input}
                 z_{j,n}=[1/2-\beta/\lambda+\Delta_{j,n}].
\end{equation}
For every other gate,
\begin{equation}\label{eq:slots}
 z_{j,n}=\cl{\sum_i a_{ji}z_{i,n-1}-c_j+
       12\ind_{\{j\in\extg\}} E_n+\Delta_{j,n}
       +1/2-\beta/\lambda-\bar z_{\inp,n-1}} .
\end{equation}
On the common calendar of \cref{fig:dates}, write $z^{(a)}_{i,k}$
for the value in period $k$ at slot $i$ of marker $a$, with
$a=0$ for the first marker and $a=1$ for its opposite.
For a target in period $n$ the summand in \eqref{eq:slots}
uses $z^{(a)}_{i,n-1}$ on an ordinary edge of marker $a$.
A cross edge $0\to1$ uses $z^{(0)}_{i,n-1}$ and a cross edge
$1\to0$ uses $z^{(1)}_{i,n-2}$. Both lags are $L+b+r_j-r_i$
by \eqref{eq:lags}. The budget term $\bar z_{\inp,n-1}$ is
local to the receiving marker.
These identities follow from
\eqref{eq:delay} by subtracting $l_j$ and dividing by $\lambda$.
A source at slot $r_i$ may also have passed the cutoff of another
gate, but effects from that other gate reach only blanks by
the ordered-difference property.

If $H_n=H_{n-1}=1$ and the errors are at most $\kappa_0$,
the difference between the preclip in \eqref{eq:slots} and the
intended one including the external input is bounded by
\begin{equation}\label{eq:nominalerror}
            2(\eta+\kappa_0)/\lambda < 10^{-3}
\end{equation}
when $\kappa_0$ and $\delta$ are small enough. Indeed
\eqref{eq:input} is then interior. With a silent opposite marker
we can omit $\eta$ in this estimate. In particular the exact
single-marker equations read the input
\begin{equation}\label{eq:tapex}
            \vartheta=\beta/\lambda=1/2-\bar z_{\inp}.
\end{equation}

In the finite population, write $s_i=M_t(i)/\varepsilon$ and let
$S_j$ consist of the states of $\Dblk$ strictly below the
responsive controller $j$. Since $\sum_{i\in S_j}w_i=l_j$ and $w_j=\lambda$, the
\emph{actual} passive mass in $j$ divided by $\varepsilon\lambda$
and the nominal reading are, respectively,
\[
  X=\clb{(y_t-\sum_{i\in S_j}s_i)/\lambda}{s_j/\lambda},
  \qquad z_j(y_t)=\cl{(y_t-l_j)/\lambda}.
\]
They can differ when the counts fluctuate, but both are zero
if $y_t\le0$. Clipping is 1-Lipschitz in each of the input
and the upper endpoint, so
$\lambda|X-z_j(y_t)|\le\sum_{i\in S_j\cup\{j\}}|s_i-w_i|$.
See also \eqref{eq:widthbound} and \eqref{eq:noise} for the aggregate
and finite-memory bounds. Strict margins protect zero or full
use for small width errors during the wait. For accumulated
fluctuations we retain the actual widths in \eqref{eq:actual}.

\section{How the population selects an orbit at a tie}\label{sec:mechanism}

The construction so far implements finitely many clipped
affine updates by one ranked arm. We now explain how the
updates convert the budget into the probability of reaching
the costly orbit. The two time scales are very different.
We observe the destination of an excursion a time of order
$\log N$ after a crossing. The scale of the waiting time
for a crossing is exponential in $N$.
We need the relative lengths of the two waits as well as
the probability of each outcome of the excursion.

\subsection{Two attracting orbits and a third, transient behavior}

Consider a residue with $\Cblk$ activations, called a marker
in \cref{sec:calendar}. In the single-marker equations
with zero output from $\fir$, its mean activation in units
of $\varepsilon$ evolves by \eqref{eq:marker} as
\[
     v_n=\left[\alpha\sum_{j=1}^m v_{n-j}-A\right].
\]
Both the zero and the full history persist. Near $\pi$ all
residues have zero activation in $\Cblk$. On the costly
cycle a single residue has full activation there every $L$
dates.

The permanent change of rank in \cref{thm:transfer}\textup{(2)}
puts the first low state $\ell$ ahead of $C_2$. This caps
the eventual mean activation in $\Cblk$ at $1/5$ and
leads to $\pi$ from every start (\cref{prop:swap}). A
different way to leave the costly orbit is to raise the
reading at its marker. In \eqref{eq:control} an alarm
$\alm=1$ gives output $\fir=1$ at the next update. That
output adds $\lambda/4$ to the next marker reading by
\eqref{eq:marker}. Sustained output returns even a full
history to zero. The updates activate the alarm on both markers if two
opposite markers rise to full activity. For a single rising
marker the alarm depends on a comparison of two fluctuations.

The choice of the small parameters is important. We fix the
list of updates and the period before the width $\lambda$,
take $\delta$ small compared with $\lambda$, then choose
$\varepsilon$ and the word laws. The interval for the
input is set last. In \eqref{eq:tapex} the input is
$\vartheta=\beta/\lambda$. We take
\[
      \xi(q)=2^{h_*}\vartheta,\qquad
      J=\tfrac12+\varepsilon\lambda 2^{-h_*}[3/5,4/5]
\]
with $h_*$ a sufficiently large fixed integer. The
updates can find the scale by repeated doubling.
\Cref{con:parameters} gives all choices in their order of
dependence. They are independent of $N$ and the program
encoded by $q$.

Three facts about this choice are proved in
\cref{sec:localization,sec:recurrence}.
First, in a sufficiently accurate trajectory, a large
activation on one residue excludes activation on all
but this residue and its opposite for the required time.
At any positive activation, even an arbitrarily small one,
the only possible effect from the $\Dblk$ states is a
nonnegative contribution to $y$ from the output
(\cref{lem:silence}). This justifies the use of the two
sets of equations in \cref{sec:calendar}. Second, the
full history with the alarm off and the comparison completed
defines an attracting orbit $\Horb_q$ of period $L$.
By the choice of indices in \eqref{eq:lowindex}, the
changes in cost at different phases cancel as $q$ varies.
We scale the rewards so that
\[
                     \cH:=\frac1L\sum_{x\in\Horb_q}c_q(x)
                              =1+1/L .
\]
Finally, every chain recurrent point is periodic with
period dividing $L$ (\cref{prop:cycles}). From any other orbit a bounded number of arbitrarily
small displacements interspersed with mean motion suffice
to reach one of the two attracting orbits. The intermediate behavior used for
the comparison can persist for a growing number of
dates without adding an infinite set of recurrent points.

This last fact explains where the budget can matter even
under \eqref{eq:local}. A rising marker can reach full
activation before its destination has been decided.
At initialization the updates load $\vartheta$ into
a register. For much of the subsequent computation
the population stays close to a third periodic orbit
(\cref{lem:middle}). Deviations from that orbit carry
the data on a decreasing scale. The scale remains large
compared with the noise for a growing number of operations.

Let $\Ap_0$ be a fixed small closed ball about $\pi$ and
$\Ap_1$ the union of disjoint closed balls about the
sites of $\Horb_q$, with the common radius specified in
\cref{sec:recurrence}. From each ball a common finite
number of mean steps gives exact agreement with the
corresponding orbit. Let $\Ap=\Ap_0\cup\Ap_1$.
By \cref{lem:entrance}, the maximum expected time to hit
$\Ap$ under Whittle's policy is at most $\exp(o(N))$.

\subsection{Why both waiting times have the same scale}

At date $t$ let $n_t$ be the number of arms in $\Cblk$ and
$U_t$ the number of them activated. For $n_t>0$ an upward
crossing means $U_t\ge0.65n_t$ and a downward crossing
means $U_t\le0.35n_t$. These are single-date tests.
A first crossing uses the first eligible date satisfying
the test. Consider the isolated experiment in
\cref{sec:randomness}. Start with
independent arms in the reference regime, with state law
$\pi$ and no past activation in $\Cblk$. Retain the
reference transitions except in $\Cblk$ at one residue
modulo $L$. At those sampled dates use the integer priority
cutoff in $\Cblk$. This defines an auxiliary probability,
without imposing feasibility on the other actions in this
experiment. Let $r_N(K)$ be the probability of an upward
crossing within $w_N$ samples, with
\[
   w_N=\left\lceil\exp\big(10^{-7}\delta^2\varepsilon^2 N\big)
                    \right\rceil,\qquad
                \Twait=Lw_N/r_N(K).
\]
By \cref{lem:rn} we have $r_N(K)=\exp(-\Theta(N))$
uniformly on $J$.

The high and low memory positions in \cref{con:words}
admit a reflection. Complementing the sampled bits and
reversing the order within a list of labels transforms
a downward passage from full activity into an upward
one at quota $N-K$.
This is a joint identity for random tables of counts
(\cref{lem:reflect}). For $K/N\in J$, resampling a small
fraction of entire label histories allows an upward passage
at $N-K$ to remain successful at $K$, while reducing the
relative entropy of the conditioned law. As a result
$r_N(N-K)/r_N(K)$ is exponentially small
(\cref{lem:strict}). The return from the costly cycle
typically begins with the \emph{rise of its opposite
marker}. It needs the same upward passage as departure
from $\pi$.

Return to the feasible index policy. For $x\in\Ap_i$ allow
a fixed preparation time $t_{\rm in}$ and let $S_i$ count
dates from then to the first upward crossing, starting with
the next date. From $\Ap_0$ use all residues. From $\Ap_1$
use only the residue opposite the full marker of the orbit
phase at the start. Uniformly on $J$ and on bounded
intervals of $h\ge0$,
\begin{equation}\label{eq:twowaits}
 \Prob_x(S_i>h\Twait)=\exp(-\lambda_i h)+O(\ee^{-cN})
        \quad (x\in\Ap_i),\qquad \lambda_0=L,\quad \lambda_1=1 .
\end{equation}
The comparison in \cref{prop:wait} proves
\eqref{eq:twowaits} by counting crossings on disjoint
time intervals. It controls attempts spanning a boundary
and simultaneous attempts on different residues. In
particular, the factor $L$ counts opportunities to
depart from the fixed point, even though the attempts
on different residues share the same population.
At the first observed crossing we discard the conditioning
on the auxiliary background used to separate the trials.
Subsequent transitions use the original law given the
observed past, without conditioning on future isolation
in the arrays.

We also need an occupation estimate before the crossing.
Write $x_t^{(0)}=\pi$, let $x_t^{(1)}$ follow the initial
phase of $\Horb_q$, and put $g_N=\lfloor\sqrt{w_N}\rfloor$.
For some fixed $C$ and $3Lg_N\le t\le\lceil\Twait\rceil$,
\begin{equation}\label{eq:resident}
 \Prob_x\big\{ S_i>t,\ 
    \|M_{t_{\rm in}+t}-x_{t_{\rm in}+t}^{(i)}\|
                   >C N^{-1/4}\big\}=o(N^{-1/4})
\end{equation}
uniformly by \cref{prop:wait}\textup{(2)}.
This estimate applies at each deterministic date. We will
sum it with the survival indicator when calculating mean
occupation times.

\subsection{What determines the destination}

For $i=0,1$ set $t_i=t_{\rm in}+S_i$ and consider
$\mathcal V_{i,N}=\{S_i\le\lceil\Twait\rceil\}$. Choose the
observation length
\begin{equation}\label{eq:mainwindow}
 \sigma=N^{-1/2},\qquad
 n_N=\lfloor\log_{2R}(1/\sigma)\rfloor,\qquad
 b_N=2L\lfloor\log_R(1/\sigma)\rfloor ,
\end{equation}
where $R>1$ is the fixed amplification factor in
\eqref{eq:gains}. The wait is truncated at $\lceil\Twait\rceil$
dates. Here $w_N$ counts samples of one residue, one per
period of $L$ dates. After a crossing we count $n_N$ and
$t_N=\lfloor\log_R(1/\sigma)\rfloor$ in periods, so the
test lasts $b_N=2Lt_N$ dates.

When the crossing is from $\Ap_1$, the two markers
can raise the alarm together. By \cref{lem:challenge},
\[
 \Prob_x\{\mathcal V_{1,N},\ M_{t_1+b_N}\notin\Ap_0\}
                         =o(N^{-1/4}) .
\]
For a crossing from $\Ap_0$ we condition on
$\mathcal V_N=\mathcal V_{0,N}$. This event is known
at the observed stopping date $t_0$. The array estimates
bound the probability of exceptional histories separately.

With full power and no errors, the updates read the input
in \eqref{eq:tapex} and approximate the endpoints in
\eqref{eq:coding}. For $\xi(q)$ in a compact subset of
$[3/5,4/5]\setminus B_{\xi}$, these approximations eventually
select the correct program uniformly
(\cref{lem:program,sec:machine}). The updates simulate
growing finite portions of the programs and repeat a binary
word for the selected one. Each return through the computing
layers halves the data scale, allowing a finite recurrent
set even when the program runs forever.

After startup with a single full marker, two running sums
accumulate centered linear combinations of innovations each
period while their gates are fully powered, unsuppressed and
interior (\cref{lem:increment}). On these compact sets,
\cref{lem:sumbounds} gives the interval on which this holds
with probability tending to one. The binary word specifies
which current sum to transmit. A second sum for
each component accumulates the transmitted values up to the
errors in \eqref{eq:tu}. Two groups of gates, the \emph{latches}, amplify the
result of comparing the magnitudes of these second sums.

A clock amplifies innovations of order $\sigma$ with
gain $R$ while another coordinate halves each period.
The two scales $\sigma R^j$ and $2^{-j}$ meet near
period $n_N$. For any fixed error probability we can
locate the start of the comparison within a bounded
window around $n_N$. With the choice of $R$ in
\eqref{eq:gains}, computation errors are $o(2^{-t_N})$
over the range in \cref{lem:startup}. The latches use
a separate gain $S$ in \eqref{eq:latches}. On $\mathcal V_N$
we count periods from the observed crossing, so period $j$
starts on date $t_0+jL$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Time & Role in the comparison \\
\midrule
Date $t_{\rm in}$ & Preparation ends before the first eligible date.\\
Date $t_0$ & First observed crossing, period zero.\\
Date $t_0+p+2$ & The bound in \eqref{eq:noise} uses only innovations after $t_0$.\\
Period $\hat n=n_N-\lceil\sqrt{n_N}\rceil$ & We evaluate the sums at a fixed period.\\
Periods near $n_N$ & The comparison begins at a random time.\\
By period $t_N$ & A latch exceeds $0.05$ in the setting of \cref{lem:latch}.\\
Date $t_0+b_N$ & We observe the population after the test.\\
\bottomrule
\end{tabular}
\end{center}
The bound \eqref{eq:bytime} allows amplification to continue
beyond the window for the start of the comparison. If
$M_{t_0+b_N}\notin\Ap$, we continue to the next hit of $\Ap$.

For $\xi(q)$ in a compact set away from $B_{\xi}$, let
$i(k)$ be the intended digit from \cref{lem:program}\textup{(1)},
chosen deterministically even on exceptional periods.
During initialization or a change of digit the gates need
not transmit exactly one component. By \eqref{eq:gu},
with probability tending to one the second row of
\eqref{eq:signed} transmits component $i(k)$ and suppresses
the other at period $k+1$, up to errors of order
$\sigma n_N^{1/4}$, for all but $o(n_N)$ periods
$1\le k<\hat n$. The total error in the second sums,
including these exceptions, is $o_{\Prob}(\sigma n_N^{3/2})$
by \eqref{eq:triangular}.

It takes two updates for a selected value to enter the
second sum. Thus for $n=\hat n$ each increment at
period $j$ in \eqref{eq:triangular} has weight
\[
          \sum_{k=j}^{n-2}\ind_{\{i(k)=i\}}
                =p'_{i,N}(n-j)+o(n)
\]
uniformly in $j$ for component $i$, with empty sums
equal to zero. Here $p'_{1,N}=h_{s_N}(e(\xi(q)))$ and
$p'_{0,N}=1-p'_{1,N}$. This uses the prefix estimate
\eqref{eq:freq} in \cref{lem:program}, proved by choosing
stage lengths of order $2^{s^2}$ times polynomial
factors. The change of stage caused by $n_N$ being a
constant multiple of $\log N$ up to rounding is harmless
by \eqref{eq:speed}.

In particular the sum of squared weights for component
$i$ is $(p'_{i,N})^2 n^3/3+o(n^3)$, including when the
fraction tends to zero. Write $t^*_{i,n}$ for the second
sum for component $i$ at period $n$, calculated from
the actual assigned counts as in \cref{sec:fluctuations}.
On these compact sets, whenever
$p'_{1,N}\to u$, \cref{prop:normal} gives
\[
      \frac{(t^*_{0,n},t^*_{1,n})}{\sigma n_N^{3/2}}
                      \ \Longrightarrow\ ((1-u)Z_0,uZ_1).
\]
For this conclusion the centering of the first sum has
to be exact. In \cref{lem:increment} we use actual
controller counts to derive the centered increments. Three correlations between
bits of a word are chosen to keep the covariance of $Z$
independent of the budget (\cref{sec:calibration}).
With probability tending to one, the sign of
$|t^*_{1,n}|-|t^*_{0,n}|$ determines whether the
comparison ends with a persistent marker or an alarm
(\cref{lem:latch,prop:choose}). The first outcome thus has
limiting probability $\Phi(u)$ in \eqref{eq:profile}.
On all of $J$, including coding boundaries, two prescribed
digits in each repeated word allow either outcome with
probability at least $\exp(-C_{19}s_N^2)$ by a change
of measure (\cref{prop:both}). This last bound is what
allows relative comparisons of gains even at budgets where
the gap vanishes.

\subsection{Stationary weights and the hard-budget gap}

We complete the proof at the stationary law of each finite
system. In particular we must account for the time spent outside both
regions even when the limiting probability of entering
the costly cycle is zero. We use the waits in
\eqref{eq:twowaits} and the additional observation
length $b_N$ in \eqref{eq:mainwindow}.

\begin{proof}[Proof of \cref{thm:transfer}]
\partproof{1} With the finite updates of \cref{lem:program}
proved in \cref{sec:machine} and the word laws of
\cref{sec:calibration}, the choices in \cref{con:parameters}
give the positive rational arm of \cref{con:words}.
All counts of slots, widths, biases and probabilities are
obtained by finite operations and terminating searches with
rational tests. Equations \eqref{eq:reward},
\eqref{eq:lowindex} and \eqref{eq:orbitcost} specify the
rewards. Apply \cref{prop:price,prop:cycles} and the
construction of $\Horb_q$ in \cref{sec:recurrence}.
The map $\xi$ and $J$ are given by \eqref{eq:budget},
\eqref{eq:tapex} and \eqref{eq:rescale}.

\partproof{2} Apply \cref{prop:swap} with the chosen scaling.

\partproof{3} We first give the stationary calculation for
all $K/N\in J$. From $x\in\Ap_i$ use the following stop
in \cref{lem:balance}. Wait the $t_{\rm in}$ initial dates
and then $\min(S_i,\lceil\Twait\rceil)$ dates. If
$S_i\le\lceil\Twait\rceil$, wait $b_N$ additional dates.
At this point, in either case, stop if already in $\Ap$,
and otherwise continue to the first hit of $\Ap$.
All decisions to stop use the observed past. By
\cref{lem:entrance} the expected additional wait to $\Ap$
is $o(w_N)$ uniformly, taking $\xi_0<10^{-7}\delta^2\varepsilon^2$
and using the Markov property. Relative to $\Twait$ this
has exponentially small order by \eqref{eq:boundsr}, as do
the preparation and $b_N$. Integration of \eqref{eq:twowaits}
therefore gives scaled mean lengths $a_i+O(\ee^{-cN})$
with \eqref{eq:waitmeans}, for some $c>0$.

For uniformly bounded Lipschitz tests with a common Lipschitz
constant, \eqref{eq:resident} permits replacement of the
occupation before the truncated crossing by that of the
corresponding reference trajectory. The first $3Lg_N$
dates have negligible relative length. At each later date,
on survival the expected absolute error with its survival
indicator is $O(N^{-1/4})$ by \eqref{eq:resident}. The
cumulative sum along any segment of a periodic trajectory
differs from its length times the period average by a bounded
amount. This proves \eqref{eq:segment} with
$\epsilon_N=N^{-1/4}$, in particular for $c_q$.

For $x\in\Ap_0$ put
\[
                   p_N(x)=\Prob_x(M_\tau\in\Ap_1\mid\mathcal V_N).
\]
On either side the joint probability of timeout and absence
from the starting region is $o(N^{-1/4})$ by
\eqref{eq:resident}. Thus \eqref{eq:twowaits} and
\eqref{eq:challenge} give \eqref{eq:changes} with this
$p_N(x)$ and the same $\epsilon_N$. By \cref{lem:balance}
the stationary averages of the indicated tests differ by
$O(N^{-1/4})$ from their integrals against
\[
  \frac{1}{1+Lp_0}\,\delta_\pi
       +\frac{Lp_0}{1+Lp_0}\,\frac1L\sum_{x\in\Horb_q}\delta_x ,
\]
where $p_0$ is a convex average of the $p_N(x)$ and
$\delta_x$ denotes unit mass at $x$. Taking $\psi=c_q$ and using
\eqref{eq:cost}, \eqref{eq:orbitcost} and part (2) yields
\begin{equation}\label{eq:finiteloss}
                  \gap=\frac{(L+1)p_0}{1+Lp_0}+O(N^{-1/4}).
\end{equation}

Now take any sequence with $K/N$ in the specified compact
set. Pass to a subsequence on which
$p'_{1,N}=h_{s_N}(e(\xi(K/N)))\to u$.
By \cref{prop:choose}, $p_N(x)\to\Phi(u)$ uniformly over
starting grid points. Indeed the two probabilities in
\eqref{eq:choose} sum to $1+o(1)$, and the stopping rule
keeps the destination whenever it has reached either region
at the end of the test. Hence \eqref{eq:finiteloss} and
continuity of $f$ give \eqref{eq:transfer} along this
subsequence. Every sequence has such a subsequence.
Applying the argument to a sequence violating uniform
convergence proves the stated uniformity.

\partproof{4} Throughout $J$, \cref{prop:both} gives
$p_0,1-p_0\ge\exp(-C_{19}s_N^2)$. In
\eqref{eq:finiteloss} the leading fraction is at least
$p_0$, and its difference from 1 in absolute value is
$(1-p_0)/(1+Lp_0)$. Since $s_N^2\le\log_2\log_2 N$,
both lower bounds dominate $N^{-1/4}$. Increasing the
exponent $C'$ gives \eqref{eq:recover} for the gap.
\end{proof}

We can now locate the decision problem of \cref{thm:decision}
in the classification of \cref{cor:criterion}. Its only
ambiguity is the weight shared by the two attracting orbits.

\begin{corollary}\label{cor:tie}
For every $q\in I_*$ the orbits with minimum tree
cost are exactly $\{\pi\}$ and $\Horb_q$. In particular
\cref{thm:decision} holds with two such orbits, one of
which is the strictly split fixed point. The conclusions
persist if a full list of recurrent sites and an algorithm
for the certified estimates in \cref{thm:statlog} are
provided with the input.
\end{corollary}

\begin{proof}
Take $K/N\in I_*$ tending to $q$. For any fixed ball around either
$\pi$ or one site of $\Horb_q$ use a nonnegative Lipschitz
test supported in the ball and equal to one at its center.
By \eqref{eq:mixture}, the estimates in the proof of
\cref{thm:transfer}\textup{(3)} and \eqref{eq:both},
and continuity of the sites, its stationary integral is
bounded below by an inverse power of $\log N$.
If $U_q$ were positive at such a site, it would be
bounded away from zero on a smaller ball. The integral
there would be exponentially small by \eqref{eq:statlog}
and the polynomial number of grid points. The hypotheses
for this estimate at real $q$ hold by \cref{prop:local}. From any other
periodic orbit there is zero cost $D_q$ to one of the
two by the proof of \cref{lem:entrance}. Indeed the
displacements there have arbitrarily small total action
and are followed by deterministic motion onto the orbit.
Such a starting orbit cannot minimize by Step 4 of
\cref{thm:statlog}. At rational inputs the additional data can be computed
by \cref{prop:cert,thm:statlog}.
\end{proof}

\section{Optimal recovery by infrequent changes of priority}
\label{sec:recovery}

The time spent near the costly period has two effects. It
determines the loss under the index policy and also how much
one can gain by leaving that period early. We quantify the
second effect by the bias of the original count chain. We
then exhibit a change on a single date whose effect on the
bias is asymptotic to its full range. Throughout this section
we use $q=K/N\in J$, with uniform estimates. The extra smallness conditions on $\lambda$ and on
the interval of $\beta$ are included in \cref{con:parameters}.

Let $\Tret$ be the maximum, over initial counts, of the
mean time to hit $\Ap_0$ under Whittle's policy, including
time zero. Recall the gain $\gain(d)$ in \eqref{eq:gain}
and the average cost $\cH=1+1/L$ on $\Horb_q$ in
\eqref{eq:orbitcost}. Put
\begin{equation}\label{eq:crit}
          \bar c=V-\Vw,\qquad \crit=(\cH-\bar c)\Tret .
\end{equation}

\begin{theorem}\label{thm:rare}
For the arm of \cref{thm:range}, we can choose $\Ap_0$
about $\pi$ as in \cref{sec:recurrence} and another fixed closed
ball $\Trig$, both with rational centers and positive
rational radii, so that the following statements hold
uniformly for $K/N\in J$.
\begin{claims}
\item We have $\Tret=\exp(\Theta(N))$ and, uniformly in $0\le d\le1$,
\begin{equation}\label{eq:rare}
          \gain(d)=(1+o(1))\min\{\gap,d\crit\}.
\end{equation}
\item A stationary policy that interchanges two adjacent
priorities on $\Trig$ and follows Whittle's policy elsewhere
has reward $\Vb$ and intervention frequency $\freqb$ satisfying
\begin{equation}\label{eq:freqb}
        V-\Vb\le\ee^{-cN},\qquad
        \freqb=(1+o(1))\gap/\crit
\end{equation}
for some $c>0$ and all large $N$.
\item Use the same interchange on $\Trig$ whenever it would
leave the number of interventions in the first $t$ dates at
most $\lfloor td\rfloor$, counting the current date as the
$t$th. Otherwise use Whittle's policy. This rule attains
\eqref{eq:rare} to relative error $o(1)$ uniformly for
$0<d\le1$, with the stated count bound on every sample path.
\end{claims}
\end{theorem}

\subsection{The time to return and the bias of the original policy}

Let $P_{\rm W}$ be the transition operator on functions of
counts under Whittle's rule. For a feasible allocation $z$
at grid point $x$ (so $Nz$ consists of integer counts),
write $P_z$ for its law of the next state and
$c(z)=\sum_{i,a}z_i^a c_i^a(0)$ for its cost. In particular
$c_q(x)$ in \eqref{eq:cost} is the cost of the original
ranking. Let $h$ solve the Poisson equation
\begin{equation}\label{eq:poisson}
            h-P_{\rm W}h=c_q-\bar c,\qquad
                         \min_{\Ap_0\cap\Delta_N}h=0 .
\end{equation}
A solution exists and is unique by positivity and
\eqref{eq:cost}. All suprema and infima over regions in
this section are over grid points. For the finitely many
sizes at which $\Ap_0$ contains none, normalize $h$ at any
one state.

Use the balls of \cref{sec:recurrence}. In particular on
$\Ap_0$ the transitions are the reference ones and the cost
is zero. Since the columns of $Q$ share a positive reset
probability, $Q$ contracts total variation by a factor at
most $\rho<1$. Hence by \eqref{eq:innovation} the probability
of leaving $\Ap_0$ on the next date from any point in it
is at most $\exp(-cN)$ for some $c>0$. Write $\tau_0^{\rm hit}$
for the first hitting time of $\Ap_0$, including time zero.
Summing \eqref{eq:poisson} up to any integrable stopping time
$T$ of the original chain gives
\begin{equation}\label{eq:biasstop}
 h(x)=\E_x\sum_{t<T}(c_q(M_t)-\bar c)+\E_x h(M_T).
\end{equation}
Indeed first stop at $T\wedge n$ and use boundedness at
each fixed population size to pass to the limit. We
will apply this identity at returns to $\Ap$ and compare
the means with $\Twait$ in \eqref{eq:timeT}.

\begin{lemma}\label{lem:bias}
Under Whittle's policy, as $N\to\infty$,
\begin{align}
  \Tret=\max_x\E_x\tau_0^{\rm hit}
       &=(1+o(1))\Twait,\qquad
      \inf_{x\in\Ap_1}\E_x\tau_0^{\rm hit}=(1+o(1))\Twait,
                                                    \label{eq:ret}\\
  \sup_{\Ap_0}|h|&=o(\Twait),\qquad
             \sup_{\Ap_1}|h-\crit|=o(\Twait),       \label{eq:biasends}\\
  \operatorname{span}(h)&=(1+o(1))\crit .           \label{eq:biasspan}
\end{align}
\end{lemma}

In the proof in \cref{sec:pulse}, the expected time to
return from $\Ap_1$ is obtained by restarting the
truncated observations of \cref{sec:mechanism}. We
exclude earlier visits to $\Ap_0$ before the crossing.
Inside $\Ap_0$ the count laws from any two starts almost
coincide after $p+1$ steps, since $Q^{p+1}$ has equal
columns. This controls differences of biases even though
the times to return from outside can be exponentially large.

\subsection{One intervention on the costly orbit}

The permanent interchange of $C_2$ and $\ell$ in
\cref{prop:swap} restricts service below $C_1$. To act only
occasionally we use the adjacent pair $D_0,C_1$.
Activating $C_1$ on a
date when it usually receives no service has an effect over
$p$ subsequent dates. We select the date so that the effect
reaches every alarm slot before the marker can decrease
appreciably. Write $\diamond$ for the priority order that puts
$C_1$ immediately ahead of $D_0$ and is otherwise unchanged.

\begin{lemma}\label{lem:pulse}
There exist a fixed closed ball $\Trig$ with rational center
and positive rational radius and an integer $j_*>0$ with
the following properties on $J$.
\begin{claims}
\item $\Trig$ lies in $\Ap_1$ and contains one site of
$\Horb_q$ in its interior, with a uniform margin. On $\Trig$
the order $\diamond$ changes the allocation.
\item From any $x\in\Trig$ one mean update with $\diamond$
followed by $j_*-1$ updates with Whittle's policy takes the
state into the interior of $\Ap_0$ without revisiting
$\Trig$ at any positive time through $j_*$. These conclusions
hold with uniform positive margins.
\end{claims}
\end{lemma}

The pulse acts at a date outside the marker and all
the slots. In the sum \eqref{eq:delay} its effect at
the marker and each slot is positive for an entire
memory. The marker remains close to full long enough
for the alarm to be activated. Once on, the alarm
clears the marker even under the original priority.
\Cref{sec:pulse} verifies the signs and margins that
permit a single fixed ball for all the budgets.

\subsection{Optimal gain at a given intervention frequency}

Let policy $\mathrm B$ use $\diamond$ on $\Trig$ and the index
order elsewhere. This stationary policy depends only on the empirical state.
Its count chain is positive, so its reward and intervention
frequency are limits independent of the initial law.

\begin{lemma}\label{lem:trig}
For the policy $\mathrm B$, $V-\Vb\le\exp(-cN)$ for some
$c>0$. Uniformly at grid points $x\in\Trig$, if $z$ is the
allocation of $\diamond$, then
\begin{equation}\label{eq:drop}
                h(x)-P_z h+\bar c-c(z)=(1+o(1))\crit .
\end{equation}
\end{lemma}

\begin{proof}
Under Whittle's policy the worst expected time to hit
$\Ap_0\cup\Trig$ is at most $\exp(o(N))$.
Indeed the expected time to hit $\Ap$ satisfies
\eqref{eq:entrance}. From $\Ap_1$ the mean motion visits
the site in the interior of $\Trig$ in a bounded number
of dates by the finite agreement in \cref{sec:recurrence}.
By \eqref{eq:innovation} over these dates the probability
of missing $\Trig$ is at most $\exp(-cN)$ for some $c>0$.
Restarting from any miss gives the asserted bound by a
geometric sum.

Before hitting $\Ap_0\cup\Trig$, policy $\mathrm B$ uses
Whittle's order. From $\Trig$ it reaches $\Ap_0$ within
$j_*$ steps with probability at least $1-\exp(-cN)$, by
\cref{lem:pulse} and \eqref{eq:innovation}. Indeed following
the prescribed one switch and then the unmodified order
within a sufficiently small fixed error over these dates
entails no further visit to $\Trig$. A second geometric sum
therefore gives $\sup_x H(x)\le\exp(o(N))$, where
$H(x)=\E_x^{\mathrm B}\tau_0^{\rm hit}$. Write $P_{\rm B}$
and $\mu_{\rm B}$ for the transition operator and invariant
law under this rule. Since $H-P_{\rm B}H=1$ off $\Ap_0$
and $H=0$ on $\Ap_0$, stationarity gives
\[
        \mu_{\rm B}(\Ap_0^c)
             =\int_{\Ap_0}P_{\rm B} H\,\dd\mu_{\rm B}
             \le \ee^{-cN}\sup_x H(x).
\]
The cost vanishes on $\Ap_0$ and is bounded everywhere,
which proves the reward estimate.

For \eqref{eq:drop} use a single allocation $z$ followed
by the original order for $j_*-1$ dates. At the final
date the state is in $\Ap_0$ except with exponentially
small probability. Thus by \eqref{eq:biasstop} starting
after the intervention, $P_z h=o(\Twait)$ using
\eqref{eq:biasends} and \eqref{eq:biasspan}. Since
$h(x)=\crit+o(\Twait)$ and $\crit$ is bounded below by a
positive multiple of $\Twait$, the bounded one-step cost
does not affect \eqref{eq:drop}.
\end{proof}

For two stationary rules on the count space, the gain of the
second over the first equals the mean one-step advantage
relative to the first. The mean uses the second rule's stationary
law of counts and allocations \cite[Section~2.1 and Lemma~4.1]{EKM}.
At fixed $N,K$ the kernels of all such rules contract total
variation in one step by a common factor less than one, since
all their entries are at least $p_{\min}^N$. For general
nonanticipating policies we derive the comparison directly by summing
\eqref{eq:bellman} and \eqref{eq:poisson} along the process.

\begin{proof}[Proof of \cref{thm:rare}]
\partproof{1} The order of $\Tret$ follows from
\eqref{eq:ret} and \eqref{eq:boundsr}. For any feasible
allocation $z$ at $x$ put
\[
                     b(x,z)=h(x)-P_z h+\bar c-c(z).
\]
This vanishes on Whittle's allocation by \eqref{eq:poisson}.
For every choice of $z$ it is at most
$\operatorname{span}(h)+\bar c=(1+o(1))\crit$ by
\cref{lem:bias}. For any policy $\sigma$ with actual
allocations $z(t)$,
\begin{equation}\label{eq:performance}
 V^\sigma_{N,K}-\Vw
     =\limsup_{T\to\infty}\frac1T
                 \E_\sigma\sum_{t=0}^{T-1}b(M_t,z(t)).
\end{equation}
Indeed the terms with $h$ telescope in expectation. The
single-arm biases in \eqref{eq:bellman} also telescope,
giving $V$ minus the average cost for the average reward,
up to a vanishing endpoint term. All biases are bounded
at each fixed size. Thus the supremum in \eqref{eq:gain}
is at most the smaller of $\gap$ and $(1+o(1))d\crit$.

For a lower bound, the allocation differs on exactly
$\Trig$ under policy $\mathrm B$. By \eqref{eq:drop}
and \eqref{eq:performance} its gain per intervention is
$(1+o(1))\crit$. Its total gain per date is
$(1+o(1))\gap$ by \cref{lem:trig} and the lower bound in
\cref{thm:transfer}\textup{(4)}. Choose this policy once at initialization
with probability $\min(1,d/\freqb)$, using Whittle's policy
otherwise. Both component policies have limiting expected
averages. The resulting gain is the minimum of the gain
of policy $\mathrm B$ and $d$ times its gain per intervention.
This proves \eqref{eq:rare}, with errors independent of $d$.
At $d=0$ the upper bound gives zero gain exactly.

\partproof{2} The exponential estimate is \cref{lem:trig}.
Dividing the two gain estimates in part (1) gives the
frequency in \eqref{eq:freqb}.

\partproof{3} Let $C_t$ count interventions up to but excluding
date $t$. The rule uses $\diamond$ at $M_t\in\Trig$ if
$C_t+1\le\lfloor(t+1)d\rfloor$. Therefore $C_t\le\lfloor td\rfloor$
on every path. For any horizon $T$, let $s$ be the first date
after the last refusal for lack of allowance before $T$, taking
$s=0$ if there was no refusal. Then
\[
 C_s=\lfloor sd\rfloor,\qquad
 C_T=C_s+\sum_{t=s}^{T-1}\ind_{\Trig}(M_t).
\]
All decisions in this suffix agree with policy $\mathrm B$.

To handle the random choice of suffix let $g-P_{\rm B}g
=\ind_{\Trig}-\freqb$ and define the martingale under the
actual rule by
\[
       Z_j=\sum_{t<j}
        \big(g(M_{t+1})-\E(g(M_{t+1})\mid\mathcal F_t)\big).
\]
Such a $g$ exists by stationarity and positivity. On each
path we have
\[
 C_T=\lfloor sd\rfloor+(T-s)\freqb
                    +g(M_s)-g(M_T)+Z_T-Z_s .
\]
At fixed $N,K$, the increments are bounded, so
$\E\max_{j\le T}|Z_j|=O_{N,K}(\sqrt T)$ by the martingale
maximal inequality. Thus $\liminf_T \E C_T/T\ge\min(d,\freqb)$.
Applying \eqref{eq:performance} and the uniform lower bound
in \eqref{eq:drop} at each intervention gives a gain of at
least $(1-o(1))\crit\min(d,\freqb)$. Parts (1) and (2)
complete the proof.
\end{proof}

At fixed size the right derivative of $\gain$ at zero is exactly
$\max_{x,z} b(x,z)$. Indeed \eqref{eq:performance} bounds
the gain by $d$ times this maximum. If the maximum is positive,
using a maximizing allocation only at its maximizing state gives
a positive intervention frequency, by positivity, and attains
the bound there. Mixing with Whittle's rule at initialization
gives equality at all smaller frequencies. This also shows why
\eqref{eq:drop} suffices for arbitrarily small $d$.

If $\Ap_0\cap\Delta_N\ne\varnothing$, as holds for all large $N$,
the mean times to hit $\Ap_0$ are finite by positivity.
Linear equations for these times and the stationary law of the
original count chain give both factors of $\crit$. The rule in
\cref{thm:rare}\textup{(3)} needs neither of them. It can
change a positive fraction of all assignments on a date when
it acts. A cap on the number of individual reassignments at
every date would pose a different optimization problem.

\section{What the budget determines about the cost of recovery}
\label{sec:exponent}

In \eqref{eq:rare} we maximize the gain over Whittle's policy
subject to an intervention frequency of at most $d$, as in
\eqref{eq:gain}. The gain $\gain(d)$ is capped by
$\gap=\Vopt-\Vw$. The best remaining loss relative to the
hard-budget optimum is $\gap-\gain(d)$. In particular,
$\gain(0)=0$ by \eqref{eq:performance} and $\gain(1)=\gap$.

We now compare the hard-budget optimum and the two changed
orders with the relaxed value $V$.
Under the reference transitions, the number of arms available
at or above the neutral state $D_0$ after $p+1$ dates has a
binomial distribution. Although the transitions can change
when this number falls below $K$, we will see that the mean
shortfall under the reference law gives the leading cost for
all three comparisons.

Put $h_+=H+D$, $a=h_+\pi=1/2+\varepsilon\delta$ and
\begin{equation}\label{eq:bin}
 \begin{aligned}
 E_{N,K}&=\frac1N\E(K-X)_+,\qquad X\sim{\rm Bin}(N,a),\\
 I_{\rm cap}(q)&=q\log(q/a)+(1-q)\log((1-q)/(1-a)).
 \end{aligned}
\end{equation}
By \eqref{eq:budget}, $a-q=\varepsilon A>0$. The indices in \eqref{eq:cheapest} are chosen so that
\[
       \sigma_*:=\min_{j\text{ below }D_0} c_j^1(0)
                 =c_{C_1}^1(0)>0 .
\]
We use the final reward scale in \eqref{eq:orbitcost}.
The following result includes policy $\mathrm B$ of
\cref{thm:rare}\textup{(2)}, acting on every visit to $\Trig$.

\begin{theorem}\label{thm:cap}
There is a $c>0$ such that, uniformly for $q=K/N\in I_*$,
\begin{equation}\label{eq:hardloss}
     V-v=\sigma_* E_{N,K}\big(1+O(\ee^{-cN})\big)
           \qquad(v=\Vopt,\Vr,\Vb).
\end{equation}
In particular the unavoidable cost is of order
$N^{-3/2}\exp(-NI_{\rm cap}(q))$.
\end{theorem}

For the lower bound on $V-\Vopt$ in \cref{sec:budgetcost},
couple the optimal rule to the reference proportions $Y_t$
until its first positive cost. Count a shortage at $p+2$ only
if $Y_{p+1}$ lies in the ball $\mathcal G_q$ about $\pi$
defined there. Given the history through a first costly
decision at any $t<p+2$, the probability of this joint event
is exponentially small by \eqref{eq:interior}. By \eqref{eq:outside}, shortages with $Y_{p+1}$ outside the
ball contribute exponentially little relative to $E_{N,K}$. For the upper bounds, the two changed
orders have the same cost on small shortfalls and sufficiently
short returns after large ones.

\subsection{The frequency required for recovery}

A shortage in \eqref{eq:bin} may last just one date. The
intervention in \eqref{eq:freqb} addresses a much rarer event,
a transition to the costly period. The minimum action required to reach that period
determines the exponential rate of the intervention frequency.
This rate can be computed even though we cannot in general
decide whether the gain will vanish.

Use $E_0=\{\pi\}$ and $E_1=\Horb_q$ in the notation of
\cref{def:trees}. Write $B_i(q)=D_q(E_i,E_{1-i})$ for
$i=0,1$. All assertions below apply on the full interval
$I_*$ of \cref{prop:local}.

\begin{theorem}\label{thm:barrier}
For the arm in \cref{thm:range} the following hold.
\begin{claims}
\item $B_0(q)=B_1(q)=:B(q)>I_{\rm cap}(q)$.
The function $B$ is continuous and computable. For some
$c_0>0$ and any $q<q'$ in $I_*$,
\begin{equation}\label{eq:strictB}
                   B(q)-B(q')\ge c_0(q'-q).
\end{equation}
\item Uniformly for $q=K/N\in I_*$,
\begin{equation}\label{eq:exponents}
 \frac1N\log \Tret=B(q)+o(1),\qquad
 -\frac1N\log \freqb=B(q)+o(1).
\end{equation}
For each rational tolerance one can compute a common $N_0$
for the two errors, valid at every $N\ge N_0$.
\end{claims}
\end{theorem}

To see why the two path costs agree, apply the finite
passage estimates of \cref{lem:boundedpaths} first
from one orbit, then from the other. The mean return
time from the costly orbit has logarithm
$N B_1(q)+o(N)$. The mean time between visits to
$\Trig$ under the changed policy has logarithm
$N B_0(q)+o(N)$. But \eqref{eq:freqb} and the lower
bound in \eqref{eq:recover} imply
$\log(\Tret\freqb)=o(N)$. Thus the path costs agree.
The full comparison in \cref{sec:passages} gives
effective errors using only exponential estimates.
It also proves the strict inequalities, by controlling
the cost of leaving a ball around $\pi$ and applying the
resampling argument of \cref{lem:strict} to two budgets.

In particular, let $K/N$ tend to $q$ within $I_*$ and allow frequency $d_N=\exp(-bN)$ with $b>0$.
By \eqref{eq:rare}, \eqref{eq:freqb} and \eqref{eq:exponents},
\[
     \frac{\gain(d_N)}{\gap}\longrightarrow
        \begin{cases}
              1,& b<B(q),\\
              0,& b>B(q).
        \end{cases}
\]
For a computable $b$ strictly between the endpoint rates
there is a unique computable budget separating these two
regions, by \eqref{eq:strictB} and approximation by strict
brackets. At $b=B(q)$ the exponent alone does not determine
the fraction recovered. By \eqref{eq:rare} one must compare
$d_N$ with $\gap/\crit$ at the actual size and quota.

By Step~1 of the proof of \cref{thm:cap} in
\cref{sec:budgetcost}, the binomial shortage probability has
order $N^{-1/2}\exp(-NI_{\rm cap}(K/N))$. Both parts of
\cref{thm:barrier} therefore imply that the interventions of
policy $\mathrm B$ are exponentially less frequent than these
shortages. In \eqref{eq:hardloss} the mean shortfall per arm
has an additional factor of order $1/N$ relative to that probability.

\section{Implications for priority decisions}\label{sec:outlook}

An operator who knows the arm and the quota can compute
the order and evaluate it at any fixed size for rational data
and a rational initial law. Under the assumptions of
\cref{sec:actions}, if the chain recurrent set of the mean
map $F_q$ is finite, either strict comparison at a rational
budget can also be certified whenever it holds. In particular, observing
two basins of attraction need not settle which policy to
use. The three-state calculation in \cref{sec:three}
gives budgets with the same split state and the same
local dynamics at the fixed point. At one budget the index
policy is exponentially accurate. At another it loses
a positive amount per arm in the limit.

At a tie the question is how likely a rare excursion is
to end at the costly orbit. In \cref{thm:range} this
probability can depend on the population size in ways
that preclude a general decision algorithm. On $J$ the
permanent interchange swaps $C_2$ and $\ell$. Policy
$\mathrm B$ instead swaps $D_0$ and $C_1$ on visits to
$\Trig$. By \eqref{eq:crit} and \eqref{eq:drop} its gain
per intervention is asymptotic to $(\cH-\bar c)\Tret$.
On $I_*$ it recovers asymptotically the entire gap even
though it acts exponentially less often than binomial
shortages occur.

The scale of the construction limits its direct use.
In \eqref{eq:gains}, $r_*\ge8$ implies $S\ge2^{144}$.
By the copy rule following \eqref{eq:latches}, even one
latch uses more than $4S$ copies. Each needs a separate
controller state (\cref{sec:calendar}), so this latch alone
requires more than $2^{146}$ states. The intervals encoding
different behaviors can also be very narrow.

The supplementary calculations check all 150 feasible
state and allocation pairs in the three-state example
at $N=7$, $K=3$. The tests in \texttt{supplement/README.md}
also cover a reduced arm with 1,967 states and $(m,L,p)=(5,2,20)$,
reflection of finite arrays, selected routing and arithmetic
operations, and an eight-age covariance calculation. The
intervention check bounds the scalar deficit for the first
$2m$ primary samples under the pulse \eqref{eq:kick}, with $m=1000$.
\Cref{app:updates,app:orbits,app:waits,app:test,sec:calibration,app:cost}
give estimates for the full arm without enumerating its
state space.

The impossibility result leaves open a classification of
ties for small state spaces or under further restrictions
on excursion paths. The general stationary comparison requires finite
chain recurrence and positive transition probabilities.
Without those two hypotheses, \cref{lem:match} still
gives a necessary and sufficient condition under the
single-arm assumptions of \cref{sec:generaltest}. It retains
a limit over population sizes.
The sharp recovery law measures dates on which the
allocation changes. Finding the corresponding law with
a separate cap on how many arms can be reassigned on
each date is open.

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively in developing the construction,
searching for and checking proofs, examining related work, writing
and revising the manuscript, and preparing and running computational
checks. The mathematical arguments are given in the text.

\appendix
\crefalias{section}{appendix}
\section{Finite certificates and passage estimates}\label{sec:estimates}

The tree comparison in \cref{sec:actions} uses three
computations from the primitive data. We give the search
for recurrent sites, the probability bound for a single
transition and the bounds for a path of unprescribed length.

\subsection{How to recognize a complete list of sites}

A candidate list can be obtained from an iterate, but
solving one periodicity equation alone need not find all
chain recurrent points.

\begin{proof}[Proof of \cref{prop:cert}]
Each chain recurrent point lies on a complete trajectory
of chain recurrent points. Indeed repeat its approximating
lists in both directions and take a diagonal limit centered
at the point. If the set is finite, $F_q$ therefore permutes
it. Every trajectory then approaches the finite set by
compactness, and the nearest sites eventually follow the
permutation by continuity and separation.

For each positive integer $k$ solve $F_q^k(x)=x$ on the
finitely many rational affine branches. Retain the lists
of nonempty finite solution sets, which have rational sites
by linear elimination. A complete list will occur when the
chain recurrent set is finite, by taking a common multiple
of the periods. We describe two tests to recognize a complete
finite list.

Around the listed sites $a$ take disjoint closed balls of a
small common rational radius $r$, interior to the simplex.
Indeed every coordinate of $F_q(x)$ is at least
$p_{\min}$ and all listed sites are periodic. Require that
an image of a point in the ball at $a$ can meet the union
of the balls only in the ball at $F_q(a)$. Also require
\[
       F_q(a+v)=F_q(a)+U_a(v)
\]
throughout each ball, with $U_a$ positively homogeneous.
Such radii are available by continuity and \eqref{eq:priority}.
Indeed nonzero prefix differences keep their sign when $r$
is small, and any prefix difference zero at $a$ changes
linearly in $v$. For the second requirement one need only check that each
prefix difference nonzero at the center keeps its sign.
Both tests use rational linear inequalities. We now check the list.

\prstep{1}{Enclosure by the balls}
Certify that every chain recurrent point is in the union
of the open balls. For a finite rational mesh of covering
radius $d$ draw an arrow from $x$ to $y$ when
$\|y-F_q(x)\|_{\TV}\le(2+C)d$, using a rational Lipschitz
constant $C$ in total variation. Require that no directed
closed walk of positive length visits a vertex at distance
at least $r-d$ from the list. Rounding a circular list of
error at most $d$ proves sufficiency. If the enclosure holds,
then a sufficiently fine mesh passes the test. Otherwise
closed walks along meshes with $d\downarrow0$ would yield
a chain recurrent point outside the open balls.

\prstep{2}{Exclusion of other motions in the balls}
For some integer $l$ require that every exact trajectory
in the closed balls from time $-l$ to $l$ has its central
point at distance less than $r/2$ from the list. This is
a finite test by linear elimination on the branches.
If both certificates hold, consider a complete trajectory
of chain recurrent points. Write it as $a_t+v_t$ using the
centers, which follow the permutation. If
$s=\sup_t\|v_t\|_{\TV}>0$, the sequence
$a_t+(r/s)v_t$ is an exact trajectory in the closed balls
by homogeneity. Some point has displacement greater than
$r/2$, a contradiction. Hence the list is complete.

Conversely, for a complete finite list, failure for every
$l$ gives a complete trajectory in the closed balls with
central displacement at least $r/2$ by a diagonal limit.
Its accumulation points in both directions are listed
sites. The trajectory thus approaches the same periodic
orbit in both directions, in the phases prescribed by the
centers. Its central point is chain recurrent, since one
can join the two ends of a long segment through the exact
periodic orbit with arbitrarily small errors. This is a
contradiction. Fix an enumeration of positive rational radii
and a computable sequence of rational meshes with covering
radii tending to zero. In round $s$ test all $k,l\le s$
with the first $s$ radii and meshes. Each round is finite. Stopping at the first simultaneous success therefore
gives exactly the claimed termination condition.
\end{proof}

\subsection{Rounding one transition}

Minimizing over real tables in \eqref{eq:action} gives
the rate for an exact count because both margins can be
preserved in rounding.

\begin{proof}[Proof of \cref{lem:onestep}]
Use the table $t_{ia,j}=z_i^a v_i^a(j)$ with row totals
$z_i^a$ and column totals $y_j$. With $s(u)=u\log u$
and $s(0)=0$, the objective in \eqref{eq:action} equals
\begin{equation}\label{eq:tableentropy}
       \sum_{ia,j}s(t_{ia,j})-\sum_{ia}s(z_i^a)
                       -\sum_{ia,j}t_{ia,j}\log P_i^a(j),
\end{equation}
which is continuous with a computable square-root
modulus in the entries and margins by $|s'(u)|\le3/\sqrt u$
on $(0,1]$. Grouping the entries by destination in the log-sum
inequality gives $I_q(x,y)\ge D_{\rm KL}(y\Vert F_q(x))$.
Grouping again according to the sign of $y_j-F_q(x)_j$
gives \eqref{eq:discrepancy} by the second derivative
bound 4 for binary relative entropy. At the mean use
$v_i^a=P_i^a$. With positive transitions we can rematch
a table to new margins at total variation cost at most
the sum of the two changes. Couple each old index to
the new one retaining common mass, and apply both
conditional replacements to a draw from the table.
This proves the modulus using \eqref{eq:priority}.

For a feasible grid step multiply a minimizing table by
$N$. There is an integer table with each entry rounded
to its floor or ceiling and both margins unchanged.
Indeed in the bipartite graph of fractional entries
each nonisolated vertex has degree at least two, by the
integer margins. Along a cycle add and subtract the same
amount alternately until an entry becomes integral, and
repeat. The change of normalized
entries in sum is at most $2|\mathcal X|^2/N$. Since
$|s(u)-s(v)|\le d'(2+\log(1/d'))$ for $d'=|u-v|>0$,
the change in \eqref{eq:tableentropy} is $O(\log(N+1)/N)$.
For each row the log of its multinomial probability
differs from $-N$ times its entropy contribution by at
most a computable multiple of $\log(N+1)$. This follows
by bounding $\log n!$ between the integrals of $\log t$
from 1 to $n$ and from 1 to $n+1$, treating zero separately.
Use the rounded table for a lower probability bound and
sum over at most $(N+1)^{2|\mathcal X|^2}$ integer tables
for an upper bound. This proves \eqref{eq:steplog}.
\end{proof}

\subsection{Controlling the number and length of path segments}

We now allow the hitting time to range from a constant to
a small exponential in the population size. Here $M$ is the
one-step bound after \cref{def:action}.

\begin{proof}[Proof of \cref{lem:boundedpaths}]
We bound lengths, estimate the probabilities and control
the effect of rounding the paths. Take $0<\eta<1$, decreasing the tolerance if necessary.

\prstep{1}{Visits near the recurrent points}
Let $m_*$ be the total number of sites. Take disjoint
open balls about them of a common rational radius $r>0$.
Any two points in the same ball can be joined at cost
less than $\eta/(16m_*)$ for small $r$, by following one
full period of the center with the two endpoints changed,
using \cref{lem:onestep}. This includes periods of length
one. All choices can be uniform by compactness and
the specified affine list, since the sites are distinct.
There are an integer $n_1$
and a rational $u>0$ such that each path of $n_1$ steps
with all vertices outside these balls has some step of
discrepancy $\|y-F_q(x)\|_{\TV}>2u$. Otherwise by
compactness there is a parameter and an infinite trajectory
of its mean map outside all the balls, contradicting
\cref{prop:cert}. Search for $n_1,u$ by rational linear
inequalities using the closed complement and discrepancies
at most $2u$. Take $\delta_0$ small enough that
$\|F_{q_N}(x)-F_q(x)\|_{\TV}\le u$ for all $x$.
By \eqref{eq:discrepancy} each such segment costs at
least $2u^2$ under either quota.

For any path, consider visits to the balls only at
\emph{interior} times. Keep the segment to the first
visit, omit the portion from that visit through the last
visit to the same ball, and continue from this last
visit. Repeat until the endpoint is reached. At most
$m_*+1$ segments remain, each of positive length without
interior visits. At each deletion
use the short connection within a ball described above.
If the two visits coincide no deletion is necessary. With endpoints fixed,
including when $x=y$, the action is at most the sum on
the retained segments plus $\eta/8$.

For the infimum defining $D_q$, consider paths of action
at most $M+1$. Every retained segment has bounded length
by counting disjoint blocks of $n_1$ steps among its
interior vertices. For example, each retained length is at
most $2+n_1(1+(M+1)/(2u^2))$, and at most $m_*$
connections of length at most $m_*$ are needed. Thus
we obtain a computable $n_0$ such that restricting \eqref{eq:quasi}
to lengths at most $n_0$ increases it by at most $\eta/8$.
This holds also for a return to the starting point because
we retained both the first and last steps, or the single
step for a path of length one.

\prstep{2}{A union bound over retained segments}
By \eqref{eq:innovation} the chance that a specified block
of $n_1$ steps stays outside all the balls, conditionally
on its initial history, is at most $\exp(-cN)$ for some
effective $c>0$ and all sufficiently large $N$. Choose
$\gamma\le1$ with $2(m_*+1)\gamma<\eta/4$. Iterating
the block bound and taking a union over at most $H_N$
starting dates shows that, except with probability
$\exp(-(M+1)N)$ or less, every segment without interior
visits has length at most a fixed computable $n_2$.
For example use enough consecutive interior blocks that
their number times $c$ exceeds $M+3$.

On the remaining paths ending at $y$ by $H_N$, enumerate
the times and grid trajectories of all retained segments.
There are at most
\[
        C(H_N+1)^{2(m_*+1)}(N+1)^{|\mathcal X|(n_2+1)(m_*+1)}
\]
choices, with computable $C$. Restrict to choices with
the required endpoints, joins and order. For each, the
probability is at most the product of the retained transition
probabilities by the Markov property. The time intervals
have disjoint sets of steps and we may drop any restrictions
in the gaps. By Step 1 the retained
action at $q$ is at least $D_q(x,y)-\eta/8$. At $q_N$
it is at least $D_q(x,y)-\eta/4$ by
\cref{lem:onestep} for small enough $\delta_0$, since
the total number of retained steps is bounded. Thus \eqref{eq:steplog}
gives the last bound of \eqref{eq:shortpath}. All size
thresholds here follow from the fixed constants and bounds
on $\log(N+1)/N$.

\prstep{3}{The fixed-length lower bound and computability}
For grid endpoints round the intermediate points of a
bounded minimizing path at $q$ to within $|\mathcal X|/N$.
The change in total action including the change to $q_N$
is at most
\[
     n_0\,\Omega\big(2|\mathcal X|/N+|q_N-q|\big)
\]
with the modulus in \cref{lem:onestep}. Using
\eqref{eq:steplog} on this single path gives the lower
bound in \eqref{eq:shortpath} for large $N$ and small
$\delta_0$.

For rational margins the minimum of \eqref{eq:tableentropy}
is computable by rational nets on the transportation
polytope. For example, subdivide convex combinations of
its rational vertices and use the entrywise modulus in
\cref{lem:onestep}. For bounded lengths minimize sums of
one-step costs on rational nets of the intermediate
simplexes, using $\Omega$ again. The resulting bounded
minima are computable with a joint modulus also for
changes of the budget and endpoints. Step 1 gives a
uniform computable approximation to $D_q$ by such
minima, proving the claimed joint continuity and
computability.

At the same quota, changing only the first or last
point in any path costs at most $\Omega$ of the change,
regardless of the length. Under mean motion every
starting point approaches an orbit, by \cref{prop:cert}.
Changing the end of a long mean path to a nearby site
therefore proves $\min_i D_q(x,E_i)=0$. Sites on an orbit
communicate at zero cost. Changing a terminal site to its
grid representative proves the first estimate in
\eqref{eq:anchored}.
\end{proof}

\section{A transient computation by priority cutoffs}\label{app:updates}

We give the finite list of updates promised in
\cref{sec:calendar} and prove that the budget determines
how often the two running sums are transmitted. We first
specify the feedback controlling an excursion, then the
arithmetic that supplies its input frequencies.

\subsection{The decision after a large activation}\label{sec:updates}

We describe what a single marker will do once $H_n=1$. There are
two possibilities after the marker rises. It can persist as a
costly period, or a signal from $\fir$ can return the population
to the fixed point. For each of two components the first sum
accumulates centered fluctuations every period during the
comparison. The budget selects which values are transmitted
to the second sum. We give the updates here and the binary
tape implementation in \cref{sec:machine}.

Throughout these appendices sans serif letters denote groups of gates. An
input from a group always means its average, with self-exclusion
as in \cref{sec:calendar}. We write the intended updates, that
is, the arguments in \eqref{eq:slots} without the common errors
and shifts bounded in \eqref{eq:nominalerror}. All inputs are
from the preceding period unless a delay is specified.

\subsubsection{Starting and stopping a period of activity}

In addition to the budget group $\inp$, the list uses an external
group $\extg$, a power variable $\ppp$, a conflict detector $\cnf$,
an alarm $\alm$, and the output $\fir$. The two groups
$\lat_+,\lat_-$ will retain the outcome of the comparison.
Use
\begin{equation}\label{eq:control}
\begin{aligned}
 \extg_n&=[12E_n-9],&
 \ppp'&=[8\ppp+2\extg-1],\\
 \cnf'&=[8\ppp+8\ppp^{\rm opp}-14],&
 \alm'&=[16\alm+16\lat_-+16\cnf-8],\\
 \fir'&=[8\alm-6],&
 \zgate'&=[8\lat_+-5].
\end{aligned}
\end{equation}
The only cross edges are the $\ppp^{\rm opp}$ terms with the
delays in \eqref{eq:lags}. Thus full power at both markers causes
both alarms to rise. A large $\lat_-$ also raises the alarm.
The variable $\zgate$ will switch off the comparison after a
positive decision.

For any group to be \emph{suppressed} we subtract $M_g\zgate$
inside its clip, choosing $M_g$ larger by at least 3 than the
sum of its positive coefficients. In particular its value is
strictly clipped to zero at $\zgate=1$. None of
\eqref{eq:control} is suppressed. Use two delays $\rdy,\rdy_*$
of power from the chain
\[
  \rdy_1'=[4\ppp-2],\qquad
  \rdy_{i+1}'=[4\rdy_i-2],\qquad
  \rdy=\rdy_4,\qquad \rdy_*=\rdy_{20}.
\]
They give a positive initial value to a decaying variable
$\weight$ and delay the comparison until the first readings
are available. For a large integer $R$ use
\begin{equation}\label{eq:clock}
 \weight'=[\weight/2+3\ppp-2\rdy-1],\qquad
 \clok'=[R\clok+(4R+10)(\ppp-1)+2\zgate].
\end{equation}
Suppress $\weight$ but not $\clok$. Once $\ppp=\rdy=1$ and
$\zgate=0$, $\weight$ halves at each step. In the noiseless
equations $\clok$ can stay zero. In the population it will
amplify random errors. The comparison will begin when $\clok$
overtakes $\weight$.

\subsubsection{How often to use each fluctuation}

We specify a sequence of outputs of an elementary machine and
state how they are presented to the two sums. Put
\begin{equation}\label{eq:rescale}
     \xi=2^{h_*}\vartheta,\qquad
     J=\tfrac12+\varepsilon\lambda 2^{-h_*}[3/5,4/5] .
\end{equation}
Here $h_*$ will be chosen \emph{after} the arm so that
$\lambda 2^{-h_*}<\delta/20$. The machine will work without
knowing $h_*$. It uses $\vartheta$ only at initialization, via
\begin{equation}\label{eq:reader}
                 \tape'=[\ppp/2-\inp+\ppp-1].
\end{equation}
This is the only direct use of $\inp$ in addition to the
compensation in \eqref{eq:slots}. In particular the total
coefficient from $\inp$ to $\tape$ in the physical list is $-2$.

A \emph{powered start} is the following ideal input to the
machine. Initially its working values are zero. At period $n_0$
power first reaches $0.4$, possibly at any value in $[0.4,1]$.
It is 1 thereafter. Before $n_0$ the start switch $\rdy_1$ has
been zero. We use the exact input \eqref{eq:tapex} and no
suppression. A bounded displacement of the period origin is
allowed. In part~(3) below we take $D_{\rm c}$ to be a
Lipschitz bound for the joint update of all computation gates,
including $\tape$ and the outputs, together with the start
chain and input delays.

\begin{lemma}\label{lem:program}
There is a finite list of rational clipped affine updates of form
\eqref{eq:gate}, including \eqref{eq:reader}, with two outputs
$\out_0,\out_1$ and a fixed integer $d\ge5$ having the following
properties.
\begin{claims}
\item From a powered start, put $\chi=2^{-1/d}$. Fix $h_*$ and
let $\xi$ range over a compact subset of
$[3/5,4/5]\setminus B_{\xi}$. For a horizon $n\to\infty$ set
\begin{equation}\label{eq:progfreq}
 p_n=h_{\lfloor\sqrt{\log_2 n}\rfloor}(e(\xi)),\qquad
             p_{1,n}=p_n,\quad p_{0,n}=1-p_n .
\end{equation}
Except on $o(n)$ periods $k\le n$, one output, of index
$i(k)\in\{0,1\}$, is at least $c_1\chi^k$ and the other is zero,
where $c_1>0$ is independent of $n$. On the remaining exceptional
dates give $i(k)$ any value. Then for $i=0,1$,
\begin{equation}\label{eq:freq}
 \max_{0\le j\le n}
 \left|\sum_{k=1}^j\big(\ind_{\{i(k)=i\}}-p_{i,n}\big)\right|=o(n).
\end{equation}
For a given $\xi$, one choice of the exceptional set and of
$i(k)$ works for every initial power in $[0.4,1]$ and every
offset in a prescribed bounded range. The estimates are uniform
on the compact set.
\item For every input in $[3/5,4/5]$ in the $\xi$ coordinate,
including $B_{\xi}$, and each $i=0,1$, at least
$c_2 n/\sqrt{\log_2 n}$ periods $k\in[n/2,3n/4]$ have
$\out_i\ge c_1\chi^k$ for all sufficiently large $n$. The
constants and dates work for all inputs and bounded starting
offsets.
\item All gates of the computation, including $\tape$ and the
outputs, are suppressed by $\zgate$. The power delays
$\rdy_i$ remain unsuppressed. With power fixed and suppression off,
their maximum-norm update has a finite Lipschitz bound $D_{\rm c}$
independent of $R$. The start chain and input delays can be
included in this bound.
\item On circular lists of updates with uniform errors tending
to zero, suppose power tends uniformly to one of $0,1/7,1$,
$\inp$ to a constant, and $\zgate$ to 0 or 1. Then the working
values converge uniformly to constants determined by these
inputs. Both outputs and all data returned around the computing
cycle tend to zero.
\end{claims}
\end{lemma}

In part (4) a circular list is repeated periodically and there
is no bound on its length. The reason decay matters is that
a long transient can be used to compute \eqref{eq:freq} even
though no record of the computation is retained in a recurrent
orbit. \Cref{sec:machine} proves the lemma by bounded simulation
of the first $s$ steps of each of the first $s$ programs, followed
by a long repetition of a binary word. The stage lengths grow as
$2^{s^2}$ times polynomial factors. Each return of the data
through $d$ layers halves their common scale.

\subsubsection{Accumulating and comparing signed differences}

For each $i=0,1$ use three pairs of groups
$\firstint_i^\pm,\tog_i^\pm,\lastint_i^\pm$. Denote their
differences of averages, positive copy group minus negative
copy group, by $u_i^*,g_i^*,t_i^*$, respectively. All six groups for each $i$ are suppressed
by $\zgate$. Each clip includes the power term $\ppp-1$,
as in the following updates.
\begin{equation}\label{eq:signed}
\begin{aligned}
 (\firstint_i^\pm)'&=[\weight/4\ \pm u_i^*/2+\ppp-1],\\
 (\tog_i^\pm)'&=[\out_i/4-\weight/8\ \pm u_i^*/2+\ppp-1],\\
 (\lastint_i^\pm)'&=[\weight/4\ \pm(t_i^*+g_i^*)/2+\ppp-1].
\end{aligned}
\end{equation}
At full power without suppression the first difference
has gain 1 whenever both signs are interior. The middle
pair $\tog_i^\pm$ transmits $g_{i,k+1}^*=u_{i,k}^*$
when both its preclips are interior. If $\out_{i,k}=0$ and
$|u_{i,k}^*|\le\weight_k/4$, both preclips are nonpositive
and $g_{i,k+1}^*=0$. In the interior the last pair adds the
transmitted value at $k+2$, giving
$t_{i,k+2}^*=t_{i,k+1}^*+g_{i,k+1}^*$.
At $\weight=0$ the gain of the first difference in the
noiseless equations is at most $1/2$, since only one sign can
be positive. This change in gain will be useful in determining
the recurrent set.

The readiness gate $\rdy_*=\rdy_{20}$ controls when the
comparison can begin. The signed difference $D^*=|t_1^*|-|t_0^*|$
determines which sign it favors. The two inputs are
\begin{equation}\label{eq:comparison}
           l_\pm=\min\{\clok-\weight,\ \pm D^*\}.
\end{equation}
They are signed linear combinations of gate outputs with three
periods of delay. For clarity, in layer one form $[\pm t_i^*]$
and in layer two add the two parts to form $a_i=|t_i^*|$.
Carry $\clok,\weight$ through both layers. In layer three carry
$a_0,a_1$ and form
\[
             b_\pm=[(\pm(a_1-a_0)-\clok+\weight)/2].
\]
Then $\pm(a_1-a_0)-2b_\pm=l_\pm$. Every layer has the power
term $\ppp-1$ and is suppressed by $\zgate$. The last linear
combination, denoted by $\widetilde l_\pm$ at the date of its
availability, is always between $-3$ and 1. At full power
without suppression it equals \eqref{eq:comparison} from three
periods earlier, up to a bounded multiple of the recent update
errors.

Choose an integer $r_*\ge8$ and fix the gains by
\begin{equation}\label{eq:gains}
         R=2^{r_*}>(2D_{\rm c}+2)^8+100,\qquad
         S=2^{2r_*(r_*+1)} .
\end{equation}
The second gain allows time for the winning sign to be
amplified before errors can obscure the decaying signals.
The two decision groups, or latches, use
\begin{equation}\label{eq:latches}
\begin{aligned}
   \lat_+'&=[S\lat_++\widetilde l_+ +10(\rdy_*-1)],\\
   \lat_-'&=[S\lat_-+\widetilde l_- +10(\rdy_*-1)-2S\zgate].
\end{aligned}
\end{equation}
Thus the latches stay at zero during initialization. When
$\clok-\weight$ is sufficiently positive, they receive opposite
inputs determined by the two accumulated magnitudes. A positive
decision eventually gives $\zgate=1$ and suppresses $\lat_-$.
A negative decision raises $\alm$ in \eqref{eq:control}.
In \cref{fig:test} the dashed arrows indicate when to
transmit and when to compare. The diagram omits delays
and feedback. The transmitted values come from fluctuations
of actual state counts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 signal/.style={draw=armblue,fill=armblue!4,rounded corners=2pt,
                minimum height=7mm,inner xsep=5pt,inner ysep=3pt},
 choice/.style={draw=armrust,fill=armrust!4,rounded corners=2pt,
                minimum height=7mm,inner sep=4pt},
 path/.style={->,line width=.75pt,armblue},
 setting/.style={->,line width=.75pt,dashed,armteal},
 sign/.style={->,line width=.75pt,armrust}]
\node[signal] (u) at (0,0) {$u_i^*$};
\node[signal] (g) at (1.85,0) {$g_i^*$};
\node[signal] (t) at (3.7,0) {$t_i^*$};
\node[signal] (d) at (6.1,0) {$|t_1^*|-|t_0^*|$};
\node[choice] (comp) at (8.4,0) {$l_\pm$};
\node[signal] (y) at (1.85,1.38) {$\vartheta\ \longmapsto\ (\out_0,\out_1)$};
\node[signal] (clock) at (8.4,1.38) {$\clok-\weight$};
\node[choice] (plus) at (10.15,.73) {$\lat_+$};
\node[choice] (minus) at (10.15,-.73) {$\lat_-$};
\node[choice] (lock) at (12.38,.73) {$\zgate$};
\node[choice] (alarm) at (12.38,-.73) {$\alm\ \to\ \fir$};
\draw[path] (u) -- (g);
\draw[path] (g) -- (t);
\draw[path] (t) -- (d);
\draw[setting] (y) -- (g);
\draw[setting] (clock) -- (comp);
\draw[path] (d) -- (comp);
\draw[sign] (comp) -- (plus);
\draw[sign] (comp) -- (minus);
\draw[sign] (plus) -- (lock);
\draw[sign] (minus) -- (alarm);
\node[anchor=north] at (1.85,-.49) {$i=0,1$};
\end{tikzpicture}
\caption{Comparison at full power in
\eqref{eq:signed}--\eqref{eq:latches} (schematic).}
\label{fig:test}
\end{figure}

For a group with self coefficient $a\ne0$ use $k$ copies with
$k\ge101$ and $k-1>4|a|$. Every sender must meet the $1/4$
bound of \cref{sec:calendar}. The output $\fir$ has one copy.
Writing $|\inp|$ and $|\tape|$ for the respective copy counts,
choose $|\inp|$ last, with $|\inp|>2|\tape|$ and, for each
$\inp$ interval $i$,
\begin{equation}\label{eq:isize}
       \sum_{k=1}^p 2|\psi'_{k,i}|/0.99<1/2 .
\end{equation}
This is possible before fixing any slots. Each ordinary
coefficient from that group is divided by the group size, there
are no edges within $\inp$, and balancing at reserved lags adds
at most the original sum of absolute values.

For individual preclip errors below $10^{-3}$ the following
implications hold from group averages to every indicated copy.
\[
 \begin{aligned}
 \ppp\ge0.4 &\ \Longrightarrow\ \ppp'=1,&
 \lat_+>0.05 &\ \Longrightarrow\ \lat_+'=1,\\
 \alm>0.6 &\ \Longrightarrow\ \alm'=\fir''=1,&
 \lat_->0.05,\ \zgate=0 &\ \Longrightarrow\ \lat_-'=1,\\
 \alm\le0.6 &\ \Longrightarrow\ \fir'=0.
 \end{aligned}
\]
Here a double prime means two updates. These clips are strict
by \eqref{eq:control} and \eqref{eq:latches}, even after
excluding one copy from a self input. For example at either latch
threshold the remaining average is at least $0.04$, and $0.04S-13>1$.
These statements concern the nominal clips. The finite system
will use the actual widths for the signed sums.

\subsection{A finite list of updates for the required frequencies}
\label{sec:machine}

We prove \cref{lem:program}. The machine has a fixed finite
description. Its input is the real number
$\vartheta=\beta/\lambda$ in \eqref{eq:tapex}. It runs
increasing finite simulations and uses their outputs to
select a binary word. A separate scale variable will tend to
zero even while the number of simulated steps increases.

\subsubsection{Selecting a word without branching on a real input}

We specify a deterministic tape procedure augmented by finitely
many real registers in $[0,1]$. At one elementary step the tape
control can request a fixed clipped affine computation on the
real registers. Only the tape control and digital tape symbols
can affect the next instruction, including how many times any
loop is executed. Thus a fractional result of a real comparison
cannot affect the running time.

At stage $s=1,2,\ldots$ the procedure uses the first $s$
programs of \cref{sec:transfer}. Deleting the leading one
from the binary notation of $e$ gives description $e$. We
can fix a finite alphabet, an end marker on the input and
a fixed number of tapes for these programs. Each description
is a list of deterministic instructions indexed by state and
scanned symbols, giving writes, moves, next state and optional
output bit. Encode finite tuples and lists by the length
convention of \cref{sec:transfer} with a leading list length.
In particular conversion between a table and its index is
effective.

First compute $h_s(e)$ for $1\le e\le s$ by simulating $s$
steps of each program and applying \cref{con:queue} at each
step. This takes polynomial time in $s$ on ordinary tapes.
One can scan the transition table at every step and keep a
tape segment of length $O(s+\log(s+1))$ per simulated tape.
Between two target completions in the queue service, the
denominator of the running value divides the denominator of
the last attained target times $s!$, using denominator one
at initialization. All target descriptions read so far have
length at most $s$. This bounds the bit lengths by
$O(s\log(s+1))$, and the rational operations by polynomial
time using elementary integer arithmetic.

Use dyadics $b_{e,s}$ within $2^{-s-2}$ of the endpoints $b_e$
in \eqref{eq:coding}. These can be found by bisection and
squaring for $2^{-1/2}$ followed by dyadic subtraction.
In the real registers, using $\vartheta$ preserved from
initialization, form
\begin{equation}\label{eq:decode}
 \begin{split}
   x_j&=[2^j\vartheta]\qquad(0\le j\le s),\\
   B_{s,e}&=\max_{0\le j\le s}
       \min\big\{[2^s(x_j-b_{e-1,s})],\
                     [2^s(b_{e,s}-x_j)]\big\}
                     \qquad(1\le e\le s).
 \end{split}
\end{equation}
Take a running maximum, reusing a fixed number of registers.
A dyadic can be formed by successive averages with its bits
in reverse order. For either test clip the difference first
and double with clipping $s$ times. A minimum is
$[x-[x-y]]$ and a maximum is $[y+[x-y]]$. Thus all coefficients
belong to a fixed finite list. For $j<h_*$ one has $x_j\le
0.4$, and for $j>h_*$ one has $x_j=1$. For $j=h_*$,
$x_j=\xi\in[3/5,4/5]$. On a compact subset disjoint from
$B_{\xi}$ the distances to all endpoints have a common positive
lower bound and the codes in \eqref{eq:coding} are bounded.
Consequently for all large $s$ uniformly there,
$B_{s,e}=\ind_{\{e=e(\xi)\}}$ for $1\le e\le s$.

For a binary sequence $(a_j)$ padded by zeros represent its
stack as $x=\sum_{j\ge1}3a_j4^{-j}$. Read the first bit as
$[2x-1/2]$, pop it by $[4x-3a_1]$, and push $a$ by
$[(3a+x)/4]$. These identities follow from the disjoint intervals
$[0,1/4]$ and $[3/4,1]$ for the two possible leading digits.
The use of separated radix-four digits for saturated linear
simulation goes back to Siegelmann and Sontag
\cite[Theorem~2 and Sections~3.1--3.3]{SS}. We use digits
0 and 3 for a tape with a zero tail.

For each $e$ let $v_{s,e}$ be the stack for the word of
length $s$ consisting of $\lfloor s h_s(e)\rfloor$ ones and
then zeros. Push in reverse order. Retain the single register
\[
                  v_s=\max_{1\le e\le s}\min(v_{s,e},B_{s,e}).
\]
This can be done as each $B_{s,e}$ is calculated. Uniformly
on each compact subset of $[3/5,4/5]\setminus B_{\xi}$, for
all sufficiently large $s$ the selected stack represents
the required word exactly, with the all-zero word for code 0. All auxiliary real registers
used in selection are overwritten at the next stage. The
whole preparation uses polynomially many elementary steps
at stage $s$ and has duration independent of $\vartheta$.

\subsubsection{Timing of the binary output}

Following preparation, repeat a sequence of $s+2$ bits
$2^{s^2}$ times. Begin every repetition with two fixed bits
1 and 0, so that even an ambiguous decoding gives each
output some periods of use. For the remaining $s$ bits copy
$v_s$ to a working register and take $s$ consecutive top
bits by the operations just given. Hold each of the $s+2$
bits for $2s^2+O(1)$ steps with identical timing, using a
tape head that traverses a marked string of length $s^2$
and returns. The number of bits processed can
be counted by a second head traversing $s$ marks. A binary
counter of $s^2$ bits initially zero, advanced until overflow,
gives the number of repetitions. Its increment and return,
resetting the head on the $s$ marks and copying the register
cost $O(s^2)$ further steps per repetition. Each instruction
takes a fixed number of elementary steps, or can be regarded
as a single transition of a multitape control with a fixed
finite set of register operations. In the latter convention
the two traversals use $2s^2$ moves. During a hold present
the bit and its complement. At other steps set the outputs
to zero. Even in stages where the bit could be fractional,
its only uses are in the real register operations and the
output. No count of steps depends on the selected word.

Write $s(j)$ for the stage of elementary step $j$. Since the
length of stage $s$ is $\Theta(2^{s^2}s^3)$,
\begin{equation}\label{eq:stepstage}
                   s(j)=\lfloor\sqrt{\log_2 j}\rfloor+O(1).
\end{equation}
For any large $j$, the steps up to $j$ before the last two
stages, meaning those numbered less than $s(j)-1$ in stage
order, number $o(j)$. In the remaining stages each complete
repetition has frequency of ones within $O(1/s)$ of $h_s(e)$
for its own stage $s$ and $e=e(\xi)$, counting the two fixed
bits and overhead as exceptions. The non-hold fraction is $O(1/s)$ and the
fraction of dates within any fixed distance of a change of
hold is also $o(1)$. The two preparations and any bounded
number of incomplete repetitions take polynomially many steps
in $s(j)$, hence $o(j)$. By \eqref{eq:speed}, both relevant
values of $h_s(e)$ differ by $o(1)$ from
$h_{\lfloor\sqrt{\log_2 j}\rfloor}(e)$. These estimates apply
to counts through every earlier cutoff $j'\le j$ with error
$o(j)$, since in each relevant stage at most one further
repetition is cut short. They remain valid under a fixed
bounded shift and a fixed integer time dilation, by
\eqref{eq:stepstage} and \eqref{eq:speed}.

\subsubsection{Clipped affine simulation with decay}

We give the implementation details needed to control the real
machine on long transients and on circular lists. Each tape
is encoded by two stacks, one to the left of its head and
one starting at the head to the right. A finite alphabet
uses a fixed number of parallel bit tracks with blank coded
by zeros. To move right, pop the current symbol and push the
written symbol on the left stack. To move left, replace the
current symbol by the written one and push the popped left
symbol on the right. For a stationary head just replace the
current symbol. With indicators of the finitely many control
states and read bits, each branch is a Boolean conjunction,
implemented on $k$ literals by clipping their sum minus $k-1$.
Complements use $[1-x]$. For an indicator $a$, the expression
$[x+a-1]$ passes a unit register $x$ exactly on its branch.
Summing the selected outputs gives the next configuration.
This also implements the finite register instructions and
conditional overwriting. Hence one elementary step uses a
finite number of layers of clipped rational affine operations.
The simulating tape control is a fixed procedure for all
$s,e,h_*$.

We carry a scale $v$ and store each represented value $x$
as $vx$. In an affine expression replace every constant by
that constant times $v$, writing $\varphi$ for the resulting
linear combination of scaled inputs. For each unit clip in
the simulation use two layers,
\begin{equation}\label{eq:scaleclip}
           \cl{M\big(\cl{\varphi/M}
                      -\cl{(\varphi-v)/M}\big)} ,
\end{equation}
with an integer $M$ larger than the absolute coefficient
sum plus 2. At full power this gives $[\varphi]_v$ exactly.
For every physical gate with zero intended constant term,
including ordinary delays, add $\ppp-1$ to its preclip as
in \eqref{eq:signed}. This gives the bias required by
\eqref{eq:gate}. Suppress the working gates by $\zgate$.
Carry the scale through the layers with identity delays.
A separate weight $p'$ for output selection has the same
delays. In the final return to the first layer halve all
configuration registers, scale and weight. Pad with identities
as needed to give a common circuit length $d\ge5$ between
successive configurations. All identity wires and the
output selection below are distinct from the feedback
registers except at the specified connections.

At full power, if a represented configuration starts with
scale 1, it presents the exact simulated step $j$ at scale
$2^{-j}$ after $j$ circuits. Another property holds even
with arbitrary initial data. With the same power term at
the two inner gates of \eqref{eq:scaleclip} their difference
is between 0 and $v/M$ by monotonicity and the unit Lipschitz
bound of the clip. Give them identical suppression coefficients
if used. The outer gate has nonpositive extra terms and thus
has value at most $v$. This will exclude spurious persistent
data in circular lists.

\subsubsection{Initialization at partial power and output selection}

A partial first power must yield a full, correctly initialized
copy of the simulation. Use $D_n=\rdy_{1,n}$ and let
$a=[4\ppp_{n_0}-2]$ for the average power at the first
powered period. The ideal switch is zero through $n_0$,
equals $a$ at $n_0+1$ and is 1 from $n_0+2$ on. A one-step
identity delay of $D$ followed by a clipped difference gives
the sequence $[D_{n-1}-D_{n-2}]$ at period $n$. The first
possibly nonzero input to the delay already uses full power.
The only possible pulses in the difference are $a,1-a$ at
two successive periods. Form $w$ as the clipped sum of three
successive differences and $p'$ as their middle value, with
matched delays. There are at most four consecutive nonzero
inputs. At the two middle periods $w=1$ and the two weights
are $a,1-a$. At the outer periods the weight is zero.

At coincident offsets add to the halved returns the initial
scale $w$, the initial control indicator times $w$, the
weight $p'$ and the input register
\begin{equation}\label{eq:load}
                  \min(w,\tape)=[w-[w-\tape]].
\end{equation}
All initial tapes are blank and other registers have zero
injection. In \eqref{eq:load} the only use of $\tape$ is
as a subtracted input in the inner gate. Delay $w$ and the
other injections equally to match the two layers. The input
$\tape$ has its exact value $\vartheta$ by $n_0+2$ and
the first use with a possible nonzero $w$ is later. The
identity wires carrying $w$ do not require a delay on
$\tape$. Since $d\ge5$, the injections occupy distinct
residues of the circuit, and none meets an earlier returning
value. Both middle copies start at the same exact input and
at least one has weight at least $1/2$. The two outer copies
have weight zero throughout. At powers below $0.4$ before
$n_0$, the switch and the input reader have a strict margin
at zero. All working gates started from zero remain zero,
since any constant term in the tape operations is multiplied
by a zero scale.

At the configuration layer use each scaled output $z$
of the simulated machine to form
\[
                         [z-[z-2p']]=\min(z,2p').
\]
For each output take the maximum of the last $2d$ such
values with a common fixed delay, using the clipped maximum
already described. These are $\out_0,\out_1$. An outer
copy contributes zero. Each sufficiently late window includes
a middle copy of original weight at least $1/2$. All represented
step numbers in the window are within a fixed distance of
$\lfloor k/d\rfloor$ at period $k$, uniformly over the
starting power and bounded shifts of the origin.

\begin{proof}[Completion of the proof of \cref{lem:program}]
\partproof{1} Exclude the periods whose possible step numbers
meet preparation, overhead, or a change of hold, together with
the bounded initial stages needed for decoding on the compact
set. By the timing estimates their number through $n$ is
$o(n)$. Elsewhere every represented bit in the window agrees.
The designated output is at least $2^{-\lfloor k/d\rfloor-O(1)}$
and the other is zero. Taking the designated index from the
common deterministic step sequence gives \eqref{eq:freq}
by the prefix estimates after \eqref{eq:stepstage}. This
works simultaneously for the stated starting offsets.

\partproof{2} In the elementary steps represented between
periods $n/2$ and $3n/4$ all stage indices are
$\sqrt{\log_2 n}+O(1)$ by \eqref{eq:stepstage}. There
are only a bounded number of such stages, so removing
preparations, incomplete repetitions at the ends and
fixed margins still leaves a positive fraction of $n$
periods in complete repetitions. In each such repetition
the hold of either fixed bit, even after removing a fixed
number of dates from both ends, takes at least a constant
times $1/\sqrt{\log_2 n}$ of its duration. During the
interior of this hold the output selection from a middle
copy gives the same lower bound as in part (1), independently
of any real comparisons. The removed margins can cover all
the starting offsets.

\partproof{3} Use the specified suppression on all working
gates. A maximum of the absolute row sums of the finite list,
increased to at least 2, is a Lipschitz bound. Replacing an
input by an average, including one excluding the receiver, does not
increase this bound in the maximum norm on all the copies.
The rows of the machine and its start delays have no input
from the clock or latches. Thus the bound can be fixed before
the gains $R,S$ and all copy counts.

\partproof{4} At any of the limiting powers the switch becomes
constant. The difference pulses and thus all injections are
uniformly $o(1)$ on the circular lists. This includes
\eqref{eq:load} since the outer reading is at most the
incoming $w$ up to vanishing errors. When $\zgate$ tends to
1, suppression gives the assertion directly. Otherwise the
suprema of scale and weight at the configuration layer are
bounded by half themselves plus $o(1)$, by the finite delays
and nonpositive power terms. Hence both tend to zero. The
caps in \eqref{eq:scaleclip} then bound all returned data by
$o(1)$, also for possibly unequal copies with vanishing
errors. The inner gates see the same group averages and the
same offsets up to $o(1)$. All intermediate values now follow
by their finite feedforward equations. The input reader may
have a constant nonzero limit, but its only child in
\eqref{eq:load} tends to zero. Thus the limiting values are
determined and both outputs vanish.
\end{proof}

\section{Deterministic orbits and access to their neighborhoods}
\label{app:orbits}

We verify the orbit assertions of \cref{thm:transfer}.
They require control of histories from arbitrary starts.
We first bound the residues on which large activations can
occur. This bound will also apply to the perturbations used
to estimate passage times.

\subsection{Exclusion of competing residues and recovery by reordering}
\label{sec:localization}

The calculation in \cref{sec:calendar} assumed that
only two opposite markers could be active. To justify
that restriction we first take a limit in which the
activation at each residue cannot exceed a moving
average of its own earlier values.

\subsubsection{A bound on every recent history}

Work with \eqref{eq:delay} including an error $e_t$ and write
\begin{equation}\label{eq:capacity}
            v_t=[-y_t]_{\min(1,c_t)},\qquad |c_t-c|\le 2\kappa.
\end{equation}
For Whittle's policy $c=1$ and $c_t=CM_t/\varepsilon$.
Full activation means $u_t=c_t$ in \eqref{eq:reading}.
The value $v_t=[u_t]$ alone cannot certify this when $c_t>1$.
We also use $c=1/5$ for the alternative priority. Call a stretch
\emph{regular} when \eqref{eq:capacity} holds, $|e_t|\le2\kappa$,
and any cumulative $\Dblk$ width errors at that date in units of
$\varepsilon$ are at most $2\kappa$. In the deterministic case
the errors may all be zero. A conclusion \emph{after a fixed
margin} discards a bounded number of initial dates from a stretch.
The bound is independent of $N$, the history and
$\beta$ in \eqref{eq:budget}. We may increase it by any fixed
amount when applying several conclusions in sequence.

Let $R_0=40(p+2)$ and $\tau_0=10^{-5}$. First we give a
description to precision $\tau_0$, allowing small activations
outside a pair. The parameters will be decreased in the order
$\lambda,\kappa,\delta$.

\begin{lemma}\label{lem:window}
For all sufficiently small positive parameters, on every window
of $R_0$ dates in a regular stretch after a fixed margin, $v,y$
are within $\tau_0$ in maximum norm of the following $L$-periodic
pattern. Two opposite residues have constant levels $c_1,c_2$
in $[0,c]$ and all other levels of $v$ are zero. The readings
$y$ at the two markers are $-c_1,-c_2$, those at their slots
$r_j$ are $d_j g_1(c_1),d_j g_1(c_2)$ respectively, and those
at the blanks are $4(c_1+c_2)$.
\end{lemma}

\begin{proof}
Let $\lambda,\kappa,\delta$ tend to zero. In the limiting
equations the $\Dblk$ effects vanish by
\eqref{eq:smallmessages}. Each residue's next $v$ is at most the
arithmetic mean of its $m$ previous samples, since the other
residues only decrease activation. Consider a solution on all
dates up to and including a given date. For a residue, let $v^n$
be the vector of its last $m$ samples, newest first. If $P$ is
the companion matrix with first row $1/m$ in all entries and
ones on the subdiagonal, then
\[
            v^{n+1}=Pv^n-e_1 d_n,\qquad d_n\ge0 ,
\]
where $e_1$ is the first coordinate vector. A positive invariant
row of $P$ applied to $v^n$ is nonincreasing. It has a backward
limit and $d_n\to0$ as $n\to-\infty$. The coordinates converge
backward to the same value. Indeed every translated limiting
history there follows exact averaging, and a positive power of
$P$ contracts the range of the coordinates by a fixed factor
less than one. Iterating from the arbitrarily distant past gives
range zero.

A positive occurrence requires a positive backward limit.
Between any two residues distinct modulo $b$, at least one
direction in \eqref{eq:phitable} has strictly positive inhibition
at every positive value, even in the limit. In particular the
reverse of $b+r_j$ is $b-r_j$ modulo $L$, which is strongly
inhibitory. Two positive backward limits in such residues would
therefore contradict equality in the limiting average on at
least one of them. Only an opposite pair can occur. On that
pair the capped arithmetic average is the average itself.
The contraction just used gives constancy through the last date.
Substitution gives exactly the stated $y$ values.

If the window assertion failed, we could take parameters tending
to zero and violating windows with preceding lengths tending to
infinity. All $v$ values are bounded and the scalar equation
bounds $y$ uniformly for the fixed list. Translating each window
to end at zero and taking a diagonal subsequence gives a limiting
history of the kind just analyzed, a contradiction.
\end{proof}

The margin and a sufficient smallness bound can be found
effectively. Use the limiting equations in the proof of
\cref{lem:window} with errors of at most $1/h$ in $y$ and the
clipped $v$ and with $h$ extra dates before the window. Start
with arbitrary preceding $v$ in $[0,1]$. For each integer $h$
the assertion that every such history is within $\tau_0$ of
one of the stated patterns is a sentence of rational linear
arithmetic. One can split into the finitely many affine branches
and eliminate variables by projection, also allowing strict
inequalities. The same compactness proof gives success for all
large $h$. The errors due to nonzero parameters in the limiting
equations are bounded by
$4\delta+(C_*+13n_*)\lambda+4\kappa$ using
\eqref{eq:phitable}, \eqref{eq:smallmessages} and clipping.
Use a successful $h$ for both caps and decrease the parameters
to meet this bound.

\subsubsection{Exact silence and the sign of a message}

A passive action in a responsive $\Dblk$ interval can occur
only where $y$ reaches the first such interval up to the width
error. This is above $8.1$ for small parameters. By
\cref{lem:window}, any such source in a window must be at a
slot of its indicated pair with the corresponding marker level
greater than $0.14$. Indeed the blanks have limiting value at
most 8, and $8.75g_1(0.14)<6.2$. The same assertion applies to
any nonzero nominal $z_j(y)$. A date with $v_t\ge0.001$ is a
marker of that pair. By \eqref{eq:lags} the only possible
$\Dblk$ effect into this date is from its own $\fir$ and has
nonnegative sign in $y$. In particular
\begin{equation}\label{eq:back}
          v_t\le\max_{1\le i\le m}v_{t-iL}+2\delta+2\kappa
                  \qquad(v_t\ge0.001).
\end{equation}
We need the sign conclusion also at dates of much smaller activity.

\begin{lemma}\label{lem:silence}
Choose $\lambda$ sufficiently small, then $\kappa$ sufficiently
small depending on $\lambda$, then $\delta$ sufficiently small
depending on both. In a regular stretch after a fixed margin the
following statements hold.
\begin{claims}
\item If the last $2p+2$ dates contain a value $v\ge0.02$,
every activation outside its opposite pair is exactly zero
over these dates.
\item At any date with $v_t>0$, every effect of a passive
$\Dblk$ action that can change the prefix count at that date
has nonnegative sign, and can only be the aligned $\fir$
effect. In particular, at all dates,
\begin{equation}\label{eq:upper}
        v_t\le\cl{-A+\alpha\sum_{i=1}^m v_{t-iL}+|e_t|}.
\end{equation}
The sign statement holds for nominal effects and for individual
bit changes under the coupling of \cref{con:words}.
\end{claims}
\end{lemma}

\begin{proof}
\partproof{1} First suppose a particular marker has $v\ge0.01$
at every one of its samples in a sufficiently long stretch.
On interior windows containing these samples the approximating
pair is fixed. Consider a date outside the pair with the needed
memory inside the stretch. At a strongly inhibited residue
relative to this marker the total contribution to $y$ from it
is at least $4(0.009)$ by \eqref{eq:phitable}. Choose
$C_*\lambda<0.005$. On a weakly inhibited slot the contribution
is at least $0.009\eta$. If the other marker has approximating
level at least $0.01$, its strong contribution again suffices.
Otherwise no responsive source is possible from its slots.
From slots of the first marker the only possible effects into
this weak slot are the positive cross edges to $\cnf$.
This last sign is where the distinction between ordinary and
cross lags is needed.

Take $2\delta+2\kappa<0.001\eta$. In either case
\[
       v_t\le\left(\max_{1\le i\le m}v_{t-iL}-0.005\eta\right)_+
\]
on each residue outside the pair. Its running maximum decreases
to zero within $m(\lceil1000/\eta\rceil+1)$ samples. Thus it
suffices to have the specified marker present for
\[
          H_* = 10R_0+mL(\lceil1000/\eta\rceil+10)
\]
dates to ensure silence in the final $2p+2$ dates.

We now obtain this preceding stretch from one large value.
By \cref{lem:window}, the latest sample of its residue up to
the end of the window exceeds $0.019$. Starting there, follow a
maximizing parent in \eqref{eq:back} backwards until at least
$H_*+2R_0$ dates have been covered. Require
\begin{equation}\label{eq:backsizes}
        (H_*+5R_0)(2\delta+2\kappa)<0.001 .
\end{equation}
Every parent exceeds $0.018$. Gaps are at most $mL$, so
\cref{lem:window} gives values above $0.01$ at all intervening
samples of the same residue. The initial margin can include
this whole preceding history. This proves the required silence.

\partproof{2} If there is any possibly responsive source in
the preceding $p$ dates, the window description implies a
marker value above $0.13$ in the last $2p+2$ dates. By part (1)
a positive $v_t$ must be on that pair. The slot property then
allows only the aligned $\fir$ effect. Its slope in
\eqref{eq:psitable} is nonnegative and by the coupling
each changed bit can only increase the prefix count. With no responsive
source the assertion is immediate. All $\Cblk$ contributions
outside the selected residue are nonnegative in $y$. This
proves \eqref{eq:upper} at positive values, and at zero it
holds automatically.
\end{proof}

\subsubsection{Ascent, clearance and the first crossing}\label{sec:ascent}

We collect the consequences for smaller errors. Call a time
interval \emph{ordinary} for a marker if at its sample dates
$|e_t|\le\delta/40$ and $|c_t-1|\le\delta/100$, in addition
to regularity. We use the word for small errors at \emph{all}
residues when no marker is indicated. Write
$M=\max_{1\le j\le m}v_{t-jL}$ and
$m'=\min_{1\le j\le m}v_{t-jL}$. For
$|\beta|\le\delta/20$ the bounds
\begin{align}
   (1+2\delta)M-A+\delta/40&\le M-\delta/10
                              &&(M\le0.4),\label{eq:driftdown}\\
   (1+2\delta)m'-A-\delta/40&\ge m'+\delta/10
                              &&(m'\ge0.62)                 \label{eq:driftup}
\end{align}
follow by substitution. The slightly extended range of $\beta$
will also be used for a reflected one-residue process.

If the latest value is at most $0.36$, the recent maximum is
below $0.4$ by \cref{lem:window}. Under \eqref{eq:upper} and
ordinary errors, \eqref{eq:driftdown} gives $m$ successive
zero counts within a bounded number of samples and then keeps
them zero. For an isolated marker governed by
\eqref{eq:marker} without a firing effect, a latest value at
least $0.64$ gives recent minimum above $0.62$. Under ordinary
errors the minimum increases by at least $\delta/10$ every
$m$ samples up to $1-\delta/100$. Once $m'\ge1-\delta/100$,
the preclip satisfies
$-y_t\ge m'+\delta/10\ge1-\delta/100+\delta/10>1+\delta/100\ge c_t$
by \eqref{eq:driftup}. Hence $u_t=c_t$ and
$v_t\ge1-\delta/100$. This gives a full string in another $m$
samples and retains it. If $\alm$
reaches 1 while the marker stays above $0.35$,
its preceding $2m$ samples give $H_n=1$, by
\cref{lem:window}. Hence $\alm$ stays 1 and $\fir$ reaches 1.
For sufficiently small $\delta/\lambda$ the upper bound in
\eqref{eq:marker} becomes
\begin{equation}\label{eq:clear}
                    v_t\le [M-\lambda/8]
\end{equation}
under ordinary errors. Within bounded time the marker falls
to $0.35$ or below. Equation \eqref{eq:driftdown} completes
clearance irrespective of any subsequent loss of power.

In the population an upward crossing means that the activated
count in $\Cblk$ is at least $0.65$ of its actual positive
capacity. For a downward crossing use at most $0.35$ of that
capacity, also required positive. We fix $\kappa$ so small that
a first upward crossing from below has all recent values between
$0.63$ and $0.67$, using \cref{lem:window} also at the preceding
sample. These bounds persist for at least $p+3$ further raw
dates on regularity. Analogous bounds about $0.35$ hold on the
first descent. We may and do impose \eqref{eq:nominalerror} with
$\kappa_0=2\kappa$, and $2\kappa<\lambda/10^4$. Thus a strictly
negative nominal preclip below $-0.01$ means no action change
in the associated responsive interval even with actual width
errors.

\paragraph{Ascent from silence.}\label{par:quiet}
We rule out a premature $\fir$ term in the comparison with
the isolated marker. Begin with a regular
history with no $\Cblk$ activation and all responsive intervals
unused for more than the fixed margins. Before the first upward
crossing on any residue, no aligned gate other than $\inp$ can
become positive. Indeed at a possible responsive slot the
associated marker is above $0.13$ in the window description,
so part (1) of \cref{lem:silence} applies over the required
memory. In \eqref{eq:slots} the shift $-d_j(1-H_n)$ is
nonpositive and the compensation from $\inp$ is nonpositive.
Even without this compensation, the negative bias has magnitude
at least $1/2$ before the small errors. At $\extg$ we use
$12g_2(0.70)=7.5<9-1/2$. All ordinary inputs apart from
$\inp$ are zero at a first attempted activation. To justify
the last assertion when the visible pair changes with time,
an incoming effect at such a slot must have come from the
intended slot of the same pair by \eqref{eq:lags}. The
preceding window of that source still contains the same marker
above $0.13$ since the lag is at most $p$. Thus a nonzero
ordinary predecessor would be an earlier aligned activation.
This argument gives strict negative margins and applies also
to actual uses of the intervals. A signal sent from an
unintended slot can affect only a blank.

\paragraph{Ascent opposite a persistent marker.}\label{par:opposite}
Start with one persistent marker with full $\ppp,\lat_+,\zgate$ and zero $\lat_-,\cnf,\alm,\fir$.
As long as this marker stays above the downward threshold and
its opposite has not crossed upward, the same proof applies
to the opposite. Its $\cnf$ can receive an input of 8 from
the old power but has bias 14 and no power of its own. On the
old side the strict margins in \eqref{eq:control} and
\eqref{eq:latches} persist, since the opposite power is zero.
Thus both $\fir$ terms are exactly absent until the first
crossing. The argument also covers the $p+3$ dates just
after an upward crossing on the rising side, while its
values are below $0.70$.

\subsubsection{One adjacent interchange}

We can now identify a feasible alternative without analyzing any
rare events. In \eqref{eq:blocks} interchange $C_2$ and the
first low state $\ell$ of \cref{con:words}. The order within
$\Cblk$ remains unchanged. The amount activated in this block is
still a prefix and the passive amount of $\Dblk$ is still
determined by $y$. Thus \eqref{eq:delay} holds on a mean
trajectory with $v$ the actual activated $\Cblk$ mass divided
by $\varepsilon$, although \eqref{eq:reading} for $u$ now
requires modification.

\begin{proposition}\label{prop:swap}
For the parameters chosen in \cref{lem:silence}, the modified
order reaches $\pi$ from every mean state in a common finite
time. It satisfies \eqref{eq:adjacent} uniformly in
\eqref{eq:budget}.
\end{proposition}

\begin{proof}
After the initial memory has expired,
\eqref{eq:neg}, \eqref{eq:phitable} and
\eqref{eq:smallmessages} give
\[
              y_t\ge A-(1+2\delta)-C_*\lambda>-1.1 .
\]
State $\ell$ has mass at least $2\varepsilon$. Thus $C_2$
cannot be reached by the cutoff and $v_t=[-y_t]_{1/5}$.
Apply \cref{lem:silence} with this cap. Each residue clears by
\eqref{eq:upper} and \eqref{eq:driftdown} in a common finite
time, since $M\le1/5$. After $p$ more dates,
$|y_t-A|\le C_*\lambda$, so no responsive $\Dblk$ action can
be used. From then on all controllers use reference transitions,
and $Q^{p+1}$ takes the state to $\pi$.

By \eqref{eq:innovation} and uniform Lipschitz continuity
the probability of missing a fixed neighborhood of $\pi$
after this many steps is exponentially small.
The modified order has zero slack near $\pi$ by the strict split.
Apply the bound over the final common number of steps before
each date. Bounded slack gives the upper bound in
\eqref{eq:adjacent}.

Conversely fix any high state with positive index. At each date
after the first the conditional probability that all arms are
there is at least $p_{\min}^N$, where $p_{\min}$ is the least
transition probability of one arm. On this event a fraction
$1-q$ must be passive with positive slack. Summing
\eqref{eq:bellman} for any policy and using bounded bias
gives the exponential lower bound in \eqref{eq:adjacent}.
\end{proof}

\subsection{The recurrent set and access to two attracting orbits}
\label{sec:recurrence}

The interchange in \cref{prop:swap} removes all persistent
activations of $\Cblk$. We now return to the original priority.
We first identify two attracting orbits and fix their rewards.
We then show that the remaining recurrent points form a finite
list and that small displacements suffice to leave them. This
will give a uniform estimate on the time needed to reach the
union of two neighborhoods, even after an unsuccessful comparison.

\subsubsection{The costly period}

Besides the fixed point $\pi$ of \cref{prop:price}, consider a
single full marker with all other residues inactive in $\Cblk$.
At its own slots prescribe the readings
\begin{equation}\label{eq:locked}
 \begin{gathered}
   \inp=1/2-\beta/\lambda,\qquad
   \extg=\ppp=\rdy_i=\clok=\lat_+=\zgate=1,\\
   \lat_-=\cnf=\alm=\fir=0,\qquad
   \text{all suppressed gates zero}.
 \end{gathered}
\end{equation}
Here and below a prescribed group value applies to every copy.
The marker reading is $-1-\delta-\beta$ by \eqref{eq:marker}.
The readings at its own slots are given by
\eqref{eq:input}--\eqref{eq:slots}, using the arguments
\emph{before} clipping to recover $y$. All the indicated clips
are strict except for the interior cuts in $\inp$. Each own
slot is in the neighborhood of its $\delta+d_j$ specified after
\eqref{eq:smallmessages}. Thus we know the amounts passive even
on the intervals assigned to other gates.

The opposite marker has reading $A$. Its slots have baseline
$A+\eta$ with only nonnegative cross inputs. The blanks have
baseline $4+A$ and possible shifts of at most $C_*\lambda$.
All these readings are in $(0,7)$. Hence only the stated slots
can have responsive $\Dblk$ actions. This verifies the entire
scalar recursion, including possible messages to blanks.
For the resulting controller actions use \eqref{eq:lift} without
errors to obtain the state at each date. The vectors are
probability vectors. Indeed in a simulation with the prescribed
controller actions one can start at $\pi$ sufficiently far in
the past. Controller masses remain prescribed and memory
transitions do not depend on the allocation there. After $p+1$
dates the formula holds. Since the cutoff at these vectors
gives exactly the prescribed controller actions, this is an
orbit of $F_q$. Its period is $L$ by the full marker. Denote
it by $\Horb_q$.

From a neighborhood of each site, a common finite number of
mean updates gives the exact corresponding site of $\Horb_q$.
To see this, track the full marker pattern and the strict clips
over a sufficiently large fixed number of periods by continuity.
Controller masses are exact from the first update. After a full
memory of this pattern the $\inp$ values are exact, since they
have no incoming edges. All responsive amounts are then exact.
Another $p+1$ steps give the orbit by \eqref{eq:lift}. All
margins can be chosen uniformly over \eqref{eq:budget} by
compactness. Let $\Ap_0$ be a small closed ball about $\pi$ and
$\Ap_1$ the union of small closed balls about the sites of
$\Horb_q$. Choose a common positive rational radius so
that the balls
are disjoint, the above conclusions hold, and the initial strict
marker and controller margins persist until exact agreement.
These statements at $\pi$ use \cref{prop:price}. We may reduce the radius for any fixed initial history
length. These choices can be made by checking finitely
many rational affine inequalities on each branch, uniformly
over the compact budget interval.

We choose the rewards so that the cost of the period does not
vary with the budget. Assign decreasing rational indices in
$[1,2]$ to $\Dblk$ except for $\nu_{D_0}=0$, and larger ones
to high memory. For an interval $j$ let $\nu(j)$ denote its
index and $\nu(j^-)$ the index of the flat interval immediately
below it in the block, that is, closer to $D_0$. Put
\begin{equation}\label{eq:lowindex}
     -\nu_\ell=
            \sum_{j\in\inp}\nu(j)
             -\sum_{j\in\tape}\nu(j^-)>0 .
\end{equation}
Indeed $|\inp|>2|\tape|$ by the copy rule before
\eqref{eq:isize}, and $\nu(j)\ge1$ for $j\in\inp$
while $\nu(j^-)\le2$ for $j\in\tape$. Choose the two
$\Cblk$ indices strictly between $\nu_\ell$ and zero and the
remaining low indices below $\nu_\ell$, all distinct and in
order. With $\nu_{C_2}$ fixed choose $\nu_{C_1}$ sufficiently
close to zero that
\begin{equation}\label{eq:cheapest}
  0<\sigma_*:=-(1+H\theta_{C_1})\nu_{C_1}
   <\min\{-\nu_\ell,-(1+H\theta_{C_2})\nu_{C_2}\}.
\end{equation}
This is possible by \eqref{eq:priceslope}. Use \eqref{eq:reward}.
By \cref{prop:price}, $\sigma_*$ is the least cost of activating
an arm below $D_0$. We will need this fact to identify the
leading cost of the hard budget.

At the marker all of $\Cblk$ is active and the first low state
receives active mass $\varepsilon(\delta+\beta)$, less than its
reset mass. At every other date high memory is active and low
memory passive. The cost outside the marker comes from passive
$\Dblk$ mass. Its slope in $\beta$ at each $\inp$ slot is
$-\varepsilon\nu(j)$, by \cref{prop:price}. At the other slots
the compensation cancels the shift in $\beta$, except at
$\tape$. There the additional term $-\inp$ in \eqref{eq:reader}
has slope $1/\lambda$. The suppressed reading is strictly
inside the preceding flat interval by the separation of the
neighborhoods, so the slope of cost is
$\varepsilon\nu(j^-)$. Other cuts in $D_0$ have cost zero.
The remaining slope, at the marker, is $-\varepsilon\nu_\ell$.
Thus \eqref{eq:lowindex} gives zero total slope. The cost is
positive already at the marker. Scaling all rewards and indices
by the same positive rational we obtain
\begin{equation}\label{eq:orbitcost}
              \frac1L\sum_{x\in\Horb_q}c_q(x)=\frac{L+1}{L}
                    \quad\text{for all }q\text{ in \eqref{eq:budget}} .
\end{equation}
The starting cost can be calculated at any rational budget by
the finite construction. All priority and index properties are
unchanged by the scaling. We use $\sigma_*$ for the cost in
\eqref{eq:cheapest} after scaling.

\subsubsection{Returns with small errors}

To apply \cref{thm:statlog} we exclude chain recurrence
outside $\{x:F_q^L(x)=x\}$ and prove this set finite.
It includes periodic points besides $\pi$ and $\Horb_q$.
We use circular lists of unrestricted length with errors
tending uniformly to zero as in \cref{sec:actions}.

\begin{proposition}\label{prop:cycles}
For each $q\in J$ the chain recurrent set is finite and equals
$\{x:F_q^L(x)=x\}$. Every forward trajectory approaches a
periodic trajectory with a fixed phase. At rational $q$ one
can compute the entire list of periodic points, periods,
allocations and rewards.
\end{proposition}

\begin{proof}
We show that, up to passage to subsequences, entire circular
lists with errors tending to zero are uniformly close to one
of finitely many periodic patterns. We first determine the
activation levels, then the gate values and finally the states.

\prstep{1}{Levels of the persistent markers}
Repeat the lists in both directions with periods divisible by
$L$. The controller widths differ from their prescribed values
by $o(1)$ uniformly over each list. By \eqref{eq:lift},
\eqref{eq:delay} holds with uniform errors $o(1)$, since
taking the clipped amounts at the perturbed widths changes
them by $o(1)$ and the number of terms is fixed.
Thus all preceding regularity and ordinary error bounds hold.

A residue with even one sample at most $0.35$ becomes zero
under \eqref{eq:upper} and \eqref{eq:driftdown}. By repetition
it is identically zero. The other residues, called persistent,
belong to a single opposite pair by \cref{lem:silence}. Pass
to a subsequence with the same persistent residues. If there
are none, all responsive actions vanish and the state tends
uniformly to $\pi$. Otherwise $H_n=1$ on each persistent
marker. An average alarm exceeding $0.6$ would give permanent
firing until clearance by \eqref{eq:clear}, which is impossible.
Thus $\fir=0$ with a strict margin. Each such marker satisfies
\begin{equation}\label{eq:alone}
            v_n=\cl{-A+\alpha\sum_{i=1}^m v_{n-i}}+o(1).
\end{equation}
If a value reaches $0.65$, \eqref{eq:driftup} and repetition
give uniform convergence of the whole marker to 1. Otherwise
the equation is affine with error $o(1)$ on $[0.35,0.65]$.

The only bounded two-sided solution of this affine equation
without errors is the constant $s_q=A/(2\delta)$. In fact,
after subtracting $s_q$ the companion matrix has first row
$(\alpha,\ldots,\alpha)$ and ones on the subdiagonal.
An eigenvalue $z$ of modulus one would satisfy
$z=1+\alpha-\alpha z^{-m}$ by the characteristic equation.
Taking real parts gives $z=1$, impossible since $m\alpha>1$.
Thus a bounded complete orbit vanishes on both the expanding
and the contracting subspaces, by iteration forward and backward.
If convergence to $s_q$ were not uniform, translation to a
violating date and a diagonal limit would give another bounded
two-sided solution. After extraction each persistent marker
therefore tends uniformly to either $s_q$ or 1.

\prstep{2}{The possible gate values}
On a persistent marker with opposite limiting level $c'$,
$\inp$ tends to $1/2-\beta/\lambda+\eta c'/\lambda$. The
corresponding shifts in all other arguments cancel. This
uses the same limiting weak input at every slot, including
the earlier $\inp$ slots. Thus the compensated updates are
exact in the limit. The group $\extg$ tends to 0 for $s_q$
and to 1 at a full marker. At slots of an absent marker $y$ stays below 7,
so every gate reading there is zero.

We use two facts about the clipped updates. Copies within a group
have uniform range $o(1)$. For a group with $d'$ copies and a
self coefficient $a$, the supremum of the ranges on the
circle is at most $|a|/(d'-1)$ times itself plus $o(1)$ by
self-exclusion. The ratio is less than one. For groups without
self-input the result follows directly. Also if a continuous
nondecreasing interval map $f_0$ has finitely many fixed points,
any circular sequence satisfying $x_{n+1}=f_0(x_n)+o(1)$
uniformly tends to a single fixed value after extraction.
Otherwise a nonfixed number strictly between limiting extrema
could not be crossed in one of the directions, by monotonicity
and a strict margin at that number.

At a full marker $\ppp$ tends to 1. At $s_q$ its limit belongs
to $\{0,1/7,1\}$ by \eqref{eq:control} and the two facts.
All readiness delays are 1 at full power and zero otherwise
in the limit. Two full powers would give $\cnf=1$ and then
$\alm=1$ on both markers. Thus at most one power is full
and all conflict detectors tend to zero.
If $\lat_+$ exceeds $0.05$ on average anywhere, the entire
group is 1 by the strict margin and repetition. Otherwise it
stays small. Consequently $\zgate$ is 1 or 0, respectively.
Under \eqref{eq:clock} the limit of $\weight$ is zero in
every case, by contraction or suppression. The limit of
$\clok$ belongs to $\{0,1\}$, and is 0 below full power.

By \cref{lem:program}\textup{(4)} the working values tend to
constants with zero outputs. In \eqref{eq:signed} the limiting
supremum of $|u_i^*|$ is at most half itself since the common
offset has nonpositive limit and at most one sign can be
positive in the limit. It is zero. Both middle groups now
tend to zero, and the same argument gives $t_i^*\to0$. Thus
all these copy values tend to zero. The comparison wires have
constant limits with $\widetilde l_\pm\to0$. Indeed at full
power without suppression \eqref{eq:comparison} gives
$\min(\clok,0)=0$, and otherwise the suppressed or unpowered
wires tend to zero.

For small $\lat_+$ the remaining limiting map is
$x\mapsto[Sx+10(\rdy_*-1)]$. It has finitely many fixed
points. When $\zgate=1$ the other latch is zero, and when
$\zgate=0$ it has the same limiting map. In the latter case
$\lat_->0.05$ anywhere would imply full negative latch and
then alarm, which we excluded. Finally the alarm has a
nondecreasing limiting map $x\mapsto[16x+16\lat_--8]$
with finitely many fixed points. In particular if the only
marker is full, both readiness and power are 1, $\lat_-=0$,
$\lat_+\in\{0,1\}$ and $\alm\in\{0,8/15\}$ in the limit.

\prstep{3}{Reconstruction of the state}
The limiting marker levels and own readings determine all
$y$ values. First compute them at markers and slots from
the arguments in \eqref{eq:marker}--\eqref{eq:slots}.
This determines all responsive amounts at the slots, including
amounts on intervals belonging to other slots. There are no
other responsive sources. Compute the remaining $y$ values
from \eqref{eq:delay}. All controller allocations therefore
converge uniformly to an $L$-periodic pattern. By
\eqref{eq:lift} the same holds for the states. Continuity gives
an exact orbit of $F_q$, and there are only finitely many
choices for the pattern.

Every chain recurrent point belongs to such an orbit by taking
lists through it, and every point fixed by $F_q^L$ is chain
recurrent. Finiteness now gives convergence with a fixed
phase by \cref{prop:cert}. Here the common iterate is known.
For rational $q$, solve $F_q^L(x)=x$ on
each of the finitely many closed rational affine branches.
Each resulting polytope is empty or a singleton by finiteness.
Rational linear elimination and \eqref{eq:priority} give all
the stated data.
\end{proof}

\subsubsection{Uniform access in the population}

Let $\tau_{\Ap}$ be the first hitting time of
$\Ap=\Ap_0\cup\Ap_1$, allowing time zero. The next estimate
will control the time lost after a test, including on events
whose probabilities tend to zero with no known rate.

\begin{lemma}\label{lem:entrance}
For every $\xi_0>0$,
\begin{equation}\label{eq:entrance}
        \sup_{K/N\in J}\ \sup_{x\in\Delta_N}
                     \E_x\tau_{\Ap}=o(\ee^{\xi_0 N}),
\end{equation}
where $\Delta_N$ is the grid of empirical states of size $N$.
\end{lemma}

\begin{proof}
We first produce paths of small total squared discrepancy to
the interiors of the balls, then bound their probabilities.

\prstep{1}{Displacements from a periodic orbit}
Let $e_{\rm h},e_{\rm l}$ be the two reservoir unit vectors.
Adding $\varepsilon d(e_{\rm h}-e_{\rm l})$ to the next
mean state moves its reading $y$ by $d$. This is feasible for
all small $|d|$ by positivity. The displacement has no direct
effect on later readings, since the reservoir columns coincide.
It changes future readings only through the controller actions
chosen at the displaced state.

Start on a periodic orbit of \cref{prop:cycles}. At a marker of
level $s_q$, give one arbitrarily small positive displacement
in $y$. With the exact periodic past we can apply
\cref{lem:silence} to the displaced path, choosing the
displacement smaller than the regularity and ordinary error
bounds. From then on the marker is bounded above by the
iteration of \eqref{eq:alone} without errors, starting from
the resulting history. This follows by monotonicity and
\eqref{eq:upper}. In that comparison the samples are at most
$s_q$ and some sample must fall below $0.35$. For a direct
proof let $r>1$ solve
\begin{equation}\label{eq:perron}
               1=\alpha\sum_{i=1}^m r^{-i}.
\end{equation}
The right side decreases from $1+2\delta$ at 1 to zero.
The companion matrix in Step 1 of \cref{prop:cycles} has a
positive left eigenvector $a$ for $r$, with
$a_j=\alpha\sum_{i=1}^{m-j+1}r^{-i}$ and $a_1=1$.
The projection of the sample vector minus $s_q\ind$ on $a$
starts negative and is multiplied by $r$ while all samples
remain in $[0.35,s_q]$. Boundedness gives the assertion.
The displaced marker clears by \eqref{eq:driftdown}, and zero
residues cannot restart by \eqref{eq:upper}. Continue without
displacements to approach a limiting periodic orbit. At most
two such removals are needed.

With no marker left the limiting state is $\pi$. A single
full marker has the limiting values in Step 2 of \cref{prop:cycles}. If $\alm=8/15$, reduce all its copies by
the same arbitrarily small amount at their own slots in one
period. This uses displacements of $y$ equal to $\lambda$
times the desired change. All alarm copies now follow
$[16x-8]$ to zero with $\fir$ dormant. If
$\lat_+=\zgate=1$, the resulting history gives \eqref{eq:locked}. Otherwise $\zgate=\lat_+=0$.
Increase all positive latch copies together by an arbitrarily
small amount in one period. While $\zgate=0$ the input
$\widetilde l_+$ remains zero and the latch grows by $S$
until clipping. Once above $0.05$ it commits regardless of
the other inputs. The negative latch stays at zero. Indeed
the comparison inputs are zero up to suppression, and as soon
as a change in a suppressed wire can reach a latch, $\zgate$
is already 1. Now \eqref{eq:locked} follows after a fixed
further memory. These displacements are at the intended slots
only, so the separation argument of \cref{sec:calendar} still
applies.

The construction uses only a bounded number of arbitrarily
small displacements. It also applies from any initial state,
by \cref{prop:cycles}. Passage to a limiting orbit in this
argument is justified by continuity. A finite path of prescribed
displacements ending in an open ball works from a neighborhood
of its start. We may wait for a sufficiently close visit on
the preceding unperturbed trajectory, concatenating backwards
from the final orbit. Thus a finite path into the interior
exists with $\sum_t d_t^2$ arbitrarily small.

\prstep{2}{Probabilities of the paths}
For one step tilt every occupied transition vector by the
same $\varepsilon d_t(e_{\rm h}-e_{\rm l})$. The relative
entropy of each tilted vector with respect to its original
vector is at most $C_{\rm ent} d_t^2$, by Taylor's formula and the
common positive lower bound. The tilted vectors describe
outcomes whose probabilities we estimate under the original
rule. In each state-action group of size $n$ round the
prescribed counts to integers summing to $n$ with coordinate
errors at most 1. For the resulting empirical row $v$ and
true row $P$, the probability of the type is
\[
        \exp\left\{-n\sum_j v_j\log(v_j/P_j)
                           +O(\log(n+2))\right\}
\]
by the multinomial formula and Stirling's estimate, with
$0\log 0=0$. The entropy cost of rounding, after multiplication
by $n$, is $O(\log(n+2))$, using continuity of $x\log x$ with
modulus $O(h\log(1/h))$. Over a fixed number of steps the
accumulated state error is $O(1/N)$ by \eqref{eq:priority}.
Thus the probability of following the path within this error
is at least $\exp(-C_{\rm ent}N\sum_t d_t^2-O(\log(N+2)))$.

Choose paths with $C_{\rm ent}\sum_t d_t^2<\xi_0/3$. Their validity
for nearby initial states and parameters follows by continuity,
including continuity of the labeled sites in \eqref{eq:locked}.
A finite subcover of $\Delta\times J$ gives a common length
bound and a uniform lower bound $\exp(-\xi_0 N/2)$ on the
probability of hitting the union within that length, for all
large $N$. Repeating by the Markov property proves
\eqref{eq:entrance}.
\end{proof}

In particular we have proved part (1) of \cref{thm:transfer}
and, by \cref{prop:swap}, part (2), subject only to the specified
gate implementation and parameter choices. Access to the
\emph{union} in \eqref{eq:entrance} leaves open the relative
frequency of the two destinations. To find it we need estimates
on a much longer time scale.

\section{Passage times between the two regions}\label{app:waits}

Here we prove \eqref{eq:twowaits} and estimate the
probability of a return to the fixed point after a
crossing opposite an active marker. We use exact counts
for an isolated residue, then compare the crossings with
those of the original policy.

\subsection{Integer counts and reflection at complementary budgets}
\label{sec:randomness}

The estimates in \eqref{eq:innovation} are sufficient for a
fixed number of dates. To compare probabilities on exponentially
long intervals we use a different representation, keeping the
cutoffs as integer counts. It has two features. The isolated
evolution of a single residue admits an exact reflection, and
different residues use independent reservoir draws conditional
on a common collection of word and reset variables.

\subsubsection{The array of potential transitions}

For each arm label and date take independent entries consisting
of reset data, random variables for choosing potential words,
and a fair reservoir coin. We assign the word variables at the
date of a controller reset and use them on a next step without
reset. The extra low state uses the reference $\Dblk$ law.
All unused variables are ignored. In the actual process a
potential word is not observed at its assignment. The new state
after the action reveals the actual word if it starts then.
Use increasing label order within any controller state. This
realizes the original count process with the transition law of
\cref{con:words}.

After $p+2$ dates the lists of labels in $\Cblk,\Dblk$ at
each date are the fresh controller reset lists. The number in
the prefix $\Hblk\cup\Dblk$ is a function of the entries in
the last $p+2$ dates and of the past controller decisions.
Indeed, absent a reset in $[t-p,t]$, a label uses a fresh
reservoir coin at $t$. With such a reset the contribution
follows from the most recent one, using its word or a fresh
reservoir coin if needed. Start with the prefix count under
reference actions. For each lag and controller cohort we can
tabulate the change in this count for every integer cutoff,
retaining only the words surviving without reset. These
changes add exactly, since each label uses at most one such
word at a date. The table entries, including their dependence
over time, are defined on a two-sided array if desired.

Fix a residue and consider its sampled dates, spaced $L$ apart.
For an auxiliary experiment keep all $\Dblk$ actions at
reference and allow $\Cblk$ activation only on this residue.
Write $n_t=NCM_t$ for the $\Cblk$ capacity, which depends
only on current resets. At a sampled date $t$ let $B_t(k)$
be the resulting prefix count with
$k=(k_1,\ldots,k_m)$ activations at dates $t-iL$ in the given
order. Only these lags matter for the change from reference
by \eqref{eq:bits}. The \emph{isolated recursion} at quota $K$
is
\begin{equation}\label{eq:table}
 U_t=G_t^K(U_{t-L},\ldots,U_{t-mL}),\qquad
 G_t^K(k)=\clb{K-B_t(k)}{n_t}.
\end{equation}
An initial zero string means substituting zeros at the $m$
input dates. A full string means substituting the actual
capacities there. In both cases use the same underlying table
variables at the input dates. Each table is nondecreasing in
each argument and in $K$, pathwise, by the negative sampled
slopes and the coupled thresholds. The auxiliary experiment
is used only to study counts at sampled dates.

Here is the comparison with the actual number
$U_t^{\rm W}$ of $\Cblk$ activations. On a regular stretch
after the margins of \cref{lem:silence},
\begin{equation}\label{eq:dominate}
 U_t^{\rm W}\le G_t^K(U_{t-L}^{\rm W},\ldots,U_{t-mL}^{\rm W}).
\end{equation}
At a positive actual count all changes from other residues
in $\Cblk$ can only increase the prefix count, bit by bit.
Every possible $\Dblk$ change has the same sign by
\cref{lem:silence}\textup{(2)}. At zero the inequality is
automatic. There is equality, including at zero, when only the
chosen and opposite residues have $\Cblk$ activations in
the memory and no $\Dblk$ effect reaches the chosen date.
In fact the opposite residue has identical sampled bits for
both actions. At a persistent marker or at the opposite
marker in its pair, the only possible responsive effect into
the marker is the aligned $\fir$ term, as long as the
corresponding slots are the only responsive sources. At a
date with all other residues silent and no large recent value,
there is no responsive source at all. We will use the strict
pre-crossing margins in \cref{sec:ascent}, both
\hyperref[par:quiet]{from silence} and
\hyperref[par:opposite]{opposite a persistent marker}, to
obtain equality when it is needed.

\subsubsection{A joint symmetry of the tables}

The rank order within a cohort and its survival at later dates
are dependent after one conditions on the future reset lists.
The reflection below acts on the product variables before any
such conditioning.

\begin{lemma}\label{lem:reflect}
On any finite interval sampled in one residue,
\begin{equation}\label{eq:reflect}
 \big(n_t,\ k\mapsto n_t-G_t^K((n_{t-iL}-k_i)_{i=1}^m)\big)_t
          \ \stackrel{\rm law}=\ \big(n_t,G_t^{N-K}\big)_t .
\end{equation}
This includes the capacities at the initial input dates.
\end{lemma}

\begin{proof}
We construct a second array with the same product law.
Begin sufficiently far before the interval to include the
memories of all the tables. At each date pair the original
labels to the new labels by a permutation determined by earlier
entries, initially the identity. With this pairing keep the
reset flags. On reset keep $\Cblk$ and its type, interchange
the $\Dblk$ block and the extra low state, and complement every
other reset destination at the same position in its family
or in the reservoir. The interchange is possible since the
two total masses agree. On replacing the extra state by a
$\Dblk$ reset draw a type in proportion to the widths using
independent randomness. These operations preserve the reset law.

At each sampled date, after assigning the resets, change the
pairing on just the labels resetting into $\Cblk$. Match the
original ordered list there to the reverse of the new ordered
list, regardless of the two types. Use this pairing for their
new word variables and from then on, until further changes.
A change of pairing affects no earlier word still in use, since
these labels have reset. Conditional on all assignments so far,
the new word variables and the future columns are still fresh
and identically distributed across labels.

Complement the uniform for each $\Cblk$ word, the reference
word for each $\Dblk$ or extra-state birth, and the fresh
reservoir coins. Complete unused variables with their original
conditional laws. These transformations preserve the required
product law by the sequential construction and the symmetry of
the reference word. At unsampled $\Cblk$ births every relevant
future sampled bit under passivity is fair with threshold $1/2$.
At sampled births all relevant thresholds are independent of
type, and the two actions have complementary thresholds,
including the later fair bits. A prefix of size $n_{t-iL}-k_i$
in the old list is the complement of the prefix of size $k_i$
in the new list under the pairing. Thus every paired label
outside the current $\Cblk$ has opposite prefix indicators in
the two experiments, simultaneously for every input tuple.
An old prefix of size $z$ gives a new prefix of size $N-n_t-z$.
Now
\[
   \clb{N-K-(N-n_t-z)}{n_t}=n_t-\clb{K-z}{n_t},
\]
as asserted.
\end{proof}

\subsubsection{Errors on the long and short time scales}

Let the \emph{background} consist of all array variables other
than the independent reservoir coins. Let $n_t^{\rm R}$ count
the labels needing those coins at $t$, a background function.
Write
\begin{equation}\label{eq:coins}
       Z_t^{\rm R}=\frac1{N\varepsilon}
                 \sum_{\text{fresh at }t}(\text{coin}-1/2).
\end{equation}
Conditional on the background the variables $Z_t^{\rm R}$ are
independent across all dates. We require simultaneous estimates
for all entries of the tables so that adaptive cutoffs can be
substituted later.

\begin{lemma}\label{lem:bg}
For each fixed $0<\gamma<1/4$ there are effective constants
$C_3,c_3>0$ independent of sufficiently small $\varepsilon$.
At each date after the initial memory there is a good
background event, with exceptional probability at most
\begin{equation}\label{eq:bgfail}
              C_3(N+1)^{C_3}\exp(-c_3\varepsilon N).
\end{equation}
On this event $n_t^{\rm R}\ge N/2$ and all controller width
errors, including cumulative errors within each block, are
at most $\gamma$ in units of $\varepsilon$. Uniformly for all
past cutoffs in the memory, \eqref{eq:delay} holds for Whittle's
policy with $e_t=Z_t^{\rm R}+e_t^{\rm b}$, $|e_t^{\rm b}|\le\gamma$.
For the isolated recursion at quota $K$ let
$v_t=[U_t/(N\varepsilon)]$. Then, with the same error bounds,
\begin{equation}\label{eq:isolate}
 \frac{U_t}{N\varepsilon}
   =\clb{-A+\alpha\sum_{i=1}^m v_{t-iL}
                  -Z_t^{\rm R}-e_t^{\rm b}}{n_t/(N\varepsilon)} .
\end{equation}
The errors $e_t^{\rm b}$ can depend on the substituted cutoffs.
The events use only a fixed number of background dates.
\end{lemma}

\begin{proof}
Let $h_c$ be the number of controller states and take
$\gamma'=\gamma/(100(p+2)(h_c+1))$.
A label fails to use a fresh coin only if it had a reset in
$[t-p,t]$, of probability at most $64(p+1)\varepsilon$.
Under reference actions the sum over nonfresh labels of their
prefix indicators minus $1/2$ each has mean
$N\varepsilon\delta$ by \eqref{eq:centering}. The summands
including zero for fresh labels are independent across labels,
with variance at most $64(p+1)\varepsilon$. Use tolerance
$N\varepsilon\gamma'$ for this sum, for the number of nonfresh
labels, and for every controller count in the memory, including
the current date. Each failure has probability at most
$2\exp(-\gamma'^2\varepsilon N/(200(p+2)))$ by the bounded
variance inequality of Bernstein. Indeed the centered summands
have absolute value at most 1 and we may use
$2\exp(-t^2/(2(V_0+t/3)))$ for total variance at most $V_0$.
The bound on the number of fresh coins follows for small
$\varepsilon$.

For each past date condition just on that date's controller
lists. For each lag and each integer prefix of $\Cblk$ or
suffix of $\Dblk$, the changes in bits on surviving words
(counting zero on reset) are independent across the labels
and belong to $[-1,1]$. Their means are the slopes in
\eqref{eq:bits} multiplied by the survival factor, that is,
$\phi'_k$ or $\psi'_k$ for the difference. On lists of length
at most $14N\varepsilon$ the probability of an error above
$N\varepsilon\gamma'$ is at most
$2\exp(-\gamma'^2\varepsilon N/28)$ by Hoeffding's inequality.
Take the union over all choices, without conditioning on the
other count bounds.

In units of $N\varepsilon$ these means integrate the
nominal slopes over the traversed lengths at the empirical
widths. For widths $w$ in traversal order and distance $d\ge0$
let
\[
   f_i(w,d)=\clb{d-\sum_{\ell<i}w_\ell}{w_i}.
\]
If $w\ge w'$ coordinatewise, then
$f_i(w,d)-f_i(w',d)\le w_i-w_i'$ and
$\sum_i f_i(w,d)=\min(d,\sum_i w_i)$ is nondecreasing in
$w$. Hence the sum of absolute differences is at most
$2\sum_i(w_i-w_i')$. For arbitrary widths compare each
vector with their coordinatewise minimum. This gives
\begin{equation}\label{eq:widthbound}
    \sum_i|f_i(w,d)-f_i(w',d)|\le 2\sum_i|w_i-w_i'|.
\end{equation}
In $\Cblk$ take $d=u$ as in \eqref{eq:reading}, already
capped at the empirical capacity. At nominal widths this
traverses $[u]=v$ in total. In $\Dblk$ take $d=y_+$,
so the nominal traversal ends at $[y]_{12}$. In a table
take the prescribed count divided by $N\varepsilon$.
In each comparison the two traversals use the same $d$.
Replacing empirical widths by nominal widths changes each
integral by at most $2h_c\gamma'$. Summing over the two
blocks and $p$ lags gives the assertions by
\eqref{eq:centering} and \eqref{eq:neg}. The union bounds
have the form \eqref{eq:bgfail}.
\end{proof}

In \eqref{eq:isolate} a full sample means $U_t=n_t$ before
clipping again at one to obtain $v_t$. Under the ordinary
ascent conditions of \cref{sec:ascent} the preclip eventually
exceeds $1+\delta/100\ge n_t/(N\varepsilon)$.

Given the background, Hoeffding's inequality gives
\begin{equation}\label{eq:hoeff}
   \Prob\{|Z_t^{\rm R}|>z\mid\text{background}\}
              \le 2\exp(-2z^2\varepsilon^2 N).
\end{equation}
Conversely, when $n_t^{\rm R}\ge N/2$ and $\varepsilon<1/16$,
for fixed $d'>0$ and $|z|\le1$,
\begin{equation}\label{eq:coinlower}
   \Prob\{|Z_t^{\rm R}-z|<d'\mid\text{background}\}
      \ge (N+1)^{-2}\exp(-32z^2\varepsilon^2 N)
\end{equation}
for all sufficiently large $N$. In fact take the closest
integer to $n_t^{\rm R}/2+N\varepsilon z$. Its mass is bounded
below by $(n_t^{\rm R}+1)^{-1}$ times the exponential of minus
the sample size times the binary relative entropy to the fair
law. This follows by using the empirical parameter for which
this integer is a mode. At parameter $1/2+h$ this entropy is
at most $4h^2$ by $\log x\le x-1$. Rounding is absorbed in
\eqref{eq:coinlower}.

After a stopping time for the real process we use the actual
innovations of \eqref{eq:innovation}. This avoids any assumption
that an already observed word still has random future bits.
Write
\begin{equation}\label{eq:cov}
 \Gamma_q(x)=\sum_{i,a} z_i^a(x,q)
      \big(\diag(P_i^a)-P_i^a(P_i^a)\trans\big) .
\end{equation}
The conditional covariance of $\sqrt N\zeta_{t+1}$ given
the observed history through $t$ is $\Gamma_q(M_t)$. It
is uniformly positive definite on the zero-sum subspace by
strict positivity of the transition vectors. For any fixed
radius $d'>0$ the conditional probability that $\sqrt N\zeta_{t+1}$
is in a ball of radius $d'$ about a specified zero-sum vector
in a compact set is bounded below by a positive constant
for all sufficiently large $N$. Indeed on a subsequence with
converging allocations and centers, the characteristic function
of the sum of the centered categorical draws converges to
that of the centered Gaussian with the limiting covariance.
Taylor expansion for each factor has error $O(N^{-3/2})$
at fixed arguments, and the limiting ball has positive Gaussian
measure. Compactness gives the uniform bound.

By \eqref{eq:lift}, after $p+2$ dates we also have
\begin{equation}\label{eq:noise}
  |e_t|+\max_i |M_t(i)/\varepsilon-w_i|
      \le C_4 \max_{t-p-1\le j\le t}\|\zeta_j\|,
\end{equation}
where the maximum on the left is over controllers.
Indeed their errors are exactly current innovation coordinates
before division by $\varepsilon$, and clipping the past
actions at perturbed widths changes them by at most a constant
times these errors. In particular we can prescribe, over any
fixed length, scaled innovations within $d'$ of
$\varepsilon b_t(e_{\rm h}-e_{\rm l})$ for bounded $b_t$
with a positive uniform probability, using the observed past
only. After the memory of this prescription is filled the
scalar errors are $(b_t+O(d'))/\sqrt N$ and the controller
width errors are $O(d'/\sqrt N)$. The direct effects at
positive lags vanish because $Q(e_{\rm h}-e_{\rm l})=0$.

\subsection{First passages on a single residue}\label{sec:isolated}

Consider \eqref{eq:table} in isolation. For $q=K/N$ we allow
$|\beta|\le\delta/20$ in \eqref{eq:budget} so that both $K$
and $N-K$ are covered. A sample is one evaluation of the table.
Recall the upward and downward thresholds $0.65,0.35$ of
\cref{sec:localization}, relative to the current positive
capacity. Define
\begin{align}
  b_0&=\kappa^2/4,\qquad \omega=\delta^2/10^7,\qquad
  w_N=\lceil\exp(\omega\varepsilon^2 N)\rceil,\qquad
  g_N=\lfloor\sqrt{w_N}\rfloor,                         \label{eq:times}\\
  r_N(K)&=\Prob\{\text{upward crossing in $w_N$ samples
                               from a zero string}\},  \label{eq:rn}\\
  \Twait&=Lw_N/r_N(K).                                  \label{eq:timeT}
\end{align}
The probability depends on neither the starting date nor the
residue. Write $r_N=r_N(K)$ when the quota is understood.
Downward crossing from a full string in the same number of
samples has probability $r_N(N-K)$ by \cref{lem:reflect}.

We will use three estimates. Both crossing probabilities are
small on the $w_N$ scale, but the downward probability at
$K/N\in J$ is negligible even relative to the upward one.
Moreover before the first crossing, a stretch of length $g_N$
typically contains another string at the starting endpoint.

\subsubsection{The size of a crossing probability}

In \eqref{eq:isolate} with small errors the last $m$ values
of $v$ have range less than $0.01$ after a fixed margin.
Indeed in the limit of zero $\delta,\kappa$ the scalar
equation is exact averaging of the last $m$ values. Its
bounded left-infinite histories are constant, by the
contraction argument in \cref{lem:window}. The same finite
linear test there gives a sufficient margin and bound on
$\delta,\kappa$, using errors at most $4\delta+4\kappa$
from averaging. For starts from a zero or full string this
holds also in the initial interval, by extension to a constant
past with at most the stated errors. For full counts the last
$m$ initial clipped values may differ from one by the capacity
errors, so we extend by ones before those $m$ inputs. This
observation justifies the recent maximum and minimum tests
in \eqref{eq:driftdown}--\eqref{eq:driftup} for isolated
trajectories.

Fix $\lambda,\kappa$ as in \cref{sec:localization}, including
this additional bound on $\kappa$. Choose $\delta$ so small that
\begin{equation}\label{eq:smallcost}
       \omega<b_0/100,\qquad 2000m\delta<b_0/2 ,
\end{equation}
besides the earlier requirements. Take
$\gamma<\delta/1000$ in \cref{lem:bg}, subject to one more
restriction below. Choose $\varepsilon$ last, small enough
that \eqref{eq:bgfail} is at most
$\exp(-10\kappa^2\varepsilon^2 N)$ for large $N$, uniformly
in the word laws to be chosen. All estimates below apply for
any such choice.

\begin{lemma}\label{lem:rn}
For all sufficiently large $N$ uniformly over the extended
range of $\beta$,
\begin{equation}\label{eq:boundsr}
      \exp(-b_0\varepsilon^2 N)\le r_N(K)
                        \le \exp(-\delta^2\varepsilon^2 N/10).
\end{equation}
\end{lemma}

\begin{proof}
On good backgrounds the first positive output from zeros needs
$Z_t^{\rm R}<-\delta/2$ by \eqref{eq:isolate}. A union
bound over $w_N$ samples using \eqref{eq:hoeff} and
\eqref{eq:bgfail} gives the upper bound. The bound using just
\eqref{eq:hoeff} tends to zero uniformly conditional on any
such background.

For the lower bound, on good backgrounds request
$-5\delta<Z_t^{\rm R}<-3\delta$ at the first
$m(\lceil1/\delta\rceil+3)$ samples. If the running minimum
of the last $m$ values is $v$, the preclip is at least
$v+1.9\delta$. Every $m$ steps the minimum therefore increases
by at least $\delta$ up to $1-\gamma$, after which all outputs
are full. By \eqref{eq:coinlower} with $z=-4\delta$ and
$d'=\delta$ this request has negative log probability at most
$2000m\delta\varepsilon^2N+O_\delta(\log(N+2))$. The good
backgrounds on that fixed stretch have probability tending to
one. This proves \eqref{eq:boundsr}.
\end{proof}

We record the time ranges for the error bounds. On a fixed
multiple of $\Twait$ raw dates, all backgrounds are good and
all $|Z_t^{\rm R}|\le\kappa$ with probability
$1-O(\exp(-c_4 N))$, for some $c_4>0$, by
\eqref{eq:boundsr} and the union bound. This implies regularity
simultaneously for all choices of past cutoffs. On a fixed
multiple of $Lw_N$ dates the failure probability is $o(r_N)$.
On such a shorter interval, given any background,
\begin{equation}\label{eq:ordinary}
                  |Z_t^{\rm R}|\le\delta/100
\end{equation}
at every date with probability $1-o(1)$, by
\eqref{eq:hoeff} and \eqref{eq:times}. With good backgrounds
this suffices for ordinary errors. We use \eqref{eq:ordinary}
only on the shorter intervals.

\subsubsection{Separation of the two directions}

Monotonicity and reflection give $r_N(N-K)\le r_N(K)$ for
$K\ge N/2$. We need strict separation at all budgets in $J$.
We establish it by replacing entire label histories, so the
number of samples in the comparison may grow exponentially.

\begin{lemma}\label{lem:strict}
There is $c_5>0$ such that for all large $N$ and $K/N\in J$,
\begin{equation}\label{eq:strict}
                         r_N(N-K)\le\ee^{-c_5N}r_N(K).
\end{equation}
\end{lemma}

\begin{proof}
We compare the upward tests at $K_-=N-K$ and $K$.
From the success event at $K_-$ remove the cases with any
$n_t<\varepsilon N/2$ in the $w_N$ test dates. The remaining
event $E$ has probability $(1-o(1))r_N(K_-)$ by
\eqref{eq:bgfail} and \eqref{eq:boundsr}.

Suppose two arrays differ on at most $a'$ entire label
columns over the test and its preceding memory. Assume
$(2m+2)a'\le K-K_-$ and $a'<\varepsilon N/2$.
Starting with artificial zero strings, the output in the new
array at $K$ is always at least the old output at $K_-$
minus $a'$. In fact suppose this holds on the previous $m$
samples. In each earlier list an unchanged label's rank moves
by at most $a'$, so at most $2a'$ unchanged labels in the
old active prefix can lose activation. Newly activated unchanged
labels can only decrease the sampled prefix count by the bit
coupling. The changed labels themselves contribute at most
$a'$ to its increase at the current date. Thus the entire
prefix count increases by at most $(2m+1)a'$. The preclip in
\eqref{eq:table} increases by at least $a'$ while the capacity
changes by at most $a'$. This proves the induction.
At an old upward crossing on $E$ the new capacity is positive
and the new preclip reaches at least $0.65$ of it. Hence the
new array is successful.

Let $\mathbb P$ be the product law of the columns and
$\nu=\mathbb P(\,\cdot\mid E)$. Choose a fixed $\theta>0$
such that
\[
       2\theta<\varepsilon/2,\qquad
       2(2m+2)\theta<\min_{q\in J}(2q-1).
\]
Under $\nu$ independently replace each column with probability
$\theta$ by a fresh column from its original law, giving
$\nu'$. Write $D_{\rm KL}$ for relative entropy. Then
\begin{equation}\label{eq:entropy}
 D_{\rm KL}(\nu'\Vert\mathbb P)
       \le (1-\theta)D_{\rm KL}(\nu\Vert\mathbb P)
       =(1-\theta)\log(1/\mathbb P(E)).
\end{equation}
To see this, condition on the retained set. The relative
entropy is that of its marginal. Apply the chain rule along
the retained columns in label order. The conditional cost of
each retained column averaged over earlier retained columns
is at most its cost given all earlier columns, by convexity.
Average over retained sets and use convexity once more to
remove the conditioning. All variables can be restricted to
the finite partitions defining the tables.

Under $\nu'$ the probability $a''$ of the successful event
at $K$ tends to one, since with probability tending to one at
most $2\theta N$ columns were replaced. Projecting onto that
event gives the lower bound $a''\log(1/r_N(K))-\log 2$
on the left of \eqref{eq:entropy}. Combining this with
\eqref{eq:boundsr} gives a decrease of at least a fixed
positive multiple of $N$ in the negative log probability.
This is \eqref{eq:strict}.
\end{proof}

\subsubsection{Returns to the initial string}

Projecting onto the left eigenvector $a$ given just after
\eqref{eq:perron} gives a short trial even near $s_q$.
Its target is $m$ successive samples with $U_t=0$ throughout
or $U_t=n_t$ throughout in \eqref{eq:table}.

\begin{lemma}\label{lem:string}
In the isolated recursion, on any interval of at most a fixed
multiple of $\Twait$ dates, with probability tending to one
every stretch of $g_N$ consecutive samples contains a string
of $m$ consecutive zeros or a string of $m$ consecutive full
outputs. This holds simultaneously for all starting dates
and all feasible initial $m$ counts on that interval.
Before a first crossing from either endpoint, the string
must be at the initial endpoint.
\end{lemma}

\begin{proof}
Fix a good background. Given any history, first request
\eqref{eq:ordinary} for the fixed margin needed for the
recent range bound. If the latest $v$ is outside
$(0.35,0.65)$, a fixed continuation of these requests gives
an endpoint string by \eqref{eq:driftdown} or
\eqref{eq:driftup}.

In the remaining case use the projection
$\sum_{j=1}^m a_j(v_{t-jL}-s_q)$ just before sample $t$.
Choose $0<d'<\delta/1000$. For nonnegative projection require
$-2d'<Z_t^{\rm R}<-d'$ and for negative projection require
$d'<Z_t^{\rm R}<2d'$. Keep the chosen sign. Take
$\gamma<d'/4$. Until exit from the interval there is no clipping
and the magnitude of the projection increases by a factor $r$
plus at least $d'/2$ in each step, by \eqref{eq:isolate}.
It cannot exceed $\sum_j a_j$. Thus the number $j_0$ of
requests needed for exit is at most the first integer $j$
with
\[
             (d'/2)\sum_{i=0}^{j-1}r^i>\sum_i a_i .
\]
These requests are ordinary, so we can continue them to
$j_0$ and then use a fixed ordinary continuation for the
endpoint string. Choose $d'$ so small that $100 j_0(d')^2<
\omega/4$, possible since $j_0=O(1+\log(1/d'))$.
This is effective using a rational lower bound on $r$ above
one and an upper bound on $\sum_i a_i$.

By \eqref{eq:hoeff} and \eqref{eq:coinlower} each such
fixed-length trial, including preparation, has conditional
probability at least $\exp(-\omega\varepsilon^2N/3)$ for all
large $N$. All decisions on what to request use only preceding
coins and the fixed background. Iteration on disjoint trials
bounds the probability of no endpoint string in $g_N$ samples
by $\exp(-\exp(\omega\varepsilon^2N/8))$ for large $N$.
This permits a union over starting dates, residues and at
most $(N+1)^m$ starting histories per date, by
\eqref{eq:boundsr}. Add the exceptional probability of the
backgrounds. On the retained event capacities are positive.
A full output already crosses the upper threshold and a zero
output the lower, proving the final assertion.
\end{proof}

An estimate for shorter attempts will let us omit the boundaries
between disjoint intervals. For $j\ge1$ denote by $r_N(K;j)$
the upward probability from a zero string by sample $j$.

\begin{lemma}\label{lem:pack}
For any fixed $C_6>0$,
\begin{equation}\label{eq:short}
              r_N(K;\lceil C_6 g_N\rceil)
                      =O((g_N/w_N)r_N(K)).
\end{equation}
The same bound holds for downward passages with $r_N(N-K)$
on the right.
\end{lemma}

\begin{proof}
Pack $k\ge c_6 w_N/g_N$ disjoint attempts of the indicated
length into $w_N$ samples, leaving a fixed gap of more than
$p+2$ raw dates between attempts. Each uses its own artificial
zero string. They are independent by locality of the tables.
The trajectory run without interruption from zeros at the
beginning of the long interval dominates each attempt on its dates,
by monotonicity. Thus with $x$ the shorter success probability,
$1-(1-x)^k\le r_N(K)$. Since $r_N(K)\to0$, this gives
$kx\le-\log(1-r_N(K))=O(r_N(K))$. For a downward passage
apply \cref{lem:reflect}.
\end{proof}

\subsubsection{Fixing the arm before encoding a budget}

We collect the choices that determine a single rational instance.
The probabilities $r_N$ and the constants in their asymptotic
estimates are not needed as inputs. In the following construction,
any free rational choice subject to open bounds can, for example,
be made by enumeration. For an upper bound on a small positive
parameter we may try successive negative powers of two.
The bound on $\beta$ in part~(5) comes from the proof of
\cref{lem:pulse} in \cref{sec:pulse}. That proof starts at
$\beta=0$ and obtains a positive tolerance by continuity
before choosing $h_*$ and hence $J$.

\begin{construction}\label{con:parameters}
We start with the finite list of \cref{sec:machine}, including
the reader of $\vartheta$. Neither $h_*$ nor the program to be
encoded is part of this list.
\begin{claims}
\item With its Lipschitz bound $D_{\rm c}$ we take the gains
in \eqref{eq:gains}, then the copy counts as in
\cref{sec:updates}. In particular the $\inp$ count can be
taken greater than 20 times the total number of other copies.
Indeed each receiving copy uses at most two units from $\inp$
in absolute value before division and the reserved lags at
most double the sum, so \eqref{eq:isize} holds. Choose the
slots, $b,L,p$ and the reserved lags as in \cref{sec:calendar}.
With distinct $d_j$ as there, use $C_*$ twice the sum of
the absolute edge coefficients in \eqref{eq:psitable},
including the edge to the marker. Put $c_j=0$ for $j\in\inp$
when taking the maximum of the biases.
\item The finite tests after \cref{lem:window} and before
\cref{lem:rn} determine a common integer $h$ giving margins
and error tolerances $1/h$ for the limiting recursions.
Take $J_0$ larger than the first margin plus $2R_0$.
For $s_*=2/(5m)$ choose $\lambda$ to satisfy
\[
 (C_*+13n_*)\lambda<1/(2h),\quad C_*\lambda<0.005,\quad
 (C_*+2+\max_j c_j)\lambda<s_*/2,\quad J_0\lambda<0.01 .
\]
Require also $\lambda<s_*/4$ and the disjoint neighborhoods
after \eqref{eq:smallmessages}, with room for a small change
in $\delta$ from zero. Now $\eta$ and $H_*$ in
\cref{lem:silence} are fixed.
\item Choose $\kappa$, then $\delta$ so that
\[
 \begin{gathered}
  4\delta+4\kappa<1/(2h),\qquad
  2\delta+2\kappa<\min\{0.001\eta,\,0.001/(H_*+5R_0)\},\\
  0<\delta<\min\{10^{-4},\lambda/20\}
 \end{gathered}
\]
and \eqref{eq:smallcost} holds. There is room to do this by
first imposing the first line with $\delta=0$.
These bounds imply \eqref{eq:nominalerror} for $\kappa_0=2\kappa$,
\eqref{eq:backsizes} and the restrictions
\eqref{eq:kicksize}--\eqref{eq:afterkick} used later for a
single intervention.
\item Choose $d',\gamma$ as in \cref{lem:string}. With
the word supports and the bound on $\varepsilon$ for
their validity from \cref{sec:calibration}, and with $c_3$
from \cref{lem:bg}, take $\varepsilon$ small enough
for \eqref{eq:params}, $64(p+1)\varepsilon<1/4$ and
$10\kappa^2\varepsilon<c_3$. Test also the three rational
equations and probability bounds in \cref{sec:calibration}.
Their solvability for all sufficiently small $\varepsilon$
is proved there. This gives both transition matrices. We
fix the indices, rewards and common scaling as in
\cref{sec:recurrence}, using $\beta=0$ for the scaling.
\item Use the balls of \cref{sec:recurrence}, taking their
radius less than $\varepsilon\delta/2$. With this choice
fixed, \cref{lem:pulse} supplies a smaller ball and an upper
bound on $\beta$ for its use. Choose $h_*$ so that
$\lambda 2^{-h_*}$ is below both this bound and $\delta/20$.
This fixes $J$ in \eqref{eq:rescale}. The constant of
\cref{lem:strict} may depend on $J$.
\end{claims}
\end{construction}

Each choice up to and including the rewards serves the entire
range of \eqref{eq:budget}. The final restriction of that range
sets the scale of the budget input without changing a transition
or a reward.

\subsection{The two waiting times in the population}\label{sec:crossings}

We now compare a continuous run of the actual policy to
independent tests on disjoint time intervals. We need their
probabilities to relative error $o(1)$. In particular we must
account for attempts that begin in one interval and finish in
the next.

\subsubsection{Stopping at a real crossing}

Start in either $\Ap_i$. Allow a fixed initial time $t_{\rm in}$
covering the deterministic margins of \cref{sec:localization},
the table memory, and the time for exact agreement in
\cref{sec:recurrence}. From $\Ap_1$ call the full marker of
the initial site's orbit the primary, and keep its calendar
residue fixed. At the end of preparation we have the required
initial histories except on a set of probability $O(\exp(-c_7N))$.
This follows by continuity, \eqref{eq:innovation} over this
fixed time and the strict margins of $\pi$ and \eqref{eq:locked}.
The histories include a zero string in every residue from
$\Ap_0$, and from $\Ap_1$ a full primary string and zeros
elsewhere. Use the \hyperref[par:quiet]{history from silence}
for $\Ap_0$ and the \hyperref[par:opposite]{history opposite
a persistent marker} for $\Ap_1$, both in \cref{sec:ascent}.
In either case the rising residue starts silent. On the primary
a positive lock means $\lat_+=\zgate=1$ with
$\lat_-=\cnf=\alm=\fir=0$ as in \eqref{eq:locked}.
The strict gate conditions hold over any required fixed final
part of the preparation. We use
unconditional arrays from the beginning, adding the probability
of failed preparation only once.

Beginning with the next date, write $S_i$ for the number of
dates to the first actual upward crossing in a specified set
of residues. From $\Ap_0$ take all $L$ residues. From
$\Ap_1$ take only the residue opposite the primary. Thus
$t_{\rm in}+S_i$ is a stopping time in the observed process.
Let $\lambda_0=L,\lambda_1=1$. Write $x_t^{(i)}$ for the
corresponding reference trajectory, constant $\pi$ or the
specified phase of $\Horb_q$, with the time origin of the
original start.

\Cref{fig:windows} shows a block $[u,v]$ of $Lw_N$ dates.
For an interior first crossing from $\Ap_0$ we compare a
continuous run of \eqref{eq:table} with a test restarted from
zeros at $u$ on the same array. On the rising residue a
common string of $m$ consecutive zeros in the preceding $g_N$ samples
synchronizes the two runs. The proof shows when isolation
of the other residues gives agreement with the actual counts
from this string through the crossing. After $t_{\rm in}+S_i$
we use the original transition law given the observed history
and bound failures of subsequent isolation separately.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=.238cm,y=1cm,
    row/.style={anchor=east,inner sep=2pt},
    textbar/.style={text=black,fill=white,inner sep=2pt},
    winlimits/.style={|-|,armblue,line width=.95pt},
    guide/.style={densely dotted,black!55},
    endrange/.style={armrust,line width=1.05pt}]
\foreach \x/\s in {8/u,26/t,40/v}{
   \draw[guide] (\x,0) -- (\x,-2.35);
   \draw (\x,-.075) -- (\x,.075) node[above] {$\s$};
}
\node[row] at (-.7,0) {Date};
\draw[->] (-.2,0) -- (48.9,0);
\node[row] at (-.7,-.7) {Endpoint tests};
\node[row] at (-.7,-1.4) {Crossing date};
\foreach \x/\s in {8/u,40/v}{
   \draw[winlimits] (\x-8,-.7) -- node[textbar] {$\s\pm 8Lg_N$} (\x+8,-.7);
   \draw[endrange] (\x-6,-1.4) -- node[textbar] {$\s\pm 6Lg_N$} (\x+6,-1.4);
   \foreach \d in {-6,6}{\fill[armrust] (\x+\d,-1.4) circle[radius=1.65pt];}
}
\draw[dashed] (14,-1.4) -- node[textbar] {interior} (34,-1.4);
\node[row] at (-.7,-2.1) {Other residues};
\draw[winlimits,armteal,densely dashed] (6,-2.1) -- node[textbar]
   {isolation on $[u-2Lg_N,v+2Lg_N]$} (42,-2.1);
\node[row] at (-.7,-2.87) {Rising residue};
\draw[guide] (26,-2.35) -- (26,-2.87);
\draw[armblue,line width=2.7pt] (25,-2.87) -- (25.62,-2.87);
\node[anchor=east] at (24.8,-2.87) {$m$ common zeros in $g_N$ samples};
\fill (26,-2.87) circle[radius=2pt];
\draw[->,line width=.8pt] (26,-2.87) -- (30,-2.87)
   node[right] {law given the observed past};
\end{tikzpicture}
\caption{Test windows for $t=t_{\rm in}+S_0$ in the interior
(schematic). Each $\pm$ denotes a closed range, truncated
at the start of observation.}
\label{fig:windows}
\end{figure}

In part~(3) the first ascent history refers
to the bounds in \cref{sec:ascent} on the rising residue.
When a primary is present, the
\hyperref[par:opposite]{second history} also describes its gates.

\begin{proposition}\label{prop:wait}
Uniformly over the two starting regions on the grid and
$K/N\in J$, the following assertions hold.
\begin{claims}
\item For each fixed $h_{\max}>0$ there is a constant $c_7'>0$
such that, uniformly in $0\le h\le h_{\max}$,
\begin{equation}\label{eq:exp}
             \Prob_x(S_i>h\Twait)=\exp(-\lambda_i h)
                                           +O(\ee^{-c_7'N}).
\end{equation}
\item For each fixed $h>0$ there exists $C_7'>0$ such that
\begin{equation}\label{eq:marginal}
 \sup_{3Lg_N\le t\le h\Twait}
 \Prob_x\{S_i>t,\ \|M_{t_{\rm in}+t}-
              x_{t_{\rm in}+t}^{(i)}\|>C_7' N^{-1/4}\}=o(N^{-1/4}).
\end{equation}
\item Fix $C_7,h>0$. On $S_i\le h\Twait$, except on events of
total probability $O(\ee^{-c_7'N})$ for some $c_7'>0$, the crossing residue has the first
ascent history of \cref{sec:localization}. From $\Ap_0$ every
other residue is silent in $\Cblk$ for any fixed preceding
margin and through $C_7\log N$ further dates. From $\Ap_1$
the primary has a full preceding margin with its positive
lock, and all other residues outside the pair are silent.
\end{claims}
\end{proposition}

\begin{proof}
We couple continuous isolated trajectories to the policy and
also use shorter independent tests on the same array.
We first establish the coupling at the first passage, including
the isolation in part (3).

\partproof{1} In the designated residues run \eqref{eq:table}
from artificial zero strings, continuously from the first sample
after preparation. From $\Ap_1$ include a continuous primary
trajectory from a full string. Let $\widehat S_i$ be the first
upward crossing time among the zero starts. We work on a fixed
multiple of $\Twait$ with a further $O(Lw_N)$ margin. We can
discard overall probability $o(1)$ for initial failure,
irregularity, bad backgrounds or failure of \cref{lem:string}.

From $\Ap_0$, \eqref{eq:dominate} and monotonicity bound the
real counts above by the corresponding continuous isolated
counts, so $S_0\ge\widehat S_0$. From $\Ap_1$ the primary
and its opposite agree with their isolated counts up to and
including the first primary downward or opposite upward
crossing. Indeed the primary maintains activity above the
threshold until that date. By \cref{lem:silence} all other
residues outside this pair remain zero. Both $\fir$ effects
are absent by the \hyperref[par:opposite]{second history}
in \cref{sec:ascent}, so \eqref{eq:dominate} is equality.
This also justifies the assertions inductively up to the first
of the two real or isolated events.

Divide the dates after preparation into test intervals of
$Lw_N$ dates separated by gaps of $D'$ dates, a fixed multiple
of $L$ greater than $p+2$. At the start of each interval run
a new isolated test from zeros on each designated residue,
using exactly its $w_N$ samples within the interval. A test
succeeds if it gives an upward crossing. The tests in different
intervals are independent since even the preceding table
memories are disjoint. Within one interval each test succeeds
with probability $r_N$. Conditional on the background the
tests on different residues are independent, since only the
fresh coins of their own sample dates are used. On good
backgrounds each conditional probability is uniformly $o(1)$
by the first-positive-output bound in \cref{lem:rn}. Bad
backgrounds in one interval have probability $o(r_N)$.
Consequently any pair has joint success probability $o(r_N)$,
by conditioning and bounding one factor by $o(1)$. Thus the
probability of at least one success in an interval is
\begin{equation}\label{eq:trial}
                       \lambda_i r_N(1+o(1)).
\end{equation}

For a test block $[u,v]$ of $Lw_N$ dates the following
windows locate a potential first crossing at $t$. We truncate
each window at the start of observation.
\[
 \begin{array}{ll}
 u+6Lg_N<t<v-6Lg_N & \text{interior crossing},\\
 |t-e|\le6Lg_N,\quad e\in\{u,v\} & \text{test on }[e-8Lg_N,e+8Lg_N],\\
 {[u-2Lg_N,v+2Lg_N]} & \text{isolation on the other residues}.
 \end{array}
\]
Each success implies a crossing of a continuous trajectory
no later than the successful sample, by monotonicity. Conversely,
suppose a continuous zero start has its first crossing inside
a test interval more than $6Lg_N$ dates from both ends.
In its preceding $g_N$ samples there was a zero string by
\cref{lem:string}. The fresh test, which has been bounded
above by this continuous trajectory, agrees with it at the
end of the string and thereafter. Thus that interval has a
success.

We bound first crossings near the boundaries, including gaps.
Around each interval boundary take the dates within $8Lg_N$
of it, truncated at the start of observation. For any first
crossing within $6Lg_N$ there is a successful test from
a zero string at the start of the larger window. The preceding
$g_N$ samples supply a zero string, or the original initialization
suffices. The fixed gaps are covered for large $N$. The number
of windows is $O(1/r_N)$ and the probability per residue and
window is $O(g_N r_N/w_N)$ by \cref{lem:pack}. This gives
total probability $o(1)$. The same covering argument with
maximal starts applies to the first downward passage of the
primary, both in the interiors and near the boundaries.
Its entire probability is $O(r_N(N-K)/r_N(K))+o(1)=o(1)$
by \cref{lem:strict}.

We conclude that the first successful interval determines
$\widehat S_i$ up to an error of at most $Lw_N+D'$ outside
an event of probability $o(1)$ on the indicated horizon.
By independence and \eqref{eq:trial}, the probability of no
such interval by $h\Twait$ tends to $\exp(-\lambda_i h)$.
Indeed the number of complete intervals is $(h+o(1))/r_N$.
The last incomplete interval has success probability $O(r_N)$.

It remains to check that a first isolated ascent from
$\Ap_0$ is realized by the actual policy. For each interval
and each successful test in it enlarge the interval on both
sides by $2Lg_N$ dates. Impose \eqref{eq:ordinary} on every
\emph{other} residue over this enlarged interval, starting
no earlier than observation. Conditional on the background
and the tested residue's coins, the probability of failure
is uniformly $o(1)$. Hence the probability of a specified
success together with such a failure is $r_N o(1)$. Summing
over $O(1/r_N)$ intervals and at most $L$ choices still costs
$o(1)$. We use this same assertion from $\Ap_1$.

At $\widehat S_i$ away from the boundary, every other continuous
trajectory being used has attained its initial endpoint string
during the first $g_N$ samples of that interval. This follows
from \cref{lem:string} and the absence of earlier crossings.
Ordinary errors retain these endpoints, by
\eqref{eq:driftdown}--\eqref{eq:driftup}. From $\Ap_0$
the other real residues are then zero by domination. On the
crossing residue an isolated zero string in the preceding
$g_N$ samples is also a real zero string. By then all other
residues have been silent for more than the required margin.
Until the crossing no aligned $\fir$ term is possible by
the \hyperref[par:quiet]{first history} in \cref{sec:ascent}.
Thus from the end of this string \eqref{eq:dominate} is
equality, up to and including the crossing. We have
$S_0=\widehat S_0$. For $\Ap_1$ equality has already been
proved in the absence of a primary descent.

All errors in this argument are exponentially small, uniformly
on bounded ranges of $h$. Indeed the conditional bound in
\cref{lem:rn}, the exception to \eqref{eq:ordinary} on a
fixed multiple of $Lw_N$ dates and the background failure
divided by $r_N$ are $O(\ee^{-cN})$ for some $c>0$, by
\eqref{eq:hoeff} and \eqref{eq:boundsr}. This gives that
rate for the relative error in \eqref{eq:trial} and the
sum of enlarged-interval exceptions. For primary descents
use \cref{lem:strict}. For missing endpoint strings use
the end of the proof of \cref{lem:string}, where the
conditional failure bound is doubly exponential before the
union bound and the background error is exponentially small.
Boundary tests and unfinished intervals have exponentially
small errors since $g_N/w_N$ and $r_N$ do. For $k$ complete tests up to $h\Twait$,
$|k r_N-h|=O(1/w_N+r_N)$ due to the fixed gaps.
Taking logarithms of the no-success probability over $k$
intervals now gives \eqref{eq:exp}, decreasing the positive
constant in the exponent as necessary.

\partproof{2} For each deterministic $t$ in the stated range
use the last $2Lg_N$ dates before $t_{\rm in}+t$. With
probability $1-o(1)$ they satisfy \eqref{eq:ordinary} on
all residues. No union over $t$ is required. On $S_i>t$
we may exclude earlier isolated crossings in the zero starts
and a primary descent, by part (1) and its coupling. In the
first $g_N$ samples of this short stretch every continuous
trajectory attains its initial string. These strings persist.
For the real process this gives silence everywhere from
$\Ap_0$, and the full primary with all other residues silent
from $\Ap_1$.

To pass from these actions to states, use \eqref{eq:innovation}
over a fixed final number of dates, taking the maximum
innovation norm at most $N^{-1/4}$ with exceptional
probability $O(\exp(-c\sqrt N))$. In the first case
all responsive amounts are zero after the memory expires.
In the second the primary retains full power and lock with
zero alarm. With the full marker pattern the readings of
$\inp$ approach their prescribed values, and all strict
clips agree with \eqref{eq:locked} after a fixed further
margin by \eqref{eq:slots}. By the Lipschitz equations
over this fixed memory, all actual controller amounts are
within $O(N^{-1/4})$ of the prescribed ones. Apply
\eqref{eq:lift} over the last $p+1$ dates. The probabilities
of failures before this fixed segment are exponentially small
by the estimates of part (1) and the union bound for
\eqref{eq:ordinary} on $2Lg_N$ dates. The bounds do not
depend on $t$, proving \eqref{eq:marginal}.

\partproof{3} The enlarged interval and endpoint strings
in part (1) give the preceding isolation. The two histories
in \cref{sec:ascent} give the same bounds on the rising
residue, with the \hyperref[par:opposite]{second history}
also specifying the primary when present. From $\Ap_0$ the other isolated zero
strings remain zero by \eqref{eq:ordinary} and the same upper
comparison holds for the actual counts after the crossing.
The enlarged interval covers $C_7\log N$ further dates.
The bounds at the crossing itself, including recent values
in $[0.63,0.67]$, extend over $p+3$ further dates on
regularity by \cref{sec:ascent}.
\end{proof}

\subsubsection{A crossing opposite the primary}

The outcome from $\Ap_1$ does not require the fluctuation
comparison. Full power on two opposite markers activates
both alarms. We state the result for the post-crossing time
used in the stationary argument.

\begin{lemma}\label{lem:challenge}
Let $b_N\to\infty$ be integer with $b_N=O(\log N)$ and put
$t_1=t_{\rm in}+S_1$. Uniformly for starts in $\Ap_1$ and
$K/N\in J$,
\begin{equation}\label{eq:challenge}
 \Prob_x\{S_1\le\lceil\Twait\rceil,\ M_{t_1+b_N}\notin\Ap_0\}
                                               =o(N^{-1/4}).
\end{equation}
\end{lemma}

\begin{proof}
Use the histories and error bounds of \cref{prop:wait}. At
the real stopping date $t_1$, by \eqref{eq:innovation} the
next $b_N$ innovations have maximum norm at most
$N^{-1/4}$ with exceptional probability $O(\exp(-c\sqrt N))$,
uniformly
in the observed past. We intersect these events using their
individual failure bounds. In particular we do not condition
the innovation law on any future table variables.
By \eqref{eq:noise} all errors are ordinary after $p+2$
more dates. During this initial memory the ascending marker
stays in $[0.63,0.67]$, by \cref{lem:window}. The primary
is still full by \eqref{eq:ordinary} on the other residues
in the enlarged interval of \cref{prop:wait}. All residues
outside the pair stay zero by \cref{lem:silence}, and later
by \eqref{eq:upper} once errors are ordinary.

Until the ascending power first reaches $0.4$ on average,
neither conflict detector can turn on. Its two inputs sum
to at most $8(1+0.4)<14$. The negative latch is zero on
the primary by suppression, and on the ascending side by
the delays of power and \eqref{eq:latches}. Both alarms
remain zero. The ascending marker must reach this power
threshold in bounded time. Otherwise it continues to rise
by \eqref{eq:driftup}, reaches full capacity and has
$\extg=1$ with a strict margin after the $2m$ sample average
in \eqref{eq:bases} fills. With the small preclip error
of \eqref{eq:nominalerror} this gives power at least $0.4$
at the next update.

All power copies on the new side are then 1 within one
more period. Over the next fixed number of periods needed
for the cross inputs both marker levels stay above $0.6$
by \cref{lem:window}. Thus both conflict detectors, then
both alarms and outputs $\fir$, reach 1, even if a latch
changes in the meantime. Each alarm sustains itself while
its own marker stays above $0.35$, since $H_n=1$ there
regardless of the opposite level. By \eqref{eq:clear} and
then \eqref{eq:driftdown}, the two markers reach zero strings
within a fixed time. They remain zero, and \eqref{eq:lift}
with the innovation bound gives \eqref{eq:challenge}.
\end{proof}

For a first crossing from $\Ap_0$ there is no second full
power. Its outcome will depend on fluctuations accumulated
over a number of periods of order $\log N$.

\section{The probability of entering the costly cycle}\label{app:test}

We analyze a crossing out of $\Ap_0$. The comparison
in \cref{sec:mechanism} requires three estimates. We
locate the time of comparison, obtain the joint law of the
two sums at that time and relate the sign of the comparison
to the destination of the count process.

\subsection{The comparison window after a first ascent}
\label{sec:competition}

Let $t_0=t_{\rm in}+S_0$. In \cref{app:test} use
the conditional law given
\begin{equation}\label{eq:visit}
             \mathcal V_N=\{S_0\le\lceil\Twait\rceil\}.
\end{equation}
Its probability tends to $1-\ee^{-L}>0$. Thus we may discard
events of unconditional probability $o(1)$. Since
$\mathcal V_N$ is known at the real stopping date $t_0$,
the conditional laws of subsequent innovations given their
observed past are the original ones. In particular, when
we use the isolation estimate in \cref{prop:wait}\textup{(3)},
we charge the probability of failure separately. We never
condition these innovations on future entries of the
auxiliary array.

Use date $t_0$ as period zero of the ascending marker and
index its slots by $t_0+nL+r_j$. With
$\sigma,n_N,b_N$ from \eqref{eq:mainwindow}, write
\begin{equation}\label{eq:logtimes}
      t_N=\lfloor\log_R(1/\sigma)\rfloor,\qquad b_N=2Lt_N .
\end{equation}
Here $n_N,t_N$ count periods and $b_N$ counts raw dates.
When $\clok$ has order $\sigma R^n$ and $\weight$ has order
$2^{-n}$, their relative size changes near $n_N$. We have
\begin{equation}\label{eq:scales}
 1\le t_N/n_N=O(1),\qquad
 \sigma n_N^a=o(2^{-t_N})\quad\text{for every fixed }a>0 .
\end{equation}
All estimates through $b_N$ use \cref{prop:wait}\textup{(3)}
with a sufficiently large fixed multiple of $\log N$.

\subsubsection{Initialization before the comparison}

For now use the nominal clipped readings $z_{j,n}$ of
\cref{sec:calendar}, with group symbols for their averages.
Let $\tau_{\rm b}$ be the first period $n\ge0$ with
$\max(\lat_{+,n},\lat_{-,n})>0.05$, taking infinity if
necessary. Until and including this period $\zgate=0$.
When both latches were small in the preceding periods,
$\alm$ and $\fir$ are zero by \eqref{eq:control}, because
the opposite is silent. We use the
\hyperref[par:quiet]{ascent from silence} in \cref{sec:ascent}
and the preclip error margin whenever $H_n=1$.
We next establish that this regime lasts long enough for the
comparison to begin.

Write $e_N=\sigma n_N^{1/4}$. By \eqref{eq:innovation} and
\eqref{eq:logtimes}, with probability tending to one
\begin{equation}\label{eq:smallinnov}
            \max_{1\le j\le b_N}\norm{\zeta_{t_0+j}}\le e_N .
\end{equation}
After the initial memory, on a single rising marker with
$H_n=H_{n-1}=1$, the nominal preclip errors relative to the
intended equations are then $O(e_N)$ by
\eqref{eq:noise}, \eqref{eq:input} and \eqref{eq:slots}, using zero opposite
activity. We give the details of the startup to rule out
memory of larger errors at the rare crossing.

\begin{lemma}\label{lem:startup}
For every fixed $k$, $\Prob(\tau_{\rm b}\le k)\to0$.
There is a fixed integer $n_c$ such that the following
properties hold simultaneously with probability tending
to one.
\begin{claims}
\item The first period $n_0$ with $\ppp\ge0.4$ occurs by
$n_c-25$. The power copies are all 1 from period $n_0+1$
up to $\min(\tau_{\rm b},t_N)$. From $n_c$ in this range
the marker is full, including a preceding memory of full
marker samples, the readiness delays are 1 and $\extg=1$.
\item For $n_0+2\le n\le\min(\tau_{\rm b},t_N)$,
\begin{equation}\label{eq:weight}
           c_8 2^{-n}\le\weight_n\le C_8 2^{-n}
\end{equation}
with fixed $c_8,C_8>0$. Through this range the working
values in \cref{lem:program} differ from their ideal ones
at the observed starting power by $o(2^{-t_N})$ uniformly.
\end{claims}
\end{lemma}

\begin{proof}
\partproof{1} On the retained histories of \cref{prop:wait},
$H_n=1$ at the crossing and all other residues are silent.
The recent levels stay in $[0.63,0.67]$ through at least
$3p+3L$ further dates by \cref{lem:window}, whose length
is $40(p+2)$. Thus all aligned gates apart from $\inp$
remain zero through the expiry of the memory in
\eqref{eq:noise} and of the previous $\inp$ input in
\eqref{eq:slots}. Indeed the pre-crossing proof with upper
level $0.70$ still applies. All subsequent nominal updates
with full $H_n,H_{n-1}$ have errors at most $C_9e_N$,
including the fraction of each current width by which the
actual readings may differ from their nominal values.

As long as power has not reached $0.4$, its first delay is
zero. Neither latch can start by \eqref{eq:latches}, and
$\clok$ and the working computation stay zero with strict
margins. The variable $\weight$ can be positive during this
part. In the absence of firing the marker rises under
\eqref{eq:driftup} from recent values above $0.62$. Thus
it reaches full capacity, and then $\extg$ reaches 1 after
the averaging delay in \eqref{eq:bases}, unless power has
already reached $0.4$. This proves a fixed bound on $n_0$.
The copy margin in \cref{sec:updates} gives full power
from $n_0+1$ onward as long as $H_n=1$.

Each $\rdy_i$ is zero before $n_0+i$, possibly fractional
there, and 1 from $n_0+i+1$ onward. At $n_0+2$ the variable
$\weight$ is 1 since the preceding power is 1 and $\rdy_4$
is still zero. It stays 1 up to the first update using the
possibly fractional $\rdy_4$, which gives at least
$1/2-O(e_N)$. Thereafter the recursion is halving with
$O(e_N)$ errors until suppression. In any fixed number of
periods $\clok$ remains $O(e_N)$ with a constant depending
on that number since its initial value is zero. Until the
first possible positive $\rdy_{20}$, the latch input has
a strictly negative margin. By that time the three layers of
\eqref{eq:comparison} use fully powered readings from dates
on which $\weight$ is bounded below over the fixed horizon.
Therefore $\widetilde l_\pm$ are negative with a strict
margin for every remaining update on that horizon, by
$\clok-\weight<0$ and the $O(e_N)$ errors. Hence both
latches stay zero over any fixed number of periods for all
large $N$ on these events. This reasoning applies up to a
first possible violation. Without a latch there is no alarm
or firing, so \eqref{eq:driftup} keeps the marker full after
ascent. Take $n_c$ large enough for the indicated full and
readiness histories. We may increase it by fixed amounts.

\partproof{2} The halving recursion has accumulated absolute
error $O(e_N)$ by a geometric sum. By \eqref{eq:scales}
this proves \eqref{eq:weight}, allowing the bounded shift of
$n_0$. For the computation compare with the ideal powered
start using exactly the nominal average $\ppp_{n_0}$. Below
the power threshold all working values are zero, and
$\inp$ has its correct value up to $O(e_N)$ by the time it
is used. After the possible first fractional delay the power
is exactly 1. No computation row uses $\clok$. Iterating the
Lipschitz bound of \cref{lem:program}\textup{(3)}
and summing the geometric error bound, the error
through any period $n\le\min(\tau_{\rm b},t_N)$ is bounded by
\[
                 C_{10}e_N D_{\rm c}^{t_N+2}=o(2^{-t_N})
\]
using \eqref{eq:gains}. The estimate includes the delay and
output wires. Suppression has not yet occurred.
\end{proof}

\subsubsection{Amplification of the clock}

The upper bound on $\clok$ uses a geometrically discounted
error estimate. For a lower bound the clock can start at
different dates from noise in different copies. We control
its start without conditioning on later success of the
comparison.

\begin{lemma}\label{lem:clock}
For each $\eta_0>0$ there are constants $c_{11},C_{11}>0$
and a fixed $n_{11}\ge n_c$ such that, except for probability
at most $\eta_0+o(1)$, for
$n_{11}\le n\le\min(\tau_{\rm b},t_N)$ every nominal clock
copy is between
\begin{equation}\label{eq:clockbounds}
               \min(1,c_{11}\sigma R^n)
                          \quad\text{and}\quad C_{11}\sigma R^n .
\end{equation}
The upper bound holds also before $n_{11}$.
\end{lemma}

\begin{proof}
For the upper bound, with arbitrarily high probability
the errors on clock updates after the initial memory
are at most $C_{12}(1+n)\sigma$ simultaneously. Use
\eqref{eq:noise}, \eqref{eq:slots} and sum the tails
in \eqref{eq:innovation} over periods, choosing $C_{12}$
large. Before that memory expires the clock is zero.
Since $\ppp\le1$ and $\zgate=0$, iteration of the upper
bound using $\sum_{n\ge0}(1+n)R^{-n}<\infty$ gives the
right endpoint in \eqref{eq:clockbounds}.

For the lower bound take a large fixed $B_0$. Starting after
$n_c$ use successive disjoint blocks of fixed length in
periods, long enough to cover the memories in \eqref{eq:noise}
and the previous $\inp$ term. For each block use the uniform
ball probability after \eqref{eq:cov} and the bound on
residual errors after \eqref{eq:noise}. Take zero
centers except at the clock slots of its final period, where
the prescribed centers for $\sqrt N\zeta$ are
\[
             2B_0\varepsilon\lambda(e_{\rm h}-e_{\rm l}).
\]
For sufficiently small fixed ball radii, on the regime of
\cref{lem:startup} this gives a positive preclip error at
least $B_0\sigma$ in every clock copy in that period.
No prescribed center has a delayed effect on scalar errors.
Conditional on the true past at the beginning of any block
the probability of its prescription is at least a fixed
positive number for large $N$. Thus a fixed number of trials
suffices to obtain one success except with any prescribed
small probability. At the end of the first successful block,
say in period $j$, each clock copy is at least $B_0\sigma$.
By \cref{lem:startup}, we may exclude with probability $o(1)$
any decision during this fixed number of trials.

Conditional on the observed past at this first success,
the subsequent preclip errors while the regime continues
are bounded simultaneously by
\begin{equation}\label{eq:clocktail}
       (B_0/8)\sigma R^{l/2}\qquad\text{in period }j+l,\ l\ge1
\end{equation}
up to $t_N$, with arbitrarily small failure probability if
$B_0$ was large enough. Indeed the residuals from the last
block have magnitude at most a fixed constant times the ball
radius times $\sigma$. The new innovations have conditional
tail bounds \eqref{eq:innovation}, giving a total exception
bounded by $C_{13}\sum_{l\ge1}\exp(-c_{13}B_0^2 R^l)$,
with adjusted constants for the finite delays. This use of
the stopping property is at the first successful block, with
no condition on later trials.

Every excluding average is at least the current minimum.
Starting at $B_0\sigma$, the minimum therefore grows by
a factor at least $R$ before errors and clipping. The sum
of the errors in \eqref{eq:clocktail} discounted by $R^{-l}$
is less than $B_0\sigma/2$. Once all copies reach 1 they
remain there under \eqref{eq:smallinnov}. Taking $n_{11}$
at the end of the allotted trials and $c_{11}$ small enough
proves the assertion. We allocate the total error $\eta_0$
among the upper estimate, the trials and the subsequent
tails.
\end{proof}

The clock estimate locates the first possible comparison and
an interval on which the outcome can grow.

\begin{corollary}\label{cor:window}
For each $\eta_0>0$ there is a fixed integer $k_0$ such that
with probability at least $1-\eta_0-o(1)$ both latches
are zero through $n_N-k_0$. For
$n_N+k_0\le n\le\min(\tau_{\rm b},t_N)$,
\begin{equation}\label{eq:open}
             \clok_n-\weight_n\ge c_{14}\,2^{-n_N}
\end{equation}
with a positive constant depending on $k_0$. In particular,
for $\hat n=n_N-\lceil\sqrt{n_N}\rceil$,
$\Prob(\tau_{\rm b}\le\hat n)\to0$.
\end{corollary}

\begin{proof}
By \eqref{eq:mainwindow},
$(2R)^{-1}<\sigma(2R)^{n_N}\le1$.
The upper estimate in \eqref{eq:clockbounds} and
\eqref{eq:weight} imply $\clok_n\le\weight_n/2$ through
$n_N-k_0$ from the end of startup, for $k_0$ sufficiently
large. The latch inputs are then strictly negative, since
$\weight_n\gg e_N$ even after allowing three periods for
\eqref{eq:comparison}. Before this comparison is available
use the readiness bounds in \cref{lem:startup}. This argument
through a first possible nonzero latch proves the asserted
zero values. Starting at $n_N+k_0$, the lower bound in
\eqref{eq:clockbounds} is at least twice the upper bound in
\eqref{eq:weight}, after increasing $k_0$, with a difference
bounded below as in \eqref{eq:open}. The conclusion at
$\hat n$ follows by letting $\eta_0$ decrease to zero.
\end{proof}

\subsection{The two accumulated fluctuations}\label{sec:fluctuations}

We next calculate the distribution seen by the comparison
in \eqref{eq:comparison}. Its scale is
\begin{equation}\label{eq:tscale}
                         a_N=\sigma n_N^{3/2}.
\end{equation}
The first difference in \eqref{eq:signed} sums centered
fluctuations at scale $\sigma$. The last difference sums
selected values of this first sum. For the first summation,
a per-period bound of order $\sigma$ on the error would be
too large. We need the exact centered error, including the
fluctuations in controller widths.

\subsubsection{An exact increment formula}

For a physical gate $j$ let $G_j$ be the indicator row of
$\Hblk$ and the $\Dblk$ states from the top down to and
including the width interval of $j$. We use $j$ also for
that controller state. At date $t=t_0+nL+r_j$ the nominal
reading $z_{j,n}=[(y_t-l_j)/\lambda]$ in \eqref{eq:ramps}
uses the prescribed interval boundaries. The actual
reading $X_{j,n}$ is the passive mass in state $j$
divided by the nominal mass $\varepsilon\lambda$.
Clipping the observed prefix excess at the observed
state mass gives
\begin{equation}\label{eq:actual}
 X_{j,n}=\clb{\frac{G_j M_t-q}{\varepsilon\lambda}}
                   {1+\zeta_t(j)/(\varepsilon\lambda)}.
\end{equation}
Here $M_t(j)=\varepsilon\lambda+\zeta_t(j)$. In the subsequent
stochastic calculations $u_{i,n}^*,g_{i,n}^*,
t_{i,n}^*$ denote differences of the two corresponding
averages of these \emph{actual} readings in \eqref{eq:signed}.
Their nominal counterparts differ by $O(e_N)$ under
\eqref{eq:smallinnov} since the width errors are of this
order. Other group symbols continue to denote nominal averages.

We write the exact preclip at a first summation gate $j$
after the full marker history has been established. For
$a\in\Cblk$ write $\phi'_{k,a}$ for the slope on its interval,
and $e_a$ for the state unit vector. Define rows
\begin{equation}\label{eq:filter}
 \begin{split}
   D_{j,0}&=G_j,\\
   D_{j,k}&=H Q^k+\ind_{\{r_j-k\equiv0\bmod L\}}
                    \sum_{a\in\Cblk}\phi'_{k,a}e_a\trans
                                         \qquad(1\le k\le p),\\
   \mathcal E_{j,n}&=\sum_{k=0}^p D_{j,k}\zeta_{t_0+nL+r_j-k}.
 \end{split}
\end{equation}
For $j$ in any group $\firstint_i^\pm$ let $a_j$ be the
two-dimensional column equal to the $i$th coordinate vector
times the sign, divided by the number of copies in that
sign group. Index the two coordinates by 0 and 1. Denote the
set of these slots by $\mathcal U$.

\begin{lemma}\label{lem:increment}
On the full single-marker history of \cref{lem:startup}
from $n_c$ through $\min(\tau_{\rm b},t_N)$, the preclip
in \eqref{eq:actual} for $j\in\mathcal U$ is
\begin{equation}\label{eq:actualinput}
  \sum_i a'_{ji}X_{i,n-1}-c_j+1/2-\beta/\lambda
                         +\mathcal E_{j,n}/(\varepsilon\lambda).
\end{equation}
If all the first summation gates are interior at period $n$,
the two-dimensional vector $u_n^*=(u_{0,n}^*,u_{1,n}^*)\trans$
satisfies
\begin{equation}\label{eq:un}
 u_n^*=u_{n-1}^*+\nu_n,\qquad
 \nu_n=\frac1{\varepsilon\lambda}
                         \sum_{j\in\mathcal U}a_j\mathcal E_{j,n}.
\end{equation}
\end{lemma}

\begin{proof}
Expand $G_j M_t$ by \eqref{eq:lift}. At positive lags the
$\Dblk$ part of $G_j$ annihilates $Q^k\zeta_{t-k}$ since
all controller rows of $Q$ are constant across columns.
Controller action differences have zero controller coordinates.
The $\Cblk$ actions are full at every marker in the memory
and zero elsewhere. Their nominal contribution to $G_j M_t$
is $\varepsilon d_j$, since $j$ is not external. The error
in each such controller mass is $\zeta_{t-k}(a)$ exactly,
giving the second term of $D_{j,k}$. For the $\Dblk$
contributions only the aligned edges into $j$ are possible,
by \eqref{eq:lags} and the single-marker history. Each uses
the actual passive mass $\varepsilon\lambda X_{i,n-1}$,
including all earlier width errors. No cross edge ends at
a gate of $\mathcal U$. Finally
$G_j\pi-q=\varepsilon(A-l_j)$, and \eqref{eq:ramps} gives
\eqref{eq:actualinput}.

In the interior take averages within each sign and subtract.
The common terms, including the extra $-\inp$, have identical
averages. The suppression input $\zgate$ is zero even for
actual counts, since the preceding positive latch was at most
$0.05$ and its output to $\zgate$ has a strict negative margin. Each excluding average gives
the full group average after averaging over its receivers.
The first row of \eqref{eq:signed} thus gives exactly
\eqref{eq:un}.
\end{proof}

\subsubsection{Interior summation and the transmitted terms}

We now check the interior condition over the required time
interval. In the rest of the proof, uniform probability bounds
refer to \eqref{eq:visit} and $K/N$ in any compact subset of
$J\setminus\xi^{-1}(B_{\xi})$, unless specified otherwise.
Write $n_{\rm end}=\min(\tau_{\rm b},t_N)$.

\begin{lemma}\label{lem:sumbounds}
With probability tending to one, for $n_c<n\le n_{\rm end}$
the $\firstint$ and $\lastint$ copies are interior. The estimates below hold on this interval, with $n_c$
also included in the two maxima.
\begin{align}
 \max_n |u_{i,n}^*|&=O_{\Prob}(\sigma\sqrt{n_N}),&
 \max_n |t_{i,n}^*|&=O_{\Prob}(a_N),                      \label{eq:maxsum}\\
       t_{i,n}^*&=t_{i,n-1}^*+g_{i,n-1}^*+O(e_N),&
              |g_{i,n}^*|&\le |u_{i,n-1}^*|+O(e_N).
                                                               \label{eq:tu}
\end{align}
There are deterministic choices $i(k)$, depending on the
quota and $N$, such that except on $o(n_N)$ periods $k$
in $[n_c,n_{\rm end}-1]$,
\begin{equation}\label{eq:gu}
           g_{i,k+1}^*=\ind_{\{i(k)=i\}} u_{i,k}^*+O(e_N).
\end{equation}
On $1\le k\le\hat n$ their prefix discrepancies as in
\eqref{eq:freq} are $o(n_N)$ with fractions
\begin{equation}\label{eq:fractions}
       p_{1,N}'=h_{s_N}(e(\xi(q))),\qquad p_{0,N}'=1-p_{1,N}'.
\end{equation}
\end{lemma}

\begin{proof}
We first check interiority by absolute bounds and then use
centering for the sharper estimates. Work on the startup and
small innovation events. For every group in \eqref{eq:signed}
the range of the copies is $O(e_N)$ throughout the powered
part. In nominal variables its next range is at most
$1/4$ of its current range plus $O(e_N)$, since only
self-exclusion can distinguish the inputs apart from
preclip errors. The same bound on the range follows for
actual variables by \eqref{eq:actual}. The groups start at
zero, and large errors from the crossing have expired before
power is available.

In each sign pair the two inputs before clipping have the
same central value and opposite half differences, up to
$O(e_N)$ including the replacement of any excluding average.
By the Lipschitz bound for clipping this gives, even with
a lower clip,
\[
 |u_{i,n}^*|\le |u_{i,n-1}^*|+C_{15}e_N,\qquad
 |g_{i,n}^*|\le |u_{i,n-1}^*|+C_{15}e_N,\qquad
 |t_{i,n}^*|\le |t_{i,n-1}^*|+|g_{i,n-1}^*|+C_{15}e_N .
\]
Thus these differences are $O(e_N)$ at $n_c$, and
$O(n_N^2 e_N)$ through $n_{\rm end}$. The latter is
$o(2^{-t_N})$ by \eqref{eq:scales}. The centers of the
first and last pairs after $n_c$ are $\weight_{n-1}/4$
up to $O(e_N)$ and the upper clips are $1+O(e_N)$.
By \eqref{eq:weight} both pairs are interior, proving
\eqref{eq:tu} and permitting \eqref{eq:un}.

The variables $\nu_n$ in \eqref{eq:un} are defined by the
filter on all paths after $n_c$, even when they cease to
describe the first pair. For any fixed $j,k$ in
\eqref{eq:filter} the partial sums over periods of the
indicated innovations are martingales in the observed
filtration at their successive dates. All these dates are
after $t_0$. Their maximum partial sums through $t_N$ are
$O_{\Prob}(\sigma\sqrt{n_N})$ by \eqref{eq:cov} and the
second-moment maximal inequality. There are finitely many
terms in the filter. This proves the first maximum bound in
\eqref{eq:maxsum} and \eqref{eq:tu} gives the second.

For the transmission statement use \cref{lem:program} at
horizon $t_N$, allowing all the bounded starting offsets.
By \cref{lem:startup} the nominal output errors are
$o(2^{-t_N})$. At a nonexceptional date with $k$ sufficiently
large the designated output is greater than $2\weight_k$,
since $2^{-1/d}>1/2$. The other output is $o(\weight_k)$.
In the second row of \eqref{eq:signed} the designated pair
is therefore interior and the other pair has strictly negative
preclips, by the preceding absolute bounds. This proves
\eqref{eq:gu}, allowing a fixed initial exception. The same
choice of $i(k)$ applies to every fractional start. Assign
any deterministic values on exceptional dates. Since
$t_N$ and $n_N$ are proportional to $\log N$ up to bounded
factors, the indices $\lfloor\sqrt{\log_2 t_N}\rfloor$ and
$s_N$ differ by $O(1)$. Equations \eqref{eq:speed} and
\eqref{eq:freq} give the last assertion.
\end{proof}

\subsubsection{The covariance along an intermediate periodic orbit}

An intermediate orbit will specify the conditional variances
in the comparison. Use a single full marker with
\begin{equation}\label{eq:quiet}
 \begin{gathered}
 \extg=\ppp=\rdy_i=1,\qquad
 \inp=1/2-\beta/\lambda,\qquad \tape=\beta/\lambda,\\
 \weight=\clok=\lat_+=\lat_-=\zgate=\alm=\fir=\cnf=0 .
 \end{gathered}
\end{equation}
The signed pairs and comparison wires are zero, as are all
returned computing values, injections and outputs. The
nonreturning wires take their constant values, including
the delays of the switch. In particular \eqref{eq:load} in
\cref{sec:machine} has zero input from the start pulses and
zero output. This is consistent with the updates, including
the lower clips at zero. Reconstruct the $L$ states
$x^{\rm o}_r(q)$, $0\le r<L$, as for \eqref{eq:locked}, taking
the marker as residue 0. Define
\begin{equation}\label{eq:sumcov}
 \begin{split}
 A_r&=\sum_{j\in\mathcal U}
      \sum_{\substack{0\le k\le p\\ r_j-k\equiv r\bmod L}}
                                       a_jD_{j,k},\\
 \Gamma_r^{\rm o}(q)&=\Gamma_q(x^{\rm o}_{r-1\bmod L}(q)),\\
 S(q)&=\sum_{r=0}^{L-1}A_r\Gamma_r^{\rm o}(q)A_r\trans,\qquad
 \Sigma(q)=\frac{S(q)}{3(\varepsilon\lambda)^2}.
 \end{split}
\end{equation}
In $A_r$ we collect all terms of the first summation to
which an innovation at residue $r$ contributes, including
its uses in later periods. The predecessor in
$\Gamma_r^{\rm o}$ is the phase of the action producing
that innovation.

The matrix $\Sigma(q)$ is positive definite. In fact,
\[
 A_{r_j}(e_{\rm h}-e_{\rm l})=a_j\qquad(j\in\mathcal U)
\]
by \eqref{eq:filter}. All positive-lag terms vanish on this
direction and the slots are distinct. Since the $a_j$ span
the plane and each row covariance mixture in \eqref{eq:sumcov}
is positive on the zero-sum subspace, the conclusion follows.
In \cref{sec:calibration} we choose the word laws so that
\begin{equation}\label{eq:common}
                      \Sigma(q)=\Sigma\qquad(q\in J)
\end{equation}
for one rational matrix. This choice will permit the same
inverse function in \eqref{eq:profile} over an entire
budget interval.

We use this orbit at deterministic periods $j_N\to\infty$
with $j_N\le\hat n$, before the comparison starts with high
probability by \cref{cor:window}. No rate of approach is needed.

\begin{lemma}\label{lem:middle}
For every deterministic sequence of period numbers
$j_N\to\infty$, $j_N\le\hat n$, the distance of each state
of period $j_N$ from the corresponding $x_r^{\rm o}(q)$
tends to zero in probability under \eqref{eq:visit}.
\end{lemma}

\begin{proof}
Use \cref{lem:startup,lem:clock,cor:window}. The full marker
history, power and readiness hold, the latches are zero
and the clock tends to zero since $\sigma R^{\hat n}\to0$.
The same is true over any fixed preceding memory. The
variable $\weight$ tends to zero. The computing values
converge to the constants in \eqref{eq:quiet} and its
description by \cref{sec:machine}. Indeed the injections
have ceased, the scale halves every $d$
periods and all returned values are bounded by it on the
ideal calculation. The absolute errors tend to zero by
\cref{lem:startup}. The signed readings tend to zero by
\cref{lem:sumbounds} and \eqref{eq:signed}, and so do the
comparison wires. Thus at slots the preclips converge to the
prescribed ones. This gives all controller amounts by
continuity, including the effects at other intervals at the
same slots. At the remaining dates only these known sources
enter \eqref{eq:delay}. Use \eqref{eq:lift} and
\eqref{eq:smallinnov} for the state vectors.
\end{proof}

\subsubsection{A weighted sum of martingale differences}

We prove convergence along subsequences on which the
deterministic fractions in \eqref{eq:fractions} converge. This will also handle programs whose
targets do not have an ordinary limit.

\begin{proposition}\label{prop:normal}
Assume \eqref{eq:common} and take any sequence as in
\cref{lem:sumbounds} with $p'_{1,N}\to u\in[0,1]$.
Under \eqref{eq:visit},
\begin{equation}\label{eq:normal}
          a_N^{-1}(t_{0,\hat n}^*,t_{1,\hat n}^*)
                   \ \Longrightarrow\ ((1-u)Z_0,uZ_1)
\end{equation}
with $Z$ as in \eqref{eq:profile}. For each fixed integer $k$
the change in either coordinate from $\hat n$ to any date
between $\hat n$ and $\min(n_N+k,n_{\rm end})$ is
$o_{\Prob}(a_N)$ before division.
\end{proposition}

\begin{proof}
First collect the weights given by the computing outputs.
Then combine all terms multiplying a single innovation and
pass to the Gaussian limit.

\prstep{1}{Weights of the first sum}
We may work through $\hat n$ by \cref{cor:window}. Sum
\eqref{eq:tu} and \eqref{eq:gu}. The error from exceptional
dates is $o(n_N)O_{\Prob}(\sigma\sqrt{n_N})=o_{\Prob}(a_N)$
by \eqref{eq:maxsum}. The other errors, including use of the
initial values at $n_c$, cost $O(n_N e_N)=o(a_N)$ on the
events already specified. Hence
\begin{equation}\label{eq:triangular}
 t_{i,\hat n}^*=
   \sum_{\ell=n_c+1}^{\hat n}
        \left(\sum_{k=\ell}^{\hat n-2}\ind_{\{i(k)=i\}}\right)
                                 \nu_{i,\ell}+o_{\Prob}(a_N),
\end{equation}
where an empty sum is zero. The upper limit $\hat n-2$
accounts for the two updates from $\firstint$ through
$\tog$ to $\lastint$ in \cref{fig:test} and \eqref{eq:signed}. The inner sum in \eqref{eq:triangular} is deterministic
and, by \eqref{eq:freq} with \eqref{eq:fractions}, differs
from $p'_{i,N}(\hat n-\ell)$ by $o(n_N)$ uniformly. Replacing it by this expression costs
$o_{\Prob}(a_N)$. Indeed by \eqref{eq:filter} and orthogonality
of innovations, a linear combination with deterministic
weights $w_\ell$ of the $\nu_{i,\ell}$ has second moment at
most $C_{16}\sigma^2\sum_\ell w_\ell^2$. This follows for each
lag and slot by the martingale property after $t_0$ and then
for their fixed finite sum by Cauchy--Schwarz. The bound
is on the full innovation sum, with no further conditioning
on the events where it represents the readings.

\prstep{2}{Weights of the raw innovations}
The vector sum
$\sum_{\ell=n_c+1}^{\hat n}(\hat n-\ell)\nu_\ell/a_N$
differs by $o_{\Prob}(1)$ from
\begin{equation}\label{eq:mart}
  \frac1{\varepsilon\lambda}
     \sum_{j=n_c+1}^{\hat n}\sum_{r=0}^{L-1}
        \frac{\hat n-j}{n_N^{3/2}}\,A_r
                       \frac{\zeta_{t_0+jL+r}}{\sigma}.
\end{equation}
Indeed \eqref{eq:filter} shifts period numbers by a bounded
amount. Replacing any shifted weight by the unshifted one
changes its unnormalized coefficient by $O(1)$. Only a fixed
number of end terms can be missing or extra, each with
unnormalized coefficient $O(n_N)$. The second-moment bound
in Step 1, or the same bound directly on innovations, proves
the assertion after division by $n_N^{3/2}$.

\prstep{3}{The limiting distribution}
At each date in \eqref{eq:mart} the scaled innovation
$\zeta/\sigma$ has zero conditional mean and uniformly bounded
third absolute moment by \eqref{eq:innovation}. For each
fixed linear projection of \eqref{eq:mart}, the coefficient
of a scaled innovation is $O(n_N^{-1/2})$. We can replace
its conditional covariance by $\Gamma_r^{\rm o}(q)$ in the
characteristic function expansion, with total expected
absolute error $o(1)$. In detail, the sum of errors is
bounded by a constant times
\begin{equation}\label{eq:covreplace}
     \frac1{n_N}\sum_{j=n_c+1}^{\hat n}\sum_{r=0}^{L-1}
       \E\big\|\Gamma_q(M_{t_0+jL+r-1})
                      -\Gamma_r^{\rm o}(q)\big\|.
\end{equation}
This tends to zero by \cref{lem:middle}, boundedness and
uniform continuity. Otherwise some sequence $j_N\to\infty$
would have error bounded away from zero, since a fixed
initial part contributes $o(1)$.

For clarity, for a deterministic row $w$ multiplying a
scaled innovation, its conditional characteristic function
at argument one is
\[
       1-\tfrac12 w\Gamma_q(M_{t-1})w\trans+O(\norm w^3).
\]
Replacing this by $\exp(-w\Gamma_r^{\rm o}(q)w\trans/2)$
costs the corresponding covariance error plus $O(\norm w^3)$
in expected absolute value. Apply conditional expectation
from the last date to the first, one factor at a time.
All earlier complex exponentials have modulus one and all
substituted factors are deterministic of modulus at most one.
The total remainder is $O(n_N^{-1/2})$ in addition to
\eqref{eq:covreplace}. Since
\[
           \frac1{n_N^3}\sum_{j=n_c+1}^{\hat n}(\hat n-j)^2
                                    \longrightarrow\frac13 ,
\]
the limiting covariance in \eqref{eq:mart} is \eqref{eq:common}
by \eqref{eq:sumcov}. This proves \eqref{eq:normal} using
the two deterministic fractions from Step 1.

Finally the number of extra periods in the statement is
$O(\sqrt{n_N})$. Apply \eqref{eq:tu} and \eqref{eq:maxsum}
to bound the change by
$O_{\Prob}(\sqrt{n_N}(\sigma\sqrt{n_N}+e_N))=o_{\Prob}(a_N)$.
\end{proof}

\subsection{From the sign of the comparison to the selected orbit}
\label{sec:selection}

The distribution in \eqref{eq:normal} is for a deterministic
number of periods after the crossing. The comparison in the
population occurs at a random time. We show that one sign
persists for enough updates near $n_N$ that later inputs cannot
reverse the decision. The time left after that decision is
sufficient to reach the appropriate starting region.

\subsubsection{Which latch commits?}

Set $D_n^*=|t_{1,n}^*|-|t_{0,n}^*|$ using actual
differences. The error of replacing the nominal differences
by these in a comparison is $O(e_N)=o(a_N)$ by
\eqref{eq:actual}. We give a pathwise estimate that also
allows a bound on the magnitude growing with $s_N$. We will
use this extension to compare with the exponentially small
loss of the modified priority.

\begin{lemma}\label{lem:latch}
Suppose the single-marker isolation in
\cref{prop:wait}\textup{(3)}, \eqref{eq:smallinnov}, the
startup bounds of \cref{lem:startup} and the clock window
of \cref{cor:window} hold with fixed constants. Suppose
that for fixed $0<c_{17}<1<C_{17}$,
\begin{align}
       \max_{n_c\le n\le n_{\rm end}}|D_n^*|
                      &\le C_{17}s_N a_N,                \label{eq:whole}\\
       \pm D_n^*&\ge 3c_{17}a_N
           \quad\big(\hat n\le n\le
             \min(n_N+\lceil\sqrt{n_N}\rceil,n_{\rm end})\big)
                                                            \label{eq:onset}
\end{align}
for one fixed choice of sign. Then for all sufficiently large
$N$ the state at $t_0+b_N$ is in $\Ap_1$ for the positive sign
and $\Ap_0$ for the negative sign.
\end{lemma}

\begin{proof}
Call the latch of the indicated sign the winner and the other
one the loser. We first bound both inputs, then check the
amplification and the subsequent alarm or suppression.

\prstep{1}{A run of comparisons with one sign}
The latches are zero through $n_N-k_0$, with fixed $k_0$
from \cref{cor:window}. At any subsequent update to period
$m'$ through $n_{\rm end}$, the inputs other than self-feedback
equal
\begin{equation}\label{eq:lastlag}
   \min\{\clok_{m'-4}-\weight_{m'-4},\
                                  \pm D_{m'-4}^*\}+O(e_N).
\end{equation}
Indeed $\rdy_*=1$, $\zgate=0$, the three comparison layers
are followed by one latch update, and the power is full.
Each input is bounded above by $C'a_N$ with
$C'=2C_{17}s_N$. Consequently neither latch can exceed
$0.05$ in $O(\log(s_N+2))$ updates from $n_N-k_0$.
Even the iterated upper bound is then at most a polynomial
in $s_N$ times $a_N$, which tends to zero. In particular
the estimates through a first possible violation imply
$n_{\rm end}$ exceeds this initial stretch.

Let $j_0=n_N+k_0+4$. From $n_N-k_0+1$ to $j_0+j_1$, for
any $j_1=O(\log(s_N+2))$, \eqref{eq:onset} keeps the
losing copies at zero. From $j_0$ through $j_0+j_1$ the
winning inputs in \eqref{eq:lastlag} are at least
$2c_{17}a_N$, since $2^{-n_N}\gg a_N$ and \eqref{eq:open}
holds. Thus at $j_0+j_1$ the minimum of the winning copies
is at least $2c_{17}S^{j_1}a_N$.

\prstep{2}{Amplification before the end of the window}
For the remaining comparisons through $n_{\rm end}$, the
absolute values in \eqref{eq:lastlag} are at most $C'a_N$
by \eqref{eq:open} and \eqref{eq:whole}. Take $j_1$ to be
the least nonnegative integer for which
\begin{equation}\label{eq:ratio}
       A'=2c_{17}S^{j_1}-C'/(S-1)>1,\qquad
           \frac{C'}{(S-1)A'}<S^{-8}.
\end{equation}
This requires $O(\log(s_N+2))$ updates. After $l$ more updates
the minimum of the winning copies is at least
$\min(1,S^l A'a_N)$, and the maximum of the losing copies is
at most $S^l C'a_N/(S-1)$. These bounds follow by iteration
with the two extreme values of the input and with excluding
averages between the extrema. The lower recursion stays at 1
after reaching that level.

The first threshold passage must occur by
\begin{equation}\label{eq:bytime}
      n_N+\frac{\log(1/\sigma)}{\log S}+O(\log(s_N+2))
                            \le t_N-c_{18}\log N
\end{equation}
for a constant $c_{18}>0$ and all large $N$. Indeed the
winning lower bound reaches 1 by the first time on the
left. By \eqref{eq:gains},
\[
       \frac1{\log R}-\frac1{\log(2R)}-\frac1{\log S}
                   =\frac1{2r_*(r_*+1)\log 2}>0 .
\]
Thus if no passage had occurred yet, the bounds would be
valid up to this time, a contradiction. At the period just
before the first passage the winning average is at most
$0.05$, so the winning lower bound is at most $0.05$.
By \eqref{eq:ratio} the losing maximum there is at most
$0.05 S^{-8}$. At passage it is at most
$0.05 S^{-7}+C'a_N<S^{-6}$ for all large $N$. Hence it is
the winner that crosses.

\prstep{3}{Activation of the alarm or suppression}
At $\tau_{\rm b}$ the winning average exceeds $0.05$ and
$\zgate$ is still zero. At the next update all winning
copies are 1 by \eqref{eq:latches} and the copy margins.
For the next two updates of the loser the pre-existing
comparison inputs still have the upper bound $C'a_N$,
apart from any additional negative suppression. Indeed
the last layers producing them use $\zgate$ through at most
$\tau_{\rm b}$ and compare dates at most $\tau_{\rm b}-2$.
Thus the losing copies stay below $0.01$ over these updates,
using the bound $S^{-6}$ at passage. The marker stays full
over these dates, with $\alm=0$ up to the arrival of a
winning negative latch.

For a positive win $\zgate=1$ by $\tau_{\rm b}+2$, and
$\lat_-$ is then strictly suppressed while $\alm$ stays
zero. Thus $\lat_+=\zgate=1$ and the next negative
latch value is zero. The clock saturates by
\eqref{eq:clock}, and the single full history and strict
clips give \eqref{eq:locked} up to vanishing state errors
by \eqref{eq:lift} and \eqref{eq:smallinnov}.
For a negative win $\alm=1$ by $\tau_{\rm b}+2$. From
then on this alarm is independent of either latch as long
as the marker is above $0.35$. Equations \eqref{eq:clear}
and \eqref{eq:driftdown} give clearance in bounded time,
and \eqref{eq:lift} gives proximity to $\pi$. In both
cases the required further time is fixed and the strict
patterns persist through $b_N$ by the same error bounds
and the silence in \cref{prop:wait}.
\end{proof}

We can now apply the deterministic estimate at the original
transition probabilities. The choice of word laws giving
\eqref{eq:common} is in \cref{sec:calibration}.

\begin{proposition}\label{prop:choose}
Under the assumptions of \cref{prop:normal} and the conditional
law \eqref{eq:visit},
\begin{equation}\label{eq:choose}
  \Prob_x\{M_{t_0+b_N}\in\Ap_1\}\longrightarrow\Phi(u),
 \qquad
  \Prob_x\{M_{t_0+b_N}\in\Ap_0\}\longrightarrow1-\Phi(u).
\end{equation}
\end{proposition}

\begin{proof}
By \cref{prop:normal},
\begin{equation}\label{eq:sign}
             D_{\hat n}^*/a_N\ \Longrightarrow\
                        u|Z_1|-(1-u)|Z_0|.
\end{equation}
The limit has no atom at zero since $\Sigma$ is positive
definite, including when $u=0$ or $1$. Outside arbitrarily
small probability we have $|D_{\hat n}^*|>4c_{17}a_N$ for
a suitably small fixed $c_{17}>0$. The change over the
interval of \eqref{eq:onset} is $o_{\Prob}(a_N)$ by
\eqref{eq:tu} and \eqref{eq:maxsum}, since there are
$O(\sqrt{n_N})$ updates. Those bounds also give
\eqref{eq:whole} with probability tending to one. Taking
the failure tolerance in \cref{cor:window} arbitrarily small
and applying \cref{lem:latch} proves \eqref{eq:choose}
by \eqref{eq:sign}.
\end{proof}

\subsubsection{Neither outcome can be too rare}

The limit formula alone does not compare a vanishing
Whittle gap to the much smaller hard-budget loss. We make
this comparison without assuming a stable decoded program.
The two fixed digits of each repetition in
\cref{sec:machine} suffice. A small change of measure on
the innovations of the first sum will favor one outcome at
a time.

\begin{proposition}\label{prop:both}
There is a constant $C_{19}$ such that, uniformly in all
$K/N\in J$, starts in $\Ap_0$, and $i\in\{0,1\}$, for large
$N$,
\begin{equation}\label{eq:both}
     \Prob_x\{M_{t_0+b_N}\in\Ap_i\mid\mathcal V_N\}
                        \ge \exp(-C_{19}s_N^2).
\end{equation}
\end{proposition}

\begin{proof}
We condition on $\mathcal V_N$ throughout. We describe
the change of measure, show how it affects the sums, and
then return to the original probabilities.

\prstep{1}{A drift in a single coordinate}
Fix the desired $i$ and a constant $B_1>0$ to be chosen.
Write $n=n_N$ in this proof. Starting after the initial
$n_c$ periods, change the law of the transition producing
each slot state in $\firstint_i^+$ in periods $n_c+1$
through $\hat n$. At each such date add to every individual
transition vector
\begin{equation}\label{eq:shift}
    \varepsilon\lambda\sigma v_N(e_{\rm h}-e_{\rm l}),\qquad
                        v_N=B_1s_N/\sqrt n .
\end{equation}
All other transitions are unchanged and the allocation is
the same function of counts throughout. Denote this auxiliary
law by $\mathbb P'$ and the conditional original law by
$\mathbb P$. For fixed $B_1$ all tilted vectors are positive
for large $N$, since the original arm is fixed and positive.
The chain rule for entropy and the quadratic single-row
bound in Step~2 of the proof of \cref{lem:entrance} give
\begin{equation}\label{eq:costshift}
       D_{\rm KL}(\mathbb P'\Vert\mathbb P)
                   \le C_{20} n N\sigma^2 v_N^2
                   = C_{20} B_1^2 s_N^2
\end{equation}
on the segment through $t_0+b_N$. One can first keep labeled
outcomes when computing the entropy and then project to
counts. The original past through $t_0$ has the same law
in the two experiments.

Under $\mathbb P'$ continue to define $\zeta_t$ relative
to the original $F_q$. It is the sum of a centered innovation
and the prescribed shift when present. Since $v_N\to0$,
\eqref{eq:smallinnov} holds with probability tending to one
by the same conditional bounds on the centered innovations.
The isolation and preparation through period $n_c$ have their
original probabilities. After this time all errors are
ordinary on \eqref{eq:smallinnov} by \eqref{eq:noise}.
Thus the other residues stay zero by \eqref{eq:upper}
from their preceding zero histories. Here regularity can
be checked from the actual state history via
\eqref{eq:delay} with its residual and the controller widths,
without any future array conditions.

The startup bounds continue to hold through $n_{\rm end}$
by the same pathwise argument, including the working-value
error bound relative to the ideal computation for each
input. The clock estimates also hold with arbitrarily small
fixed failure probability. In the proof of \cref{lem:clock}
the prescribed finite blocks may use the same innovation
balls since the conditional centers shift by $o(\sigma)$.
The upper and tail estimates follow from the same bounds
on centered innovations, enlarging the constants. Hence we
can use \cref{cor:window}. None of these arguments uses a
correct decoding.

\prstep{2}{A lower bound for the selected difference}
The absolute bounds proving interiority in
\cref{lem:sumbounds} apply on \eqref{eq:smallinnov}.
In \eqref{eq:un} the contribution of the shift is exactly
$\sigma v_N$ in coordinate $i$ at each tilted period and
zero in the other. Indeed $D_{j,k}$ annihilates the
reservoir difference for $k>0$, and the current coefficient
is 1 on that direction at every shifted slot by
\eqref{eq:filter}. Averaging over all positive copies gives
the stated drift. Thus uniformly through $n_{\rm end}$,
\begin{align}
 u_{i,k}^*&=(\min(k,\hat n)-n_c)\sigma v_N
                           +O_{\Prob'}(\sigma\sqrt n), \nonumber\\
 u_{1-i,k}^*&=O_{\Prob'}(\sigma\sqrt n)
                       \qquad (n_c\le k\le n_{\rm end}). \label{eq:driftU}
\end{align}
Here the bounds on the centered maxima can be taken
independently of $B_1$ for all sufficiently large $N$
depending on $B_1$. The conditional variances of centered
innovations have a common bound, so the maximal inequality
used in \cref{lem:sumbounds} applies with the same constants.
The $O(e_N)$ initial discrepancies are negligible.

At every middle update, for either component $i'$, monotonicity
and the unit Lipschitz bound for clipping give
\begin{equation}\label{eq:middlebound}
 \dist\big(g_{i',k+1}^*,\,
       [\min(0,u_{i',k}^*),\max(0,u_{i',k}^*)]\big)
                                               \le C_{21}e_N .
\end{equation}
Indeed up to these errors the two arguments have a common
center plus and minus $u_{i',k}^*/2$. By
\cref{lem:program}\textup{(2)} there are at least $c_{21}n/s_N$
dates in $[n/2,3n/4]$ with the designated output
$\out_i\ge c_1\chi^k$ in the ideal trajectory. The comparison
with $\weight_k$ in \cref{lem:sumbounds} then gives
$g_{i,k+1}^*=u_{i,k}^*+O(e_N)$ on these dates regardless of
the other output. They all precede $\hat n-2$ for large $N$.

Fix a small failure tolerance, say $1/20$, for the centered
maxima in \eqref{eq:driftU}. Summing \eqref{eq:tu} through
$\hat n$ and using \eqref{eq:middlebound}, on the retained
event we obtain
\begin{equation}\label{eq:driftT}
      t_{i,\hat n}^*\ge(c_{22} B_1-C_{22})a_N,\qquad
                 |t_{1-i,\hat n}^*|\le C_{22}a_N ,
\end{equation}
for constants independent of $B_1$. In fact each of the
designated dates transmits a drift at least
$(B_1/3)s_N\sigma\sqrt n$, and the drift is nonnegative
at all other dates. The total possible adverse contribution
is at most $n$ times the centered maximum plus $O(ne_N)$.
For both components the maximum magnitude through
$n_{\rm end}$ is at most $C_{23}(1+B_1)s_Na_N$ by the
same argument. The change over the interval of
\eqref{eq:onset} is $O((1+B_1)s_N a_N/\sqrt n)=o(a_N)$.

\prstep{3}{Transfer back to the given arm}
Choose $B_1$ large enough for a margin of at least $2a_N$
in \eqref{eq:driftT}. For $i=1$ this gives the positive
sign in \eqref{eq:onset} and for $i=0$ the negative sign.
Using the clock bounds with failure tolerance $1/20$,
all the hypotheses of \cref{lem:latch} hold with
$\mathbb P'$-probability at least $1/2$ for large $N$.
The probability of reaching $\Ap_i$ at the indicated date
under $\mathbb P'$ is thus at least $1/2$. If the same
event has probability $p$ under $\mathbb P$, its binary
projection gives
\[
       \tfrac12\log(1/p)-\log 2
                        \le D_{\rm KL}(\mathbb P'\Vert\mathbb P).
\]
Equation \eqref{eq:costshift} proves \eqref{eq:both} for
the original fixed arm.
\end{proof}

\section{A common covariance for all budgets}\label{sec:calibration}

It remains to choose the joint laws of the words in
\cref{con:words}. The deterministic equations use only
one-bit marginals. The comparison in \eqref{eq:normal}
also depends on correlations between bits of the same word.
We will adjust three correlations on one controller state,
keeping the marginals and the required signs of every bit
change.

\subsection{Where the budget enters the covariance}

For a column probability $v$ put
\[
        \mathcal C_r(v)=A_r(\diag(v)-vv\trans)A_r\trans ,
\]
with subscripts taken modulo $L$ as in \eqref{eq:sumcov}.
For the moment keep all word families and the reset law
fixed. The reference matrix $Q$ and all $A_r$ are independent
of the nonreference word probabilities in $\Dblk$.
We use $\varepsilon^{-1}\partial_\beta S(q)$ with
$q=1/2+\varepsilon\beta$, keeping $\varepsilon$ fixed
in this derivative.

In \eqref{eq:quiet} the only changes with $\beta$ in the
allocations of controllers with different transition vectors
for the two actions are as follows. At each $\inp$ slot its
own passive mass is $\varepsilon(\lambda/2-\beta)$. At
each $\tape$ slot it is $\varepsilon\beta$. Indeed the extra
$-\inp$ in \eqref{eq:reader} supplies the second dependence,
and the only direct use of $\tape$ in \eqref{eq:load} is in
$[w-\tape]$, zero at $w=0$. In the other preclips the common
input compensation cancels the shift. The disjoint slot
neighborhoods imply unchanged status of all other responsive
intervals there. The marker has full $\Cblk$ activation
and the other residues have none. Choices in flat intervals
and memory states affect no transition vector.

Let $s_i=-1$ for $i\in\inp$ and $s_i=1$ for $i\in\tape$.
At these $\Dblk$ states $\Delta_i=P_i^0-P_i^1$ as in
\cref{lem:conv}. Let $\mathcal M$ denote all memory states,
including the reservoirs and the extra low state. Then
$S(q)$ is affine in $\beta$, with
\begin{equation}\label{eq:deriv}
\begin{split}
 \varepsilon^{-1}\partial_\beta S(q)
   =\sum_{i\in\inp\cup\tape}s_i\Big\{&
       \mathcal C_{r_i+1}(P_i^0)-\mathcal C_{r_i+1}(P_i^1)\\
   &+\sum_{k=1}^p\sum_{z\in\mathcal M}
        (Q^{k-1}\Delta_i)_z\,\mathcal C_{r_i+k+1}(Qe_z)\Big\}.
\end{split}
\end{equation}
The upper endpoint in \eqref{eq:actual} is the observed mass
$M_t(j)$ in units of $\varepsilon\lambda$. By \eqref{eq:cov},
the conditional covariance of $\sqrt N\zeta_t$ is
$\Gamma_q(M_{t-1})$. Thus for phase $r$ of the intermediate
orbit we use the state at phase $r-1$ in \eqref{eq:sumcov}.
Differentiating the allocation weights at $r_i$ gives
the direct terms at $r_i+1$ in \eqref{eq:deriv}.

By \eqref{eq:lift}, an occurrence of slot $i$ contributes
$\varepsilon s_i Q^{k-1}\Delta_i$ to the derivative of the state
mass at $r_i+k$. This vector is supported on memory positions
with action-independent transitions and vanishes for $k>p$.
It enters the covariance derivative at phase $r_i+k+1$.
Summing over successive occurrences gives \eqref{eq:deriv}.
The right side has no $q$ in it. It applies for
$0<\beta<\delta/20$ and will extend continuously to
$\varepsilon=0$ as a formula in the transition vectors,
without any orbit calculation at zero reset probability.

\subsection{Adjusting the word correlations}

The list of words is to be fixed before the reset probability
is chosen. We can include words of zero birth probability,
since their positions receive positive reset probabilities
in \cref{con:words}. For the fair reference word
$X=(X_1,\ldots,X_p)$ in $\Dblk$ and at the extra low state,
it suffices to use a law invariant under complementation
with three-wise independent fair bits. For example take a
uniform binary vector of length $1+\lceil\log_2 p\rceil$
and take its inner products modulo two with the vectors
$(1,\operatorname{bin}(k-1))$, using fixed-width binary
expansions. Any three distinct vectors are linearly
independent over the binary field and changing the leading
bit of the uniform vector complements the word.

For an interval $i$ in $\Dblk$ write
$\delta_k=\psi'_{k,i}/\rho^k$. The required nonreference
bit mean is $1/2+\delta_k$. If $\delta_k>0$ allow a flip
only at $X_k=0$ and if $\delta_k<0$ only at $X_k=1$.
Call the corresponding event $E_k$, empty for $\delta_k=0$.
For $i\notin\inp$ flip on $E_k$ with conditional probability
$2|\delta_k|$, using for example one common additional
uniform variable. For $i\in\inp$ flip at most one bit.
Conditional on $X$, assign probability
$2|\delta_k|\ind_{E_k}$ to flipping $k$ and use the remaining
probability for no flip. The sum is less than $1/2$ by
\eqref{eq:isize}. Denote the resulting word by $Y$. It has
the prescribed bit means. For $i\in\inp$ and $k\ne l$,
\begin{equation}\label{eq:pair}
              \E[(Y_k-1/2)(Y_l-1/2)]=0 .
\end{equation}
In fact at most one factor changes, and the expected change
for a flip at either position is zero by pairwise independence.

Choose one particular $i\in\inp$. Among the lags from this
slot to slots in $\mathcal U$ choose three ordered pairs
$(k,l)$ with all six lags distinct. Use two receivers in
$\firstint_0^+$ for the first pair, two in $\firstint_1^+$
for the second, and one in each for the third. These copies
exist and the lags are distinct by \eqref{eq:lags}. On
each such lag $\psi'_{k,i}=-1/|\inp|$ by the input
compensation. For each selected pair modify the conditional
probability of flipping its first position $k$ by adding
\begin{equation}\label{eq:tilt}
                   x_{kl}\ind_{E_k}(2X_l-1).
\end{equation}
Take the three parameters in a fixed small rational box
about zero, for example $|x_{kl}|\le1/(20|\inp|)$.
The probabilities remain nonnegative with sum below one.
The bit means do not change. For the indicated unordered
pair the left side of \eqref{eq:pair} changes by
$\sgn(\delta_k)x_{kl}/4$ since
\[
              \E[\ind_{E_k}(2X_l-1)(X_l-1/2)]=1/4 .
\]
For any different second position the change is zero by
three-wise independence. Thus only the three selected
products change. All signs and bitwise equalities in
\cref{con:words} are preserved. In particular this choice
does not affect the reflection or the concentration estimates.

\paragraph{Finite support independent of the parameters still to be chosen.}
Here is a choice using $O((1+n_*)p^3)$ states, where
$n_*$ counts physical gates including copies. For $\inp$
include each possible reference word and all its changes
of one bit. There are at most $4p$ reference words, so
$O(p^2)$ words suffice per family even after complementation.
At any other $\Dblk$ state, conditional on a reference
word the common uniform variable has at most $p$ thresholds.
For $\Cblk$ there are at most $2p$ thresholds for the two
actions together. The order of each of these finite lists
is fixed for all sufficiently small positive $\varepsilon$.
Indeed the thresholds are rational functions of $\varepsilon$
with denominators positive near zero. For each difference
use the sign of the first nonzero coefficient of its
numerator at zero, or identity if all coefficients vanish.
A rational upper bound on $\varepsilon$ preserving the signs
is computable by bounding the higher terms. Include the
outcomes of the intervals of these ordered thresholds and
their complements. This again uses $O(p^2)$ words per
family, with $p$ positions per word. The number of families
is $O(1+n_*)$, proving the stated bound. The reset weights
on the resulting list are fixed multiples of $\varepsilon$.
Neither the list nor these multiples depend on the coded
program.

\subsection{Solving three rational linear equations}

Write $\mathcal D(\varepsilon,x)$ for the right side of
\eqref{eq:deriv} with the probabilities just chosen.
We show it is affine in the three variables $x=(x_{kl})$,
and that at $\varepsilon=0$ it is zero at $x=0$ with
invertible linear part.

For a word $Y$ started at slot $i$ let $e(Y,1)$ be its
first-position unit vector in its family. At
$\varepsilon=0$,
\begin{equation}\label{eq:projword}
          A_{r_i+1} e(Y,1)=b_i+\sum_{k=1}^p \alpha_{i,k}Y_k,\qquad
 \alpha_{i,k}=
 \begin{cases}
  a_j,& r_i+k\equiv r_j\bmod L,\ j\in\mathcal U,\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
The constant $b_i$ here is a two-dimensional vector independent
of the family and word. Indeed \eqref{eq:filter} follows
the memory without reset up to the end and then uses the
fair reservoir law. The direct $\Cblk$ coordinates are zero
on a first-position vector. For positive $\varepsilon$ the
same expansion holds with factors $\rho^{k-1}$ multiplying
the coefficients, and a possibly different constant.
The event of a reset before the indicated age contributes
a term independent of the starting word and family.

All $Q,A_r$ are independent of $x$, and only the designated
passive word law changes. Its projected mean under
$A_{r_i+1}$ is independent of $x$ by the expansion and the
unchanged marginals. Therefore its projected covariance
is affine in $x$. The propagated masses in \eqref{eq:deriv}
are affine as well, and the individual memory covariances
there are fixed in $x$. This proves affineness. All these
coefficients are continuous down to $\varepsilon=0$.
The bit thresholds and flip probabilities are continuous,
the reference matrix on a fixed state space is continuous
and only finitely many powers occur.

We next compute $\mathcal D(0,0)$. The memory terms in
\eqref{eq:deriv} vanish at zero reset probability. Indeed
all advancing positions then have deterministic transitions
and all final positions have identical transitions, with
zero total signed change in occupation of those positions.
For the direct terms from $\tape$ the two actions agree
bitwise at each lag with $\alpha_{i,k}\ne0$, since there
is no edge from $\tape$ to any $\firstint$ and a reserved
lag cannot join those slots. For an $\inp$ slot there is
just one nonzero change at a relevant lag for each receiver
$j\in\mathcal U$, namely $-1/|\inp|$ at $L+r_j-r_i$.
All other changes project to zero in \eqref{eq:projword}
by slot separation. The change of projected mean is
$-\sum_{j\in\mathcal U}a_j/|\inp|=0$. The projected second
moments about the vector $b_i+\sum_k\alpha_{i,k}/2$
are unchanged at $x=0$ by \eqref{eq:pair} and
$(Y_k-1/2)^2=1/4$. Thus the direct covariance differences
also vanish.

Finally at $\varepsilon=0$ each of the three derivatives
in $x$ is
\begin{equation}\label{eq:basis}
   \frac{s_i\sgn(\delta_k)}4
       (\alpha_{i,k}\alpha_{i,l}\trans+
                      \alpha_{i,l}\alpha_{i,k}\trans)
\end{equation}
by \eqref{eq:tilt} and \eqref{eq:projword}. The three
matrices are nonzero multiples of the two diagonal basis
matrices and the symmetric off-diagonal basis matrix.
The linear part is thus invertible. For all sufficiently
small positive $\varepsilon$ the unique solution of
$\mathcal D(\varepsilon,x)=0$ tends to zero and lies inside
the specified box. At rational $\varepsilon$ the equations
are rational. Invertibility and the box constraints can
be tested exactly, so a decreasing rational search satisfying
also the earlier smallness requirements terminates.
By \eqref{eq:deriv} this gives \eqref{eq:common}. Evaluating
\eqref{eq:sumcov} at one rational quota gives the common
positive definite rational matrix needed in
\cref{thm:transfer}.

\section{The value and frequency of changes in priority}\label{app:cost}

We establish the bias and intervention estimates of
\cref{sec:recovery}, then the loss to the relaxation and
the intervention frequency in \cref{sec:exponent}.

\subsection{The bias and a change of rank on one date}\label{sec:pulse}

A single change of allocation at a suitable phase realizes
the difference between the two bias levels to first order.

\subsubsection{Bias near each of the two attracting orbits}

The first hit of $\Ap_0$ can precede the observation time
$\tau$ of \cref{sec:mechanism}. We first control this possibility.

\begin{proof}[Proof of \cref{lem:bias}]
\prstep{1}{The return time}
By \eqref{eq:boundsr}, $\Twait=\exp(\Theta(N))$ and
\eqref{eq:entrance} gives $\sup_x\E_x\tau_{\Ap}=o(\Twait)$.
Put $H_1=\sup_{\Ap_1}\E_x\tau_0^{\rm hit}$. From
\eqref{eq:segment} and \eqref{eq:changes},
\[
  \Tret\le o(\Twait)+H_1,\qquad
  H_1\le(a_1+o(1))\Twait+(1-a_1+o(1))H_1 .
\]
The hitting time may be shorter than the stop, which gives
the direction of the second inequality. Thus
$\Tret\le(1+o(1))\Twait$.

For the lower bound let
$v_N=t_{\rm in}+\min(S_1,\lceil\Twait\rceil)$, before
any test or further wait. Uniformly from $\Ap_1$,
\begin{equation}\label{eq:noearly}
                 \Prob_x\{\tau_0^{\rm hit}\le v_N\}=o(1).
\end{equation}
Indeed the preparation stays away from $\Ap_0$ with
probability $1-o(1)$ by the strict histories there.
From the end of preparation through $v_N$, except with
probability $o(1)$, the primary has a positive activation
at every one of its samples. Indeed the boundary and interior
estimates in the proof of \cref{prop:wait}\textup{(1)} bound
the probability of a first primary descent on this horizon
by $O(r_N(N-K)/r_N(K))+o(1)=o(1)$.
At $v_N$ itself there is either an upward crossing or, on a
timeout, the state is in $\Ap_1$ except with probability
$o(1)$ by \eqref{eq:marginal}. A visit to $\Ap_0$ persists
for the next $L$ dates with probability $1-o(1)$ by the
one-step bound applied at the visit. This contradicts either
the primary activation within $L$ dates or the state at
$v_N$, since $\Ap_0$ has zero $\Cblk$ activity. This proves
\eqref{eq:noearly}.

The expected minimum of $\tau_0^{\rm hit}$ and $v_N$ is
therefore $(a_1+o(1))\Twait$, by bounded truncation and
\eqref{eq:exp}. With probability $1-a_1+o(1)$ there is a
timeout in $\Ap_1$ without an earlier visit to $\Ap_0$.
For $H_1'=\inf_{\Ap_1}\E_x\tau_0^{\rm hit}$ the Markov
property yields
\[
    H_1'\ge(a_1+o(1))\Twait+(1-a_1+o(1))H_1'.
\]
This proves \eqref{eq:ret}.

\prstep{2}{The two bias levels}
In \eqref{eq:biasstop}, taking $T=\tau_0^{\rm hit}$
gives
$\operatorname{span}(h)\le C\Twait+\sup_{\Ap_0}|h|$.
From any $x\in\Ap_0$ the law at $p+1$ is within
$\exp(-cN)$ in total variation of the count law of $N$
independent draws from $\pi$. Indeed we can follow the
independent reference transitions up to the first exit,
and $Q^{p+1}$ has all columns equal to $\pi$. Using
\eqref{eq:biasstop} at $p+1$ from two starts in $\Ap_0$
therefore gives
\[
       \sup_{\Ap_0}|h|\le C+2\ee^{-cN}\operatorname{span}(h)
\]
for fixed positive constants, adjusting $c$ if necessary.
Hence the span is $O(\Twait)$ and the first bound
in \eqref{eq:biasends} follows.

For $x\in\Ap_1$ take $T=\tau$.
By \eqref{eq:segment}, \eqref{eq:orbitcost} and
\eqref{eq:changes},
\[
 \frac{h(x)}{\Twait}
   =a_1(\cH-\bar c)
      +\E_x\left(\frac{h(M_\tau)}{\Twait}
                               \ind_{\{M_\tau\in\Ap_1\}}\right)+o(1).
\]
The probability in the second term is $1-a_1+o(1)$.
Subtract $\cH-\bar c$ on both sides and take the supremum
of the absolute difference over $\Ap_1$. It is at most
$1-a_1+o(1)$ times itself plus $o(1)$. This proves
\eqref{eq:biasends} by \eqref{eq:ret}. From all other starts,
take $T=\tau_{\Ap}$ in \eqref{eq:biasstop}. The first
term is $o(\Twait)$ uniformly. Since
$\cH-\bar c\ge1/L-o(1)$ by \cref{thm:transfer}\textup{(2),(4)}, the two regions attain the bias range
to relative error $o(1)$, proving \eqref{eq:biasspan}.
\end{proof}

\subsubsection{Forcing an alarm without a second change}

The new order $\diamond$ interchanges $D_0$ and $C_1$.
We need a phase at which the additional $C_1$ activation
raises the prefix count at every alarm slot.

\begin{proof}[Proof of \cref{lem:pulse}]
\partproof{1} Use the full orbit of \eqref{eq:locked} at
$\beta=0$. Choose a phase $a\in\{1,\ldots,b-1\}$ outside
$\mathcal S-\mathcal S$ modulo $b$, possible by the reservation
in \cref{sec:calendar}. In particular it is a blank, and
\begin{equation}\label{eq:blank}
           r-a\notin\mathcal S \pmod b\qquad(r\in\mathcal S).
\end{equation}
At this phase $y=4+A+O(C_*\lambda)$ and $D_0$ has width
above 8. Thus the interchange activates all of $C_1$ in
place of the same mass $\varepsilon/5$ in $D_0$. The latter
has identical transition columns. This holds with strict
room in the cutoff at all nearby states and budgets. We
take this rational site as the center and the radius small
compared with that of $\Ap_1$. By continuity of the labeled
sites, after fixing the radius we can take $h_*$ large
enough that the corresponding site for every $q\in J$ is
within half that radius. We next verify that the radius can
also meet part (2).

\partproof{2} We work first at this center with $\beta=0$.
Use the periodic history up to date $a$. The new activation
gives the recursion \eqref{eq:delay} at every subsequent
date with the sole substitution $v_a=1/5$ in its past.
Indeed the $\Cblk$ actions constitute a prefix and the
extra passive mass in $D_0$ has no effect. The later dates
use the original ranking. For $a<t\le a+p$, the additional
term in \eqref{eq:delay} at every marker and every slot of
either marker equals
\begin{equation}\label{eq:kick}
                      s_*=\frac{2}{5m}
\end{equation}
by \eqref{eq:blank} and \eqref{eq:phitable}. Here the
markers have residues 0 and $b$. On other dates the
additional term lies between $-\alpha/5$ and $0.005$.

We verify the recursion on these $p$ dates by induction.
Only residue 0 is active in $\Cblk$ and only its own slots
can use responsive $\Dblk$ states. At a primary sample
$nL$ put $w_n=1-v_{nL}$, with $w_n=0$ for $n\le0$.
By \eqref{eq:marker} with the additional term,
\[
 w_n\le \alpha\sum_{i=1}^m w_{n-i}+s_*+\lambda/4
       \le(s_*+\lambda/4)(1+\alpha)^{n-1}<0.004
                   \qquad(1\le n\le2m).
\]
The second bound follows by summing a geometric progression.
For the last one use $(1+\alpha)^{2m}<8$ and take
$\lambda<s_*/4$. Thus $H_n=1$. At the primary's slots
the reading is at least $A+d_j+s_*-C_*\lambda$.
Require
\begin{equation}\label{eq:kicksize}
       (C_*+2+\max_j c_j)\lambda<s_*/2,\qquad\delta<\lambda/20 .
\end{equation}
Every own interval is then fully passive, in particular
every copy of $\alm$ and the output $\fir$ have value 1.
At the opposite marker and its slots the baseline is between
$A$ and $A+\eta$, with the additional $s_*$ and only
nonnegative cross inputs, so $0<y<7$. At the blanks the
contribution of the primary lies between $4(0.996)$ and 4.
Including the extra term and all messages gives $0<y<7$.
These bounds prove the induction using only the earlier
dates for each update. Extra intervals passed at a slot
can still send effects only to blanks.

After date $a+p$ the extra term is gone. We justify the
transition back to the unforced estimates. Let $J_0$ exceed
the fixed margin of \cref{lem:window} plus $2R_0$. Its value
can be chosen before $\lambda$ by the finite test following
that lemma. Require in addition
\begin{equation}\label{eq:afterkick}
                     J_0(\delta+\lambda/4)<0.01 .
\end{equation}
For the next $J_0$ dates each new primary sample is at
least the minimum of its last $m$ samples minus
$(\delta+\lambda/4)$. It therefore exceeds $0.98$ throughout.
The blank and opposite estimates still hold without the
extra term, since $A>0$ and the cross inputs are nonnegative.
At each primary slot $H_n=1$. The alarm and output remain
1, since even a preceding $\inp=1$ contributes at worst
$-1/2$ after compensation at $\beta=0$. In fact in
\eqref{eq:control} the alarm's own term gives $16-8=8$
before this shift and the output has $8-6=2$. Each slot
has had $2m$ consecutive forced values, so this induction
also covers a first unforced period split by phase $a$.

For all later dates \cref{lem:window} applies. We continue
to have activity only on the primary and responsive sources
only at its own slots. To check this inductively, the
opposite marker and slots have $0<y<7$ as before.
Consider either a blank or a primary slot. If a responsive
source occurs in the preceding $p$ dates, the window contains
a primary value above $0.13$ by \cref{sec:localization}.
All $2m$ contributing primary samples then exceed $0.12$
by \cref{lem:window}. By \eqref{eq:phitable} the primary
contributes at least $4(0.12)$ at a blank and at least
$8.25g_1(0.12)=4.95$ at its own slot. Both bounds exceed
$C_*\lambda$, so $y>0$. With no responsive source, $y\ge A$.
At a blank we also have $y<7$. Thus only a primary slot can
supply a responsive source, and the single-marker equations apply. While the primary remains
above $0.35$ the alarm and output persist, so
\eqref{eq:clear} gives a sample at most $0.35$ in bounded
time. Thereafter \eqref{eq:driftdown} gives a zero string,
since the only possible message to the marker has
nonnegative sign. All responsive activity ceases, and
\eqref{eq:lift} gives $\pi$ after a fixed further memory.

Take $j_*$ large enough to have reached $\pi$. None of the
states after the intervention through $j_*$ can equal the
starting site. Otherwise the unmodified deterministic
continuation would stay on $\Horb_{1/2}$. The finitely many
distances from the site are positive. By continuity, on a
small closed ball about it and for sufficiently small
$\beta\ge0$ all the intermediate images avoid the ball
with positive margins and the final image lies strictly
inside $\Ap_0$. Choose a rational radius satisfying these
and the earlier requirements, then $h_*$ as indicated.
The choices are effective by the finite rational affine
formulas, or by testing successively smaller balls and
intervals using rational linear inequalities.
\end{proof}

\subsection{Estimating the unavoidable loss}\label{sec:budgetcost}

Here we establish the comparison with the binomial
shortfall in \eqref{eq:bin}. We keep $q=K/N\in I_*$ and
use the uniform estimates for both interchanges.

\begin{proof}[Proof of \cref{thm:cap}]
We first isolate a neighborhood in which service of the
shortfall has only a small effect on the next distribution.
Then we prove a lower bound by coupling with reference
transitions and an upper bound by counting entrances to
the complement of this neighborhood.

\prstep{1}{A neighborhood extending across the cutoff}
Let $r_q=(1+\varepsilon)(a-q)$ and set
$\mathcal G_q=\{x:\|x-\pi\|_{\TV}\le r_q\}$.
We take the ball $\Ap_0$ inside every $\mathcal G_q$.
On $\mathcal G_q$, the mass above $D_0$ is less than $q$
since $w_{D_0}>8$. A shortage
$(q-h_+x)_+$ is at most $\varepsilon(a-q)$, less than the
available mass in $C_1$ since $\pi(C_1)=\varepsilon/5$.
The trigger ball is disjoint from $\mathcal G_q$ by its
reading $4+A+O(C_*\lambda)$ at the center, taking its
radius sufficiently small. Thus all three rankings used by
$\mathrm W,\mathrm R,\mathrm B$ incur exactly the cost
$\sigma_*(q-h_+x)_+$ on $\mathcal G_q$. Their mean updates
differ from $Qx$ in total variation by at most $(q-h_+x)_+$.

The common reset gives
$\|Qx-\pi\|_{\TV}\le\rho\|x-\pi\|_{\TV}$. Consequently the
reference mean and all three means on $\mathcal G_q$ have
distance from $\pi$ at most
\begin{equation}\label{eq:interior}
       (\rho(1+\varepsilon)+\varepsilon)(a-q)
                      \le(1-60\varepsilon)(a-q).
\end{equation}
Call a date clean if $M_t\in\mathcal G_q$ and $h_+M_t\ge q$.
On clean dates the three rules have reference transitions
and zero cost. From any state in $\mathcal G_q$, under any
of these rules or the reference law, the next date is clean
except with probability at most $\ee^{-cN}$ by
\eqref{eq:interior} and \eqref{eq:innovation}. All positive
constants in exponential bounds may be decreased below.

Write $\Pi_N$ for the law of the empirical distribution of $N$
independent draws from $\pi$. Under $\Pi_N$ the probability
of a shortage has order $N^{-1/2}\ee^{-NI_{\rm cap}(q)}$,
and $E_{N,K}$ has the order asserted in the theorem. Indeed
$\Prob(X=K)$ has the former order by Stirling's formula and
\[
       \frac{\Prob(X=j-1)}{\Prob(X=j)}
            =\frac{j(1-a)}{(N-j+1)a},\qquad j\le K .
\]
These ratios are bounded away from one on the lower side,
and at $j=K$ also away from zero. Moreover
\begin{equation}\label{eq:outside}
  \Pi_N(\mathcal G_q^c)
       \le 2^{|\mathcal X|}\exp(-2Nr_q^2)
       \le\exp\{-N(I_{\rm cap}(q)+c)\}
\end{equation}
for all large $N$. The first inequality follows by applying
Hoeffding's inequality to each subset of states. For the second,
Taylor's formula gives
\[
 I_{\rm cap}(q)
    \le 2(a-q)^2/(1-4\varepsilon^2\delta^2)<2r_q^2 ,
\]
with a uniform strict margin by \eqref{eq:params}.

\prstep{2}{A lower bound for the loss $V-\Vopt$}
Use an optimal stationary rule of \cref{lem:finite} in
stationarity, and let $l=V-\Vopt$ denote its mean cost.
A date at which some arm incurs positive slack has probability
at most $Nl/c_{\min}$, where $c_{\min}>0$ is the smallest
positive action slack at charge zero. Independently of the
actual rule's future decisions, we can generate a reference
process $Y_t$ of proportions from the same initial counts,
using independent $Q$ transitions on the labeled arms.
Couple the transitions up to the first decision incurring
positive slack. This works since every zero-slack action
has the reference law. At that decision and thereafter the
reference process may use fresh draws.

Put $j_0=p+2$. Both $Y_{j_0-1}$ and $Y_{j_0}$ have law
$\Pi_N$ by \cref{lem:conv}. By \eqref{eq:outside},
\[
 \E\big[(q-h_+Y_{j_0})_+\ind_{\{Y_{j_0-1}\in\mathcal G_q\}}\big]
                 \ge E_{N,K}-\exp\{-N(I_{\rm cap}(q)+c)\}.
\]
On paths with no earlier positive slack, this integrand times
$\sigma_*$ is bounded by the actual cost at $j_0$, since any
shortage requires serving arms below $D_0$. For a first such
slack at any $t<j_0$, the conditional probability of a nonzero
integrand, given the history and action through that decision,
is at most $\ee^{-cN}$. Indeed at the last reference step
either the predecessor is outside the ball or the shortage
probability satisfies the bound from \eqref{eq:interior}.
Hence
\[
    l\ge \sigma_*\left(E_{N,K}-\ee^{-N(I_{\rm cap}(q)+c)}
                    -j_0\ee^{-cN}Nl/c_{\min}\right).
\]
This gives the desired relative lower bound.

\prstep{3}{The two upper bounds}
Fix either $\mathrm R$ or $\mathrm B$ and work in stationarity.
The maximum mean time to reach $\mathcal G_q$ is at most
$\exp(o(N))$ by \cref{prop:swap} and \eqref{eq:innovation}
for $\mathrm R$, and by the proof of \cref{lem:trig} for
$\mathrm B$. Let $u$ be the probability of a date that is
not clean, $v_0$ the mass outside $\mathcal G_q$ and $j$
the probability of a transition from inside to outside this ball.
We have
\begin{align*}
 j&\le\Pi_N(\mathcal G_q^c)+(p+1)u\ee^{-cN},\\
 u&\le\Pi_N(\mathcal G_q^c)+\Prob(X<K)
                      +(p+1)u\ee^{-cN}+v_0 .
\end{align*}
Indeed, with $p+1$ preceding clean dates the terminal law
restricted to such histories is dominated by $\Pi_N$, by
running reference draws from the beginning of this stretch.
If some preceding date in this stretch was not clean but
the final predecessor lies in $\mathcal G_q$, use the
conditional estimate after \eqref{eq:interior}. A predecessor
outside contributes only to the second bound.

By stationarity applied to the mean hitting time of
$\mathcal G_q$, as in \cref{lem:trig},
$v_0\le j\exp(o(N))$. Substitution and \eqref{eq:outside}
give $u=O(\Prob(X<K))$ and $v_0\le\ee^{-N(I_{\rm cap}(q)+c')}$ for some $c'>0$.
On the histories with $p+1$ preceding clean dates and
terminal state in $\mathcal G_q$, the expected cost with
the event indicator is at most $\sigma_* E_{N,K}$. All
other contributions are at most a fixed constant times
$2v_0+(p+1)u\ee^{-cN}$, since the cost is zero on clean
dates. These error terms are exponentially small even relative
to $E_{N,K}$. This proves both upper bounds and completes
\eqref{eq:hardloss} by feasibility.
\end{proof}

\subsection{Computing the intervention exponent}\label{sec:passages}

We compare the two times in \eqref{eq:exponents} with
passages between representatives of the two attracting
orbits. We can work with unrestricted paths because the
remaining recurrent points have paths of arbitrarily
small cost into one of these orbits.

For each $i=0,1$ choose a grid point $x_i$
within $|\mathcal X|/N$ of one prescribed site of $E_i$,
using the marker site in $E_1$. Each such point depends on
$N,q$. Write $\tau_Y$ for the first time in $Y$, allowing
zero, and $\tau_Y^+$ for the first positive time in $Y$.

\begin{lemma}\label{lem:pass}
Let $Y$ be the singleton $\{x_{1-i}\}$, or take $Y=\Trig$
if $i=0$ and $Y=\Ap_0$ if $i=1$. Use Whittle's policy.
For these destinations,
\begin{align}
  -\frac1N\log\Prob_{x_i}(\tau_Y<\tau_{x_i}^+)
       &=B_i(q)+o(1),                              \label{eq:exitprob}\\
  \frac1N\log\E_{x_i}\tau_Y
       &=B_i(q)+o(1),\qquad
  \frac1N\log\max_x\E_x\tau_Y=B_i(q)+o(1).
                                                     \label{eq:exitmean}
\end{align}
The errors are uniform on $I_*$ with computable size bounds.
\end{lemma}

\begin{proof}
From every $x$ we have $\min_{j\in\{0,1\}} D_q(x,E_j)=0$. Indeed the paths
in the proof of \cref{lem:entrance} have arbitrarily small total
action by the entropy bound there. In the final region they
continue deterministically to $E_j$ in bounded time. Along
either orbit all phases communicate at zero cost.
Consequently, uniformly over the grid,
\begin{align*}
 \min_j D_q(x,x_j)&\le o(1),&
                  D_q(x,Y)&\le B_i(q)+o(1),\\
 D_q(x_i,Y)&=B_i(q)+o(1),&
        \min\{D_q(x,x_i),D_q(x,Y)\}&\le o(1).
\end{align*}
Here $Y$ is intersected with the grid. For the closed regions
each contains a site of $E_{1-i}$ with a uniform interior
margin, and from every point of the region the deterministic
continuation reaches that orbit. For singletons use the
choice of grid representatives. Changing the first or last
site of a path changes its cost by at most $\Omega$ of
the change, so all errors here have effective bounds.

Apply \cref{lem:boundedpaths} with arbitrarily small $\eta$
and repeat the fixed-length lower bound in successive blocks.
This gives $\max_x\E_x\tau_Y\le\exp(N(B_i(q)+o(1)))$.
For the union $\{x_i\}\cup Y$ the maximum mean hit time
is at most $\exp(o(N))$. Its first \emph{positive} hit
has a tail at $H_N$ bounded by $\exp(-(M+1)N)$ for all
large $N$. To see this, take $\gamma$ from
\eqref{eq:shortpath} and use the fixed-length lower bound
again with tolerance less than $\gamma/4$. After one step
each such block has conditional success probability at
least $\exp(-\gamma N/2)$. All bounds are effective.

Let $p_i(Y)=\Prob_{x_i}(\tau_Y<\tau_{x_i}^+)$. The tail
estimate and the upper bound of \eqref{eq:shortpath},
summed over at most $(N+1)^{|\mathcal X|}$ destinations,
give the upper bound on $p_i(Y)$. For the reverse estimate,
\[
       \Prob_{x_i}(\tau_Y\le n_0)\le n_0 p_i(Y)
\]
by summing over the last visit to $x_i$ before the hit.
Use the lower bound of \eqref{eq:shortpath} for a minimizing
grid destination in $Y$. This proves \eqref{eq:exitprob}.
Under $\Prob_{x_i}$ the number of visits
$\sum_{0\le t<\tau_Y}\ind_{\{M_t=x_i\}}$ includes time zero
and counts consecutive visits separately. At each visit the
probability of hitting $Y$ before the next visit is $p_i(Y)$
by the strong Markov property. Thus the count is geometric
with mean $1/p_i(Y)$. Since the count is at most $\tau_Y$,
we obtain $\E_{x_i}\tau_Y\ge1/p_i(Y)$, completing
\eqref{eq:exitmean}.
\end{proof}

Starting in $\Trig$, policy $\mathrm B$ changes the initial
allocation and follows Whittle's rule until the first positive
return. This return occurs at time one if the next state
is still in $\Trig$. We use this convention in
\eqref{eq:exponents}.

\begin{proof}[Proof of \cref{thm:barrier}]
\partproof{1} By \eqref{eq:exitmean} for $i=1$ and $Y=\Ap_0$,
\begin{equation}\label{eq:directions}
 \frac1N\log\Tret=B_1(q)+o(1),\qquad
             -\frac1N\log\freqb=B_0(q)+o(1),
\end{equation}
where we now justify the second estimate. Starting at any
$x\in\Trig$ the mean time under $\mathrm B$ to return to
$\Trig$ is at most $1+\max_y\E_y^{\rm W}\tau_{\Trig}$.
For the lower bound there is probability at least
$\exp(-o(N))$ of visiting $x_0$ before returning. Indeed
follow the trajectory of \cref{lem:pulse}, continue from
$\Ap_0$ to $\pi$ in $p+1$ steps and round the resulting
trajectory to the grid, using $x_0$ at the end. The
intermediate points avoid $\Trig$ by a uniform margin.
The first transition uses $\diamond$ and all others the
original order. Each has cost $o(1)$ by the effective
continuity in \cref{lem:onestep}, which
applies to either order, and \eqref{eq:steplog} applies
as well. By \eqref{eq:exitmean} from $x_0$ the return
mean from every $x\in\Trig$ is $\exp(N(B_0(q)+o(1)))$.
Stationarity gives
\[
             1=\sum_{x\in\Trig}\mu_{\rm B}(x)
                                \E_x^{\rm B}\tau_{\Trig}^+ .
\]
Indeed apply stationarity to the mean time to hit $\Trig$
allowing zero, which vanishes there and is one plus its
one-step expectation elsewhere. Since $\mu_{\rm B}(\Trig)=\freqb$,
this proves \eqref{eq:directions} with effective error
bounds for both estimates.

By \eqref{eq:crit}, \eqref{eq:recover} and \eqref{eq:freqb}
we have $N^{-1}\log(\Tret\freqb)\to0$. Taking exact multiples
gives $B_0(q)=B_1(q)$ at every rational $q\in I_*$. Equality
extends to all of $I_*$ by continuity, with computability
of both functions supplied by
\cref{lem:boundedpaths,prop:local}.

To see the strict gap above $I_{\rm cap}$, consider a path
from $\pi$ to $E_1$ up to its first exit from $\mathcal G_q$.
Such an exit occurs since the marker has $y< -1$ and we
can continue around $E_1$ at zero cost. On each step from
a state in $\mathcal G_q$ with $h_+x\ge q$, the transitions
are the reference columns. Thus for any destination $y'$,
\begin{equation}\label{eq:entropyflow}
 D_{\rm KL}(y'\Vert\pi)\le D_{\rm KL}(x\Vert\pi)+I_q(x,y').
\end{equation}
Indeed group the optimizing table by state, forgetting the
action, and apply the log-sum inequality to the column
totals against the table with entries $\pi_i Q_{ji}$.
If the path exits without any earlier shortage, its cost
is at least $2r_q^2$ by \eqref{eq:entropyflow}. Otherwise,
up to its first shortage it costs at least $I_{\rm cap}(q)$,
by the same inequality grouping the terminal coordinates
according to $h_+$. The exit step still costs at least
$2(60\varepsilon(a-q))^2$ by \eqref{eq:interior} and
\eqref{eq:discrepancy}. Both cases
give a uniform strict gap by \eqref{eq:outside}.

Finally, take rational $q<q'$ in $I_*$ on common multiples.
The proof of \cref{lem:strict} compares the tests at
$K_-=Nq$ and $K=Nq'$, with any replacement probability
$\theta=c_1(q'-q)$ for a sufficiently small fixed $c_1>0$.
Indeed all it uses of the two quotas is
$2(2m+2)\theta<q'-q$ and $2\theta<\varepsilon/2$.
The background bounds are common. Dividing \eqref{eq:entropy}
and the binary lower bound following it by $N$ and using
\eqref{eq:timeT}, \eqref{eq:ret} and \eqref{eq:directions}
gives
\[
      B(q')-\omega\varepsilon^2
           \le(1-\theta)(B(q)-\omega\varepsilon^2).
\]
By \eqref{eq:boundsr}, $B(q)-\omega\varepsilon^2\ge
\delta^2\varepsilon^2/10$. This proves \eqref{eq:strictB}
on the rationals and hence everywhere.

\partproof{2} Equation \eqref{eq:exponents} follows from
\eqref{eq:directions}. The thresholds there are obtained from
\cref{lem:boundedpaths,lem:pass} and the finite margins
in \cref{lem:pulse}. In using the equality of the two rates
we need only the identity itself. No rate for convergence
of the gap at an individual budget enters the computation.
\end{proof}

\end{document}